\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Exact frustration cancellation and uniqueness at all positive temperatures for diluted +-J spin glasses slightly above the percolation threshold},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, diluted spin glass, uniqueness of Gibbs measures, frustration, strict inequalities for critical points, diminishment, computer-assisted proof}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbf P}
\newcommand{\Edges}{\mathcal E_d}
\newcommand{\Plaq}{\mathcal P_d}
\newcommand{\Gibbs}{\mathcal G}
\newcommand{\Dia}{\mathcal D}
\newcommand{\Act}{\mathcal A}
\newcommand{\Qset}{\mathcal Q}
\newcommand{\Cross}{\mathcal C}
\newcommand{\1}{\mathbf 1}
\newcommand{\eff}{\mathrm{eff}}
\newcommand{\dimi}{\mathrm{dim}}
\newcommand{\intr}{\operatorname{int}}
\newcommand{\ter}{\operatorname{ter}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\artanh}{\operatorname{artanh}}
\newcommand{\In}{\mathrm{In}}
\newcommand{\seg}{\mathrm{seg}}
\newcommand{\Sur}{\mathcal S}
\newcommand{\Tp}{\mathsf T_+}
\newcommand{\Ts}{\mathsf T_s}
\newcommand{\qEA}{q_{\mathrm{EA}}}

\title{Exact frustration cancellation and uniqueness\\
at all positive temperatures for diluted $\pm J$ spin glasses\\
slightly above the percolation threshold}
\author{Yan Ru Pei\\[0.3em]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{November 2026\\[0.3em]\small\href{https://doi.org/10.5281/zenodo.24049737}{doi:10.5281/zenodo.24049737}}

\begin{document}
\maketitle

\begin{abstract}
We consider the Edwards--Anderson spin glass on $\Z^d$, $d\ge2$, with independent
couplings equal to $0$, $+1$ and $-1$ with probabilities $1-p$, $p/2$ and $p/2$.
When $p$ exceeds the bond-percolation threshold $p_c(d)$, the nonzero couplings
percolate, the ferromagnet with couplings $|J_e|$ has distinct plus and minus
states at low temperature, and frustrated plaquettes occupy a positive density of
the infinite cluster. We prove that nevertheless, for $p<p_c(d)+g_d/2$ with an explicit
$g_d>0$, almost surely the infinite-volume Gibbs measure is unique
simultaneously at every positive temperature. Moreover, the disorder average of the squared
two-point function decays exponentially, uniformly in the temperature, and the quenched
two-replica pressure has zero derivative at zero replica coupling in the overlap
channel and, more generally, in every channel formed by the product of the overlaps at an
odd number of sites. In dimension two this answers the ``for some $\mu$'' form of
Research Problem~4.2 in Newman's \emph{Topics in Disordered Systems}. The mechanism is the exact
frustration cancellation behind physical predictions of a spin-glass threshold above $p_c(d)$,
used rigorously on hierarchical lattices by Okuyama and Ohzeki:
a frustrated plaquette whose two opposite corners have degree two transmits zero
effective coupling at every temperature. Deleting such plaquettes is a
non-monotone local diminishment of Bernoulli percolation, and an
Aizenman--Grimmett-type argument, with a local surgery constructed for this rule,
shows that it remains subcritical slightly above $p_c(d)$. In $d=2$ the result holds for every
$p<\frac12+1.1692\cdot10^{-5}$; here the surgery is replaced by an exact,
computer-verified comparison of local pivotal probabilities. For every $d\ge3$ a sparse surgery
with exact accounting of preimages gives a window in closed form, proved by hand, and in $d=3$ a
computer-assisted certificate extends the result to every $p<p_c(3)+7.4055\cdot10^{-9}$. The argument
also applies to diluted symmetric laws whose magnitude distribution has an atom.
\end{abstract}

\smallskip


\section{Introduction}\label{sec:intro}

\subsection{Gibbs uniqueness for Edwards--Anderson models}\label{sec:problem}

In the Edwards--Anderson (EA) spin glass \cite{EA1975} on $\Z^d$, $d\ge2$, Ising
spins $\sigma_x\in\{-1,+1\}$ interact through nearest-neighbour couplings
$J=(J_e)_{e\in\Edges}$, indexed by the set $\Edges$ of nearest-neighbour edges, that are independent and identically distributed with a law
$\mu$ symmetric about zero. For a finite $\Lambda\subset\Z^d$, a boundary condition
$\bar\sigma\in\{-1,1\}^{\Z^d}$ and an inverse temperature $\beta\in[0,\infty)$, the Gibbs
specification is
\begin{equation}\label{eq:spec}
\gamma^{\beta,J}_\Lambda(\sigma_\Lambda\mid\bar\sigma)
=\frac1{Z^{\beta,J}_{\Lambda,\bar\sigma}}
\exp\Big(\beta\sum_{\{x,y\}\cap\Lambda\ne\emptyset}J_{xy}\sigma_x\sigma_y\Big),
\qquad\sigma=\bar\sigma\ \text{off}\ \Lambda,
\end{equation}
where the sum runs over nearest-neighbour pairs. Let $\Gibbs(\beta,J)$ be the set
of probability measures on $\{-1,1\}^{\Z^d}$ that satisfy the DLR equations
$\nu(\,\cdot\mid\mathcal F_{\Lambda^c})=\gamma^{\beta,J}_\Lambda(\,\cdot\mid\sigma_{\Lambda^c})$
$\nu$-a.s.\ for every finite $\Lambda$. The specification is local, so
$\Gibbs(\beta,J)\ne\emptyset$ \cite[Thm.~6.26]{FriedliVelenik2017}. The global spin flip
$\sigma\mapsto-\sigma$ maps $\Gibbs(\beta,J)$ to itself, and the basic question is
whether $\Gibbs(\beta,J)$ contains more than one measure at low temperature.

Following Newman \cite[(3.58)--(3.59)]{Newman1997}, define
\begin{align}
\beta_c(d,\mu)&=\sup\{\beta'\ge0:\ \text{a.s.\ there is a unique Gibbs state for every }\beta\in[0,\beta']\},\label{eq:betac}\\
\bar\beta_c(d,\mu)&=\sup\{\beta\ge0:\ \text{a.s.\ there is a unique Gibbs state at }\beta\},\notag
\end{align}
so that $\beta_c\le\bar\beta_c$. Two classical results control these quantities. For
the disordered ferromagnet with couplings $|J_e|$, Aizenman, Chayes, Chayes and
Newman \cite{ACCN1987} (see \cite[Thm.~3.10]{Newman1997}) proved almost sure
uniqueness at $\beta$ if $\E(1-e^{-2\beta|J_e|})<p_c(d)$, and almost sure
non-uniqueness if $\E\tanh(\beta|J_e|)>p_c(d)$, where
$p_c(d)$ is the critical probability of bond percolation on $\Z^d$. Newman
\cite{Newman1994} (see \cite[Thm.~3.11]{Newman1997}) proved that the EA model with
couplings $J$ has a unique Gibbs state at $\beta$ whenever the ferromagnet with
couplings $|J|$ does. Consequently $\beta_c(d,\mu)=\infty$ whenever
$\mu(\R\setminus\{0\})\le p_c(d)$ \cite[Prop.~4.1]{Newman1997}, that is, whenever the
nonzero couplings are at most critical. According to Newman, ``essentially nothing is known
rigorously about $\beta_c$ or $\bar\beta_c$ beyond what can be extracted from
Theorems~3.10 and~3.11'' \cite[p.~48]{Newman1997}, and he poses the following
problem.

\begin{quote}
\textbf{Research Problem 4.2} \cite[p.~48]{Newman1997}. Determine (either for all $\mu$
or at least for some $\mu$ with $\mu(\R\setminus\{0\})>p_c(2)=1/2$) whether
$\beta_c(2,\mu)=\infty$, or at least whether $\bar\beta_c(2,\mu)=\infty$.
\end{quote}

\noindent For couplings taking the values $J_F>0$, $0$ and $-J_A<0$, Chayes, Chayes and
Fr\"ohlich had isolated the case in which the nonzero couplings percolate but neither the
positive nor the negative ones do; the laws $\mu_p$ of Section~\ref{sec:main} with
$p_c<p<2p_c$ are of this kind. They called this case ``very difficult'', noting that in it
``local ordering and frustration compete'' \cite[p.~404]{CCF1985}, and for
two-dimensional systems they had ``no rigorous results on the phase structure of systems
of the second type'' \cite[\S6.A]{CCF1985}.

The obstruction is visible in the classical bounds. Once
$\mu(\R\setminus\{0\})>p_c(d)$, the nonzero couplings percolate and the
$|J|$-ferromagnet orders at low temperature, so the comparison with it gives no
information below its critical temperature. A proof of uniqueness at all temperatures
must then use the signs of the couplings, uniformly down to zero temperature, and
the signs can matter only through cycles. Indeed, the Mattis couplings
$\zeta_x\zeta_y|J_{xy}|$, with independent fair signs $\zeta_x$, have the same
magnitudes and the same sign statistics on every finite forest as the iid
couplings; yet they are gauge-equivalent to the $|J|$-ferromagnet, and they order
(Remark~\ref{rem:mattis}). What is needed is a mechanism by which frustration---the
presence of cycles with negative coupling product---forces uniqueness at
arbitrarily low temperature on $\Z^d$ itself.

\subsection{Main result}\label{sec:main}

We consider the diluted $\pm J$ law
\begin{equation}\label{eq:mup}
\mu_p=(1-p)\,\delta_0+\tfrac p2\,(\delta_{+1}+\delta_{-1}),\qquad p\in[0,1],
\end{equation}
and write $\Pp$ and $\E$ for the product law of $J$ and its expectation. The
configuration $\omega(J)=(\1\{J_e\ne0\})_{e\in\Edges}$ of nonzero couplings is
Bernoulli bond percolation with parameter $p$; we write $P_p$ for this percolation
law, $p_c=p_c(d)$ for its critical point, and $\theta(p)=P_p(0\leftrightarrow\infty)$.
We use the classical bounds $1/(2d-1)\le p_c(d)\le p_c(2)=\frac12$
\cite[(1.9), (1.12)--(1.13)]{Grimmett1999}, \cite{Kesten1980}. Set
\begin{equation}\label{eq:constants}
K_F=12d\cdot11^{d-1},\qquad K_Q=\binom d2\,14^2\,13^{d-2},\qquad
N_1=d\,(4\cdot11^d+9^d),\qquad
g_d=\frac{(p_c/2)^{K_F}}{N_1\,2^{K_F+K_Q}} .
\end{equation}
Since $p_c\ge1/(2d-1)$, one has $g_d\ge(4d-2)^{-K_F}2^{-K_F-K_Q}/N_1>0$. The constant $g_d$ comes
from a crude surgery count (Section~\ref{sec:counting}) and is tiny: $g_2=2^{-988}/1130$ and
$g_3>10^{-7973}$ (Appendix~\ref{app:values}). It only shows that the \emph{window}
$(p_c,p_c+g_d/2)$, of \emph{width} $g_d/2$, is not empty; Theorem~\ref{thm:windows} replaces it by
much larger explicit values.

For the replica statements let $\Lambda_n=B_n=\{x\in\Z^d:|x|\le n\}$, where
$|x|=\max_i|x_i|$, let $N=|\Lambda_n|$, and let
$H_n(\sigma)=-\sum_{\{x,y\}\subseteq\Lambda_n}J_{xy}\sigma_x\sigma_y$ be the
free-boundary Hamiltonian. For $\lambda\in\R$ put
\begin{equation}\label{eq:Zn}
Z_n(\lambda)=\sum_{\sigma,\tau\in\{-1,1\}^{\Lambda_n}}
\exp\Big(-\beta H_n(\sigma)-\beta H_n(\tau)+\beta\lambda\sum_{x\in\Lambda_n}\sigma_x\tau_x\Big).
\end{equation}
At $\lambda=0$ this is the square of the free-boundary partition function.\footnote{Both
factors are retained throughout, and disorder averages are always taken of
$\log Z_n(\lambda)$ (quenched), never of $Z_n(\lambda)$ itself.} Let $\langle\cdot\rangle_n^{(2)}$ denote the law of two
independent replicas $(\sigma,\tau)$ drawn from the free-boundary Gibbs measure
$\pi_n\propto e^{-\beta H_n}$, and put $Q_n=N^{-1}\sum_{x\in\Lambda_n}\sigma_x\tau_x$.

\begin{theorem}\label{thm:main}
Let $d\ge2$, and let $J=(J_e)_{e\in\Edges}$ be iid with law $\mu_p$.
\begin{enumerate}
\item[\textup{(1)}] \emph{Uniqueness at every temperature.} If $p<p_c+g_d/2$, there is
an event $U$ with $\Pp(U)=1$ such that for every $J\in U$ and every
$\beta\in[0,\infty)$, $|\Gibbs(\beta,J)|=1$. The unique Gibbs measure is invariant under
the global spin flip and has the explicit structure of
Proposition~\ref{prop:uniqueness}.
\item[\textup{(2)}] \emph{Correlation decay, uniform in $\beta$.} If $p<p_c+g_d/2$, there
are $C,c\in(0,\infty)$ depending only on $(d,p)$ such that, with
$\langle\cdot\rangle_{\beta,J}$ the expectation under the unique Gibbs measure of
item~\textup{(1)},
\[
\sup_{\beta\in[0,\infty)}\E\,\langle\sigma_0\sigma_x\rangle_{\beta,J}^2\le Ce^{-c|x|}\qquad(x\in\Z^d).
\]
Consequently $\chi:=\sup_\beta\sum_x\E\langle\sigma_0\sigma_x\rangle^2_{\beta,J}<\infty$,
and for two independent replicas $\sigma,\tau$ from the unique Gibbs measure,
$\E\langle Q_\Lambda^2\rangle\le\chi/|\Lambda|$ for every finite $\Lambda$ and every $\beta$, where
$Q_\Lambda=|\Lambda|^{-1}\sum_{x\in\Lambda}\sigma_x\tau_x$.
\item[\textup{(3)}] \emph{Zero thermodynamic Edwards--Anderson response.} Let
$p<p_c+g_d/2$ and $\beta\ge0$, and put
$\Delta_n(\lambda)=N^{-1}\E\log\langle e^{\beta\lambda NQ_n}\rangle_n^{(2)}$. Then
\[
\Delta_n(\lambda)\ge0,\qquad
\lim_{\lambda\to0}\ \limsup_{n\to\infty}\ \frac{\Delta_n(\lambda)}{|\lambda|}=0,\qquad
\lim_{n\to\infty}\E\langle Q_n^2\rangle^{(2)}_n=0 .
\]
The quenched two-replica pressure $\Phi(\lambda)=\lim_nN^{-1}\E\log Z_n(\lambda)$ exists
for every $\lambda\in\R$ \textup{(}Lemma~\textup{\ref{lem:pressure})} and is
differentiable at $0$ with $\Phi'(0)=0$; that is, the thermodynamic Edwards--Anderson
order parameter $\qEA=\beta^{-1}\Phi'(0^+)$ vanishes for $\beta>0$. More generally,
let $A\subset\Z^d$ be finite with $|A|$ odd, so that the composite overlap
$q_{A,x}=\prod_{v\in A}\sigma_{x+v}\tau_{x+v}$, like $\sigma_x\tau_x$, is odd under the
flip of one replica. Let $\Phi_A(h)$ be the quenched pressure defined as $\Phi$, with the
exponent $\beta\lambda\sum_x\sigma_x\tau_x$ replaced by $h\sum_{x:\,x+A\subseteq\Lambda_n}q_{A,x}$
\textup{(}see \eqref{eq:ZA}; it exists by Lemma~\textup{\ref{lem:pressure})}, and put
$Q_{A,n}=N^{-1}\sum_{x:\,x+A\subseteq\Lambda_n}q_{A,x}$. Then $\Phi_A'(0)=0$ and
$\E\langle Q_{A,n}^2\rangle^{(2)}_n\to0$ \textup{(}Proposition~\textup{\ref{prop:odd})}.
\item[\textup{(4)}] \emph{The $|J|$-backbone.} Let $p>p_c$. Almost surely $\omega(J)$
has an infinite cluster. For every $\beta>\artanh(p_c/p)$, almost surely the
ferromagnet with couplings $|J_e|$ at inverse temperature $\beta$ has distinct plus
and minus Gibbs states, and its plus state $\langle\cdot\rangle^+_{\beta,|J|}$ satisfies
$\E\langle\sigma_0\rangle^+_{\beta,|J|}\ge\theta(p\tanh\beta)>0$
\textup{(}classical: \cite{ACCN1987}, \cite[Thm.~3.10]{Newman1997}\textup{)}.
Robustly frustrated plaquettes---plaquettes with four nonzero couplings of product
$-1$ whose four corners each have at least three nonzero couplings, so that they are not
isolated diamonds \textup{(}Definition~\textup{\ref{def:diamond})}---that lie in
infinite clusters of $\omega(J)$ have almost surely a density at least
$\frac12p^8\theta(p)>0$ among plaquettes.
\end{enumerate}
In particular, for $p\in(p_c,p_c+g_d/2)$ items \textup{(1)--(4)} hold simultaneously.
\end{theorem}

The quantifier order in item (1) is the strong one: for each $d$ and each $p$ in the
range there is a single null set of couplings outside which uniqueness holds for all
$\beta$ at once. This is possible because the cancellation mechanism does not depend
on $\beta$ (Lemma~\ref{lem:decimation}). In particular, for these laws the scenario of
``highly chaotic temperature dependence'' of Newman and Stein \cite[\S4.2]{NS2007}, in
which uniqueness holds almost surely at each fixed temperature while, for almost every $J$,
it fails on a dense set of temperatures depending on $J$, does not occur. Item (2) is an
annealed bound on quenched
squared correlations, with constants uniform in $\beta$. In item (3),
$\Delta_n(\lambda)=N^{-1}\E\log\big(Z_n(\lambda)/Z_n(0)\big)$. In item (4) the null set is
allowed to depend on $\beta$, as in \cite{ACCN1987}.

\emph{Relation to the classical bounds.} For $p\le p_c$, item~(1) is classical
\cite[Prop.~4.1]{Newman1997}. For $p\in(p_c,p_c+g_d/2)$, Newman's comparison
\cite[Thm.~3.11]{Newman1997} already gives uniqueness for every $\beta$ below the critical
point $\beta_c^F(p)$ of the $|J|$-ferromagnet, and
$\beta_c^F(p)\ge\beta_l(p):=\frac12\ln\frac p{p-p_c}$ \cite[(3.71)--(3.72)]{Newman1997}. In the
window, $p/(p-p_c)>2p_c/g_d\ge2p_c^-/g_d$ for every lower bound $p_c^-\le p_c$. Hence
\begin{equation}\label{eq:betastar}
\beta_l(p)>\beta_*(d):=\tfrac12\ln\frac{2p_c^-}{g_d}.
\end{equation}
Thus, inside the window, Theorem~\ref{thm:main}(1) adds to the classical results only for
$\beta\ge\beta_c^F(p)$; for the windows of Theorem~\ref{thm:windows} below, $\beta_c^F(p)>5.33$ in $d=2$
and, for the window~(iii), $\beta_c^F(p)>8.58$ in $d=3$ (Appendix~\ref{app:values}). For
$\beta>\beta_c^F(p)$ the $|J|$-ferromagnet is ordered, and
$\beta_c^F(p)\le\artanh(p_c/p)<\beta_l(p)+\frac12\ln2$ \cite[Thm.~3.10]{Newman1997}; in
this range the new content of item~(1) is uniqueness itself, which gives $\beta_c=\infty$. Item~(2)
is new at every $p\ge p_c$: the classical comparison dominates the relevant clusters by Bernoulli
percolation with parameter $p(1-e^{-2\beta})$, which is supercritical for large $\beta$ when
$p>p_c$ and tends to $p_c$ as $\beta\to\infty$ when $p=p_c$, so it gives no $\beta$-uniform rate.
Where that comparison is subcritical, that is, for $\beta<\beta_l(p)$ when $p>p_c$ and for every
$\beta$ when $p=p_c$, item~(3) could presumably also be derived from it by a variant of
Section~\ref{sec:response}, and we claim no novelty there.

\begin{corollary}[Newman's Research Problem 4.2 for $\mu_p$]\label{cor:newman}
For every $d\ge2$ and $p<p_c(d)+g_d/2$, $\beta_c(d,\mu_p)=\bar\beta_c(d,\mu_p)=\infty$. In
particular, by Theorem~\textup{\ref{thm:windows}(i)} below, for $p\in(\frac12,\frac12+g^*)$ one has
$\mu_p(\R\setminus\{0\})=p>\frac12$ and $\beta_c(2,\mu_p)=\bar\beta_c(2,\mu_p)=\infty$.
\end{corollary}

\begin{proof}
Newman places no restriction on $\mu$ beyond symmetry \cite[p.~47]{Newman1997}, and
$\mu_p$ is symmetric. By Theorem~\ref{thm:main}(1) there is one null set of couplings
outside which the Gibbs state is unique for every $\beta\in[0,\infty)$. Hence for every
$\beta'$, almost surely the Gibbs state is unique for every $\beta\in[0,\beta']$, so
$\beta_c=\infty$; and $\bar\beta_c\ge\beta_c$.
\end{proof}

Corollary~\ref{cor:newman} settles the ``for some $\mu$'' form of Research
Problem~4.2 affirmatively, in the direction expected in \cite[p.~48]{Newman1997}, through the
family $\mu_p$ with $p\in(\frac12,\frac12+g^*)$, where $g^*>1.1692\cdot10^{-5}$ is the explicit
constant \eqref{eq:gstar}. We are not aware of an earlier resolution of this form, nor, in any
$d\ge2$, of an earlier proof on $\Z^d$ of uniqueness at all positive temperatures for a diluted
symmetric iid law whose nonzero couplings percolate. The ``for all $\mu$'' form, and in
particular the $\pm J$ and Gaussian laws, remains open.

\begin{corollary}[Dilution thresholds]\label{cor:thresholds}
Write $\Pp_p=\mu_p^{\otimes\Edges}$ and define
\begin{align*}
p_{\rm SG}(d)=\sup\big\{p_0\in[0,1]:{}&\ \forall p\le p_0\ \exists\text{ measurable }U_p
\text{ with }\Pp_p(U_p)=1\text{ such that}\\
&\ |\Gibbs(\beta,J)|=1\text{ for all }J\in U_p\text{ and all }\beta\in[0,\infty)\big\},\\
p_F(d)=\inf\big\{p\in[0,1]:{}&\ \exists\beta<\infty\text{ such that, }\Pp_p\text{-a.s., the }
|J|\text{-ferromagnet at inverse}\\
&\ \text{temperature }\beta\text{ has at least two Gibbs measures}\big\}.
\end{align*}
Then $p_F(d)=p_c(d)<p_c(d)+g_d/2\le p_{\rm SG}(d)$ for every $d\ge2$.
\end{corollary}

The equality $p_F=p_c$ is classical \cite{ACCN1987}, \cite[(3.62)]{Newman1997}. The
content of Corollary~\ref{cor:thresholds} (proved in Section~\ref{sec:backbone}) is the strict
inequality $p_{\rm SG}(d)>p_F(d)$.\footnote{The definition of $p_{\rm SG}$ asks for a measurable
full-measure set inside the uniqueness set, so the measurability of
$\{J:|\Gibbs(\beta,J)|=1\ \forall\beta\}$ is not needed, and it does not presuppose that
uniqueness is monotone in $p$. In $p_F$ the temperature is chosen before the null set.} With
Theorem~\ref{thm:windows} below, $p_{\rm SG}(2)\ge\frac12+g^*>\frac12+1.1692\cdot10^{-5}$ and
$p_{\rm SG}(3)>p_c(3)+7.4055\cdot10^{-9}$.

\subsection{The mechanism: exact cancellation and a diminished percolation model}\label{sec:mechanism}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.15,
  site/.style={circle,draw,fill=black,inner sep=1.5pt},
  isite/.style={circle,draw,fill=white,inner sep=1.5pt},
  op/.style={line width=1.3pt},
  cl/.style={gray!55,densely dotted,line width=0.6pt}]
\begin{scope}
  \foreach \x in {-1,0,1,2} \draw[cl] (\x,-1) -- (\x,2);
  \foreach \y in {-1,0,1,2} \draw[cl] (-1,\y) -- (2,\y);
  \draw[op] (-1,0) -- (0,0);
  \draw[op] (0,-1) -- (0,0);
  \draw[op] (1,1) -- (2,1);
  \draw[op] (1,1) -- (1,2);
  \draw[op] (-1,0) -- (-1,-1);
  \draw[op] (2,1) -- (2,2);
  \fill[blue!8] (0,0) rectangle (1,1);
  \draw[op,blue!60!black] (0,0) -- node[below=1pt] {\small$+$} (1,0)
      -- node[right=1pt] {\small$+$} (1,1);
  \draw[op,blue!60!black] (0,0) -- node[left=1pt] {\small$+$} (0,1)
      -- node[above=1pt] {\small$-$} (1,1);
  \node[site,label={[font=\small]below left:$u$}] at (0,0) {};
  \node[site,label={[font=\small]above right:$w$}] at (1,1) {};
  \node[isite,label={[font=\small]below right:$a$}] at (1,0) {};
  \node[isite,label={[font=\small]above left:$b$}] at (0,1) {};
  \node[font=\small] at (0.5,-1.55) {(a) a frustrated isolated diamond};
\end{scope}
\begin{scope}[xshift=5.2cm]
  \foreach \x in {-1,0,1,2} \draw[cl] (\x,-1) -- (\x,2);
  \foreach \y in {-1,0,1,2} \draw[cl] (-1,\y) -- (2,\y);
  \draw[op] (-1,0) -- (0,0);
  \draw[op] (0,-1) -- (0,0);
  \draw[op] (1,1) -- (2,1);
  \draw[op] (1,1) -- (1,2);
  \draw[op] (-1,0) -- (-1,-1);
  \draw[op] (2,1) -- (2,2);
  \draw[blue!60!black,dashed] (0,0) -- (1,1);
  \node[font=\small,fill=white,inner sep=1pt] at (0.55,0.5) {$K_P\equiv0$};
  \node[site,label={[font=\small]below left:$u$}] at (0,0) {};
  \node[site,label={[font=\small]above right:$w$}] at (1,1) {};
  \node[isite,label={[font=\small]below right:$a$}] at (1,0) {};
  \node[isite,label={[font=\small]above left:$b$}] at (0,1) {};
  \node[font=\small] at (0.5,-1.55) {(b) after exact decimation};
\end{scope}
\end{tikzpicture}
\caption{(a) Thick edges carry nonzero couplings, dotted edges carry $J_e=0$. The
shaded plaquette is an isolated diamond: the corners $a,b$ have degree two, while the
terminals $u,w$ have further nonzero couplings. Its sign product is $-1$. (b) Summing
out $\sigma_a,\sigma_b$ gives
$\sum_{s_a,s_b=\pm1}e^{\beta s_a(\sigma_u+\sigma_w)+\beta s_b(\sigma_u-\sigma_w)}=4\cosh2\beta$
for all $\sigma_u,\sigma_w$, so the diamond transmits zero effective coupling at every
$\beta$ (Lemma~\ref{lem:decimation}). Deleting its four edges leaves $a$ and $b$ isolated
and does not change the specification of the remaining spins
(Lemma~\ref{lem:effspec}).}
\label{fig:diamond}
\end{figure}

\emph{Exact cancellation.} Call a plaquette of $\Z^d$ an \emph{isolated diamond} of
$\omega$ if its four edges are open and exactly one of its two diagonal pairs consists
of vertices of $\omega$-degree two (Definition~\ref{def:diamond}). The two degree-two
corners $a,b$ (the \emph{internal pair}) are joined only to the other two corners $u,w$
(the \emph{terminals}), and summing out $\sigma_a,\sigma_b$ produces an effective
interaction $K_P\sigma_u\sigma_w$ in the exponent, where $K_P$ includes the factor
$\beta$. For unit magnitudes
\[
K_P=\tfrac12\,(J_{ua}J_{aw}+J_{ub}J_{bw})\,\log\cosh2\beta ,
\]
which vanishes identically in $\beta$ exactly when the plaquette is frustrated
(Lemma~\ref{lem:decimation} and Figure~\ref{fig:diamond}). A frustrated isolated
diamond therefore transmits no interaction at any temperature. Which diamonds cancel
is decided by $J$ alone; deleting their edges from $\omega(J)$ gives the
\emph{diminished configuration} $\hat\omega(J)$.

\emph{Uniqueness from finite effective clusters.} Distinct isolated diamonds have
disjoint edge sets, and their internal vertices are not adjacent through open edges
(Lemma~\ref{lem:disjoint}). Consequently every Gibbs measure for $J$ induces, off the
internal vertices, a Gibbs measure for the EA specification of the graph $\hat\omega(J)$
(Lemma~\ref{lem:effspec}). If all components of $\hat\omega(J)$ are finite, this forces
uniqueness for every $\beta$ simultaneously (Proposition~\ref{prop:uniqueness}), as for
finite clusters of nonzero couplings \cite[p.~404]{CCF1985}, without any expansion or
temperature-dependent estimate.

\emph{A diminished percolation model.} Given $\omega(J)$, the signs are iid, and the
frustration indicators of distinct isolated diamonds are independent fair coins. Hence
$\hat\omega(J)$ has the law of Bernoulli$(p)$ percolation in which each isolated diamond
is deleted independently with probability $s=\frac12$ (Lemma~\ref{lem:law}). This is a
local \emph{diminishment} of Bernoulli percolation, that is, a local rule that can only
close open edges; hence it has no infinite cluster for $p<p_c$, and the point is a
strict inequality. On the hierarchical lattices of Okuyama and Ohzeki \cite{OO2026}
(Section~\ref{sec:scope}) the dilution induced by the cancellation is independent over the
renormalized bonds, and a direct percolation recursion suffices. On $\Z^d$ the cancelling
diamonds form a dependent, non-monotone local diminishment of Bernoulli percolation, and the
strict inequality of Section~\ref{sec:strict} is needed. Proposition~\ref{prop:strict} shows that the
diminished model is subcritical, with exponential decay, for every $p<p_c+g_ds$. The
proof follows the strategy of Aizenman and Grimmett \cite{AG1991} (see also
\cite{Menshikov1987}), in the form used by Grimmett and Stacey \cite[\S4]{GrimmettStacey1998}
for a non-monotone diminishment of bond percolation: a Russo formula compares the derivatives of a crossing probability in
$p$ and in $s$, and a local surgery converts each edge that is pivotal for the crossing
into a plaquette whose deletion is pivotal. The diminishment is not monotone in $\omega$,
since opening an edge can create or destroy an isolated diamond, and the general
combinatorial lemma of \cite{AG1991} is false as stated \cite{BBR2014}; the surgery must
therefore be built for this rule. This is done in Proposition~\ref{prop:surgery}: inside a
box, the crossing path is rerouted through a planted isolated diamond, which becomes
the only connection through the box (Figure~\ref{fig:surgery}).

\emph{Zero Edwards--Anderson response.} Coupling two replicas destroys the cancellation,
because the replica coupling acts on the internal vertices. The quenched pressure
difference, however, is exactly the cumulant generating function of the overlap under
the \emph{uncoupled} product of two free-boundary Gibbs measures, where the decimation
is exact (Section~\ref{sec:identity}). A dependency-colouring argument then bounds it by
the density of large effective clusters.

\subsection{Explicit windows}\label{sec:windows-intro}

The window of Theorem~\ref{thm:main} can be made much larger, with explicit numerical values. Let
\begin{equation}\label{eq:gstar}
g^*=\frac{1059411733898907047504026797}{90604240507898863756433027512000},
\end{equation}
so that $g^*\in[1.1692738970716\cdot10^{-5},\,1.1692738970717\cdot10^{-5}]$.

\begin{theorem}[Explicit windows]\label{thm:windows}
Theorem~\textup{\ref{thm:main}}, Corollaries~\textup{\ref{cor:newman}}
and~\textup{\ref{cor:thresholds}}, Remarks~\textup{\ref{rem:mattis}}, \textup{\ref{rem:fk}}
and~\textup{\ref{rem:pc}}, and Theorem~\textup{\ref{thm:general}}, the extension to diluted
symmetric laws whose magnitudes have an atom \textup{(}Section~\textup{\ref{sec:scope})}, hold
with $g_d$ replaced by the following values.
\begin{enumerate}
\item[\textup{(i)}] $d=2$: $g_2=2g^*\in[2.3385477941433\cdot10^{-5},\,2.3385477941434\cdot10^{-5}]$,
that is, the window is $(\frac12,\frac12+g^*)$. The proof is computer-assisted
\textup{(}Section~\textup{\ref{sec:lrm})}.
\item[\textup{(ii)}] $d\ge3$: $g_d=2W_d$, where $W_d$ is an explicit expression in $d$ and in
rigorous bounds $p_-<p_c(d)<p_+$ that satisfy the margin condition of
Theorem~\ref{thm:octahedral} \textup{(}for instance $p_+\ge p_c(d)+10^{-6}$, and
$p_-=\frac1{2d}$ or $p_-\le p_c(d)-10^{-6}$\textup{)}, given in \eqref{eq:E81} \textup{(}Theorem~\textup{\ref{thm:octahedral})}.
The proof is by hand, given the cited rigorous bounds on $p_c(d)$
\textup{(}Section~\textup{\ref{sec:octahedral})}. For instance one may take
$g_3=4.6135\cdot10^{-10}$, $g_4=7.4257\cdot10^{-12}$, $g_5=3.1056\cdot10^{-13}$ and
$g_{10}=2.8748\cdot10^{-17}$ \textup{(}Table~\textup{\ref{tab:octahedral})}.
\item[\textup{(iii)}] $d=3$: $g_3=1.481105\cdot10^{-8}$. The proof is computer-assisted
\textup{(}Theorem~\textup{\ref{thm:cube})}.
\end{enumerate}
\end{theorem}

The window of Theorem~\ref{thm:windows}(i) is about $10^{295.8}$ times wider than that of
\eqref{eq:constants}, but it is still far smaller than a heuristic estimate of the true shift
(Remark~\ref{rem:heuristic}); in $d=3$ the windows are wider than that of \eqref{eq:constants}
by thousands of orders of magnitude.\footnote{The statements are monotone in the window, so any
smaller positive value of $g_d$ may be used as well; the displayed decimals are floors of the
exact values.} The computer-assisted parts of (i) and (iii) are finite computations in exact
arithmetic, described in Sections~\ref{sec:lrm} and~\ref{sec:certificates} and
Appendix~\ref{app:certificates}, and reproducible from the companion archive \cite{CodeArchive}; in
$d=2$ the window proved entirely by hand is still that of \eqref{eq:constants}.

The counting behind Proposition~\ref{prop:comparison} pays a factor $2/p_c$ for each of the up to
$K_F$ edges that the surgery may change and a multiplicity $N_12^{K_F+K_Q}$, which is why
\eqref{eq:constants} is tiny. Section~\ref{sec:explicit-general} keeps a surgery, the Russo formula and
the curve argument, but makes the surgery sparse, sums the probabilities of all configurations that
produce a given output exactly, and integrates the cost of switching off nearby deletions along a
curve of variable speed instead of paying a factor $2^{K_Q}$; for an octahedral region this is done
by hand and gives Theorem~\ref{thm:windows}(ii). In $d=2$, Section~\ref{sec:lrm} removes the
surgery: a sparser deletion rule dominates the diminished model, and by planarity the comparisons
it needs along a curve made of two paths reduce to finitely many exact inequalities between counts
of configurations in a box, one for each non-crossing partition of its boundary, checked
exhaustively for $3{,}879{,}876$ boundary conditions of a cell and $323{,}180$ of two smaller boxes.

Theorem~\ref{thm:main}(1)--(3) include $p=p_c$; the proof uses $\theta(p_0)=0$ only at a
subcritical $p_0$, not $\theta(p_c)=0$. Given $\theta(p_c)=0$, known for $d=2$ and $d\ge11$ and
claimed in unrefereed work for every $d$ (Remark~\ref{rem:pc}), the windows extend to their closed
right endpoints, with items (1) and (3) unchanged and item (2) without a rate
(Corollary~\ref{cor:endpoint} in Appendix~\ref{app:endpoint}).

\subsection{Scope and relation to earlier work}\label{sec:scope}

\emph{What the result needs.} The argument needs two atoms: an atom at $0$, which places the
model near $p_c$, and an atom of $|J_e|$, which makes exact cancellation possible.
For $\mu=(1-p)\delta_0+p\nu$ with $\nu$ symmetric, $\nu(\{0\})=0$ and $|\nu|$ having an atom,
Theorem~\ref{thm:general} gives items (1) and (2), and item (3) in its $\Delta_n$ form, for
$p<p_c+g_ds_\nu$, where $s_\nu\in(0,\frac12]$ is the probability that a given isolated
diamond cancels. For non-atomic magnitudes the mechanism is void, in line with the
limitation noted by Okuyama and Ohzeki on hierarchical lattices \cite[p.~4]{OO2026} and
with the physical expectation that for continuous couplings the zero-temperature
spin-glass threshold is $p_c$ \cite[p.~3]{AR2011}. Nothing
is proved for the undiluted $\pm J$ or Gaussian EA model, or at $\beta=\infty$. In
mechanism, the result is a statement of effective subcriticality: after exact
decimation the model is an EA model on a random graph with finite components, although
the $|J|$-graph percolates and the $|J|$-ferromagnet orders. It nevertheless shows that a
symmetric iid law with a percolating $|J|$-graph, an ordered $|J|$-ferromagnet and a
positive density of frustration need not have spin-glass order at any positive
temperature, in any dimension $d\ge2$.

\emph{Physics and hierarchical lattices.} In the physics literature, the paramagnetic phase
of the diluted $\pm J$ model~\eqref{eq:mup} was found to extend beyond $p_c$ at zero
temperature by Bray and Feng \cite{BF1987} (see also \cite{Harris1987,KAAHM1989}), an effect
attributed to exact cancellations between couplings of opposite sign \cite[p.~3]{AR2011}. The
elementary cancellation, between two parallel two-bond paths of opposite sign, already
occurs in the annealed decorated-lattice model of Kasai, Miyazima and Syozi
\cite{KMS1969}, in which a pair of neighbouring spins can be joined by a ferromagnetic and
an antiferromagnetic decorated path, and it is produced by the rule that combines parallel
bonds in zero-temperature reductions \cite[\S III]{Boettcher2003}, \cite[rule~R3]{AR2011}.
J\"org and Ricci-Tersenghi \cite{JRT2008}
studied the model~\eqref{eq:mup} at very low temperature. On hierarchical
lattices they argued that exact cancellations in the first decimation steps give
$p_c<p_{\rm SG}$ for frustrated models with discrete couplings. In three dimensions they
applied reduction rules for sites of degree one and two, keeping terms of order $T$, and
found numerically that ``exact cancellations also in 3D lead to $p_c<p_{\rm SG}$''
\cite[p.~4]{JRT2008}.\footnote{They also argued that the zero-temperature threshold
$p^*\approx0.272$ obtained from ground states by Boettcher \cite{Boettcher2004} is an
unphysical fixed point, with $p_{\rm SG}<p^*$.} Angelini and Ricci-Tersenghi \cite{AR2011}
extended the reduction and located $p_{\rm SG}$ numerically in $d=3$
(Remark~\ref{rem:heuristic}). Corollary~\ref{cor:thresholds} is a
rigorous counterpart of the inequality $p_c<p_{\rm SG}$ on $\Z^d$, for every $d\ge2$, with
$p_{\rm SG}$ defined through uniqueness at all positive temperatures. Okuyama and Ohzeki
\cite{OO2026} proved the same mechanism rigorously on Migdal--Kadanoff hierarchical
lattices with even branching number and symmetric binary couplings: one exact
renormalization step produces a zero effective coupling with positive probability, and
when the induced dilution exceeds the hierarchical percolation threshold,
$\E\langle\sigma_A\sigma_B\rangle_n^2$ decays exponentially in the distance between the
endpoints at every temperature \cite[Thm.~1]{OO2026}, also at zero temperature and with
no stiffness \cite[Thms.~2--3]{OO2026}.

\emph{Quantitative strict inequalities.} Strict inequalities between critical points of the
Menshikov and Aizenman--Grimmett type can in principle be made quantitative
\cite[p.~602]{Menshikov1987}, \cite[p.~1791]{GrimmettStacey1998}, \cite[p.~5]{MartineauSevero2019}.\footnote{Grimmett
and Stacey found that the resulting bounds ``seem to be of limited interest''
\cite[p.~1791]{GrimmettStacey1998}.} Zuev computed such a bound for site percolation on the square
lattice, $p_c\ge1-(1/2)^{37/36}\approx0.5095$, from an explicit local map of multiplicity $36$
\cite[p.~608]{Zuev1987}. Theorem~\ref{thm:windows} carries this out for the
isolated-frustrated-diamond diminishment. We are not aware of an earlier explicit bound on the
critical point of a configuration-dependent diminishment of $\Z^d$.

\emph{Other rigorous results.} De Santis \cite[Thm.~1]{DeSantis2001} proved that for
iid $\pm1$ couplings without dilution, the EA uniqueness region is almost surely strictly
larger in $\beta$ than that of the $|J|$-ferromagnet, which is then the Ising ferromagnet on
$\Z^d$; Campanino \cite{Campanino1998} had proved the analogous strict inequality for
spin-flip symmetry breaking. Thus, at some temperatures below the Ising critical
temperature, a percolating $|J|$-graph, an ordered $|J|$-ferromagnet and frustration already
coexist with EA uniqueness. Theorem~\ref{thm:main} is of a
different kind: a strict inequality in the dilution parameter, uniform in $\beta$,
obtained through exact cancellation, so that EA uniqueness holds at every positive
temperature, including all those at which the $|J|$-ferromagnet is ordered; neither result
implies the other. De Santis and
Gandolfi \cite{DSG1999} proved that, as soon as $\Pp(J_e\ne0)>p_c(d)$, there is a finite
$\beta$ at which their frustrated random-cluster measure percolates for almost every $J$;
combined with Theorem~\ref{thm:main} this gives frustrated random-cluster percolation without a
phase transition (Remark~\ref{rem:fk}).

\subsection{Organization}\label{sec:organization}

Theorem~\ref{thm:main}(1) combines three ingredients, assembled in Section~\ref{sec:reduction}:
exact decimation (Section~\ref{sec:diamonds}), by which finite diminished clusters force
uniqueness at every $\beta$ (Proposition~\ref{prop:uniqueness}); the law identity
(Lemma~\ref{lem:law}); and subcriticality of the diminished model
(Proposition~\ref{prop:strict}), the main difficulty, proved in Section~\ref{sec:strict} by a
Russo formula, the curve argument and a local surgery. Items (2)--(3), including the existence of
the quenched two-replica pressure and the composite odd channels, are proved in
Section~\ref{sec:response} and use Proposition~\ref{prop:strict} only through
Remark~\ref{rem:interface}; item (4), largely classical, is Section~\ref{sec:backbone}, which
also proves Corollary~\ref{cor:thresholds}. Sections~\ref{sec:explicit-general} ($d\ge3$)
and~\ref{sec:lrm} ($d=2$) re-establish Remark~\ref{rem:interface} with the windows of
Theorem~\ref{thm:windows}; the proofs of Theorems~\ref{thm:main} and~\ref{thm:general} with the
constant \eqref{eq:constants} do not use them, and a reader interested only in the qualitative
statement may skip them. Section~\ref{sec:general} treats atomic laws and
Section~\ref{sec:discussion} open problems. Appendix~\ref{app:constants} gives constants,
certificates and computational checks, Appendix~\ref{app:endpoint} the closed endpoints and
$\theta(p_c)=0$, and Appendix~\ref{app:deferred} deferred routine proofs and degenerate cases.

\section{Isolated diamonds and exact decimation}\label{sec:diamonds}

This section isolates the local mechanism. Isolated diamonds (Definition~\ref{def:diamond}) are
edge-disjoint and do not interact (Lemma~\ref{lem:disjoint}), and summing out the internal pair of
a frustrated one gives zero effective coupling at every $\beta$ (Lemma~\ref{lem:decimation}).
Deleting the frustrated ones gives the diminished configuration $\hat\omega(J)$
(Definition~\ref{def:activation}), whose finite components Section~\ref{sec:reduction} turns into
uniqueness.

\subsection{Notation}\label{sec:notation}

Throughout, $|x|=\max_i|x_i|$ is the $\ell^\infty$ norm, $B_r(c)=\{v:|v-c|\le r\}$ is the
ball and $S_r(c)=\{v:|v-c|=r\}$ the \emph{shell}, with $B_r=B_r(0)$ and $S_r=S_r(0)$;
$e_1,\dots,e_d$ are the unit vectors, and $N[x]$ denotes $x$ together with its $2d$
neighbours. $\Edges$ is the set of nearest-neighbour edges of $\Z^d$. A \emph{plaquette}
$P$ is a unit square, with corners $c_0,c_1,c_2,c_3$ in cyclic order and edges
$\{c_k,c_{k+1}\}$ (indices mod $4$). Its two \emph{diagonal pairs} are $\{c_0,c_2\}$ and
$\{c_1,c_3\}$, and every edge of $P$ joins the two diagonal pairs. We write $V(P)$ for
the corner set, $E(P)$ for the edge set and $\Plaq$ for the set of plaquettes. For
$\omega\in\{0,1\}^{\Edges}$ an edge $f$ is \emph{open} if $\omega_f=1$, and
$\deg_\omega(v)$ is the number of open edges at $v$; we identify $\omega$ with its set of
open edges when convenient. For $P\in\Plaq$, $N(P)$ is the set of edges with at least one
endpoint in $V(P)$, and for $\Lambda\subset\Z^d$, $F(\Lambda)$ is the set of edges with at
least one endpoint in $\Lambda$. A \emph{path} is a finite sequence of distinct vertices in
which consecutive vertices are adjacent, and $X\leftrightarrow Y$ in an edge set means
that some path using only edges of that set joins $X$ to $Y$. For a path $\gamma$ we write
$E(\gamma)$ for its edge set and $\gamma^{-1}$ for its reversal; $\gamma\oplus\gamma'$ is the
concatenation when $\gamma$ ends where $\gamma'$ starts, and $\gamma[a,b]$ is the subpath of
$\gamma$ from $a$ to $b$.

\subsection{Isolated diamonds}\label{sec:isolated}

\begin{definition}[Isolated diamond]\label{def:diamond}
Let $\omega\in\{0,1\}^{\Edges}$. A plaquette $P\in\Plaq$ is an \emph{isolated diamond} of
$\omega$ if (i) its four edges are open, and (ii) \emph{exactly one} of its diagonal pairs
consists of two vertices of $\omega$-degree $2$. That pair is the \emph{internal pair}
$\intr(P)=\{a_P,b_P\}$, and the other pair is the \emph{terminal pair}
$\ter(P)=\{u_P,w_P\}$. We write $\Dia(\omega)$ for the set of isolated diamonds. (If both
diagonal pairs have degree $2$, then $P$ is a $4$-cycle component of $\omega$, and it is
excluded.)
\end{definition}

\begin{lemma}[Locality of the diamond status]\label{lem:locality-diamond}
Whether $P\in\Dia(\omega)$, and its internal and terminal pairs, depend only on
$\omega|_{N(P)}$.
\end{lemma}

\begin{proof}
The edges of $P$ and all edges at its corners lie in $N(P)$.
\end{proof}

\begin{lemma}[Disjointness of isolated diamonds]\label{lem:disjoint}
Let $P\ne P'$ belong to $\Dia(\omega)$.
\begin{enumerate}
\item[\textup{(a)}] An internal vertex $a$ of $P$ has exactly two open edges, both in $P$;
they join $a$ to $u_P$ and $w_P$.
\item[\textup{(b)}] $a\notin V(P')$: internal vertices belong to no other isolated
diamond, neither as internal nor as terminal vertices.
\item[\textup{(c)}] $P$ and $P'$ share no edge, and $\intr(P)\cap\intr(P')=\emptyset$.
\item[\textup{(d)}] Every vertex is a terminal of at most $d$ isolated diamonds.
\item[\textup{(e)}] Distinct internal vertices are never joined by an open edge.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\deg_\omega(a)=2$, and $a$ has two open edges of $P$. (b) If $a\in V(P')$, then $P'$ has
two open edges at $a$, so they are the two edges of $P$ at $a$. These are perpendicular,
and two perpendicular edges at a vertex lie in a unique plaquette; hence $P'=P$. (c) Every
edge of $P$ has an endpoint in $\intr(P)$, so a shared edge would put an internal vertex of
$P$ into $V(P')$, contradicting (b). (d) Each isolated diamond with terminal $u$ uses two of
the at most $2d$ open edges at $u$, and these pairs are disjoint by (c). (e) By (a), an
internal vertex has open edges only to the terminals of its own diamond, and by (b) these
are not internal.
\end{proof}

\begin{lemma}[Exact decimation]\label{lem:decimation}
Let $P\in\Dia(\omega(J))$ have internal vertices $a,b$, terminals $u,w$, and nonzero
couplings on its edges. For $\beta\ge0$ and $\sigma_u,\sigma_w\in\{-1,1\}$,
\begin{equation}\label{eq:decimation}
\sum_{s_a,s_b=\pm1}e^{\beta s_a(J_{ua}\sigma_u+J_{aw}\sigma_w)+\beta s_b(J_{ub}\sigma_u+J_{bw}\sigma_w)}
=C_P\,e^{K_P\sigma_u\sigma_w},
\end{equation}
where $C_P>0$ and
\[
K_P=\artanh\big(\tanh(\beta J_{ua})\tanh(\beta J_{aw})\big)
+\artanh\big(\tanh(\beta J_{ub})\tanh(\beta J_{bw})\big).
\]
\begin{enumerate}
\item[\textup{(i)}] For unit magnitudes, $K_P=\frac12(\epsilon_1+\epsilon_2)\log\cosh2\beta$,
where $\epsilon_1=J_{ua}J_{aw}$ and $\epsilon_2=J_{ub}J_{bw}$. Hence $K_P\equiv0$ on
$(0,\infty)$ if and only if $\epsilon_1\epsilon_2=-1$, that is, if and only if $P$ is
\emph{frustrated}. In that case the left side of \eqref{eq:decimation} equals
$4\cosh2\beta$ for all $\sigma_u,\sigma_w$.
\item[\textup{(ii)}] In general, $K_P(\beta)=0$ for all $\beta>0$ if and only if
$\sgn(J_{ua}J_{aw})=-\sgn(J_{ub}J_{bw})$ and $\{|J_{ua}|,|J_{aw}|\}=\{|J_{ub}|,|J_{bw}|\}$
as multisets.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $x,y$ be the two couplings at one internal vertex. Summing its spin gives
$2\cosh(\beta(x\sigma_u+y\sigma_w))=C\,e^{k\sigma_u\sigma_w}$ with
$e^{2k}=\cosh\beta(x+y)/\cosh\beta(x-y)$, and therefore
\[
\tanh k=\frac{\cosh\beta(x+y)-\cosh\beta(x-y)}{\cosh\beta(x+y)+\cosh\beta(x-y)}
=\tanh(\beta x)\tanh(\beta y).
\]
The exponent on the left of \eqref{eq:decimation} is the sum of a term in $s_a$ and a
term in $s_b$, so the double sum factorizes into two such single sums, which gives
\eqref{eq:decimation}.

(i) If $|x|=|y|=1$, then $2\cosh(\beta(x\sigma_u+y\sigma_w))=2\cosh(\beta(1+xy\sigma_u\sigma_w))$,
which is $2\cosh2\beta$ if $xy\sigma_u\sigma_w=1$ and $2$ otherwise. So
$k=\frac12xy\log\cosh2\beta$ and $C=2\sqrt{\cosh2\beta}$, and the claims follow.

(ii) The function $\artanh$ is odd and injective, and $\tanh(\beta x)\tanh(\beta y)>0$ for
$x,y,\beta>0$. Hence $K_P\equiv0$ if and only if the two path signs are opposite and the
functions $\beta\mapsto\tanh(\beta x)\tanh(\beta y)$ associated with the magnitudes of the
two paths coincide. Since
$\tanh(\beta x)\tanh(\beta y)=xy\beta^2-\frac13xy(x^2+y^2)\beta^4+O(\beta^6)$, coincidence
forces equal products $xy$ and equal sums $x^2+y^2$, hence equal multisets. The converse
is clear.
\end{proof}

The formula for $K_P$ is the standard series--parallel decimation: it is the case of two
branches of length two of the Migdal--Kadanoff renormalization equation
\cite[(4)]{OO2026}, and the cancellation in (i) is the one recalled in
Section~\ref{sec:scope}.\footnote{The identities of Lemma~\ref{lem:decimation} were also confirmed
symbolically (Appendix~\ref{app:checks}).}

\begin{definition}[Activation and the diminished configuration]\label{def:activation}
For $J\in\R^{\Edges}$, a diamond $P\in\Dia(\omega(J))$ is \emph{activated} if
$K_P(\beta,J)=0$ for all $\beta>0$; for $\mu_p$ this means that $P$ is frustrated
(Lemma~\ref{lem:decimation}(i)). Let $\Act(J)$ be the set of activated diamonds,
$I(J)=\bigcup_{P\in\Act(J)}\intr(P)$, and $V^\eff=V^\eff(J)=\Z^d\setminus I(J)$, the
\emph{effective vertex set}. The \emph{diminished configuration} is
\[
\hat\omega(J)=\omega(J)\setminus\bigcup_{P\in\Act(J)}E(P).
\]
\end{definition}

Activation does not depend on $\beta$. For nonnegative couplings, such as $|J|$, every
$K_P(\beta)$ with $\beta>0$ is positive, so no diamond is activated.

\begin{lemma}[Components of the diminished configuration]\label{lem:components}
The edges of $\hat\omega(J)$ are exactly the open edges with both endpoints in $V^\eff(J)$,
and every $a\in I(J)$ is isolated in $\hat\omega(J)$. Hence the components of
$\hat\omega(J)$ are the singletons $\{a\}$, $a\in I(J)$, together with the components of the
\emph{effective graph} $G^\eff=(V^\eff,\{e\subseteq V^\eff:J_e\ne0\})$.
\end{lemma}

\begin{proof}
Every edge of an activated diamond has an endpoint in $I(J)$. Conversely, an open edge at
$a\in I(J)$ is an edge of the diamond of $a$ (Lemma~\ref{lem:disjoint}(a)).
\end{proof}

\section{Reduction to the effective graph}\label{sec:reduction}

This section shows that exact decimation reduces uniqueness at every temperature to a
percolation statement about the diminished configuration, and formulates that
statement as Proposition~\ref{prop:strict}.

\subsection{Uniqueness from finite effective clusters}\label{sec:finite}

\begin{proposition}[Uniqueness at every temperature]\label{prop:uniqueness}
Let $J\in\R^{\Edges}$ be such that every component of $\hat\omega(J)$ is finite. Then
$|\Gibbs(\beta,J)|=1$ for every $\beta\ge0$, and the unique Gibbs measure $\mu_{\beta,J}$,
with expectation $\langle\cdot\rangle_{\beta,J}$, is the law of the configuration $\sigma$
constructed as follows.
\begin{itemize}
\item The restrictions $\sigma_C$ to the components $C$ of $G^\eff$, which are finite by
Lemma~\textup{\ref{lem:components}}, are independent, with laws
$\pi_C(\sigma_C)\propto\exp(\beta\sum_{e=\{x,y\}\subseteq C}J_e\sigma_x\sigma_y)$.
\item Given $\sigma_{V^\eff}$, the spins $\sigma_v$, $v\in\intr(P)$, $P\in\Act(J)$, are
independent, with $\sigma_v\sim\kappa_v(\,\cdot\mid\sigma_{u_P},\sigma_{w_P})$, where
$\kappa_v(s\mid\sigma_u,\sigma_w)\propto\exp\big(\beta s(J_{uv}\sigma_u+J_{vw}\sigma_w)\big)$.
\end{itemize}
The measure $\mu_{\beta,J}$ is invariant under the global spin flip.
\end{proposition}

The heart of the proof is that the decimation of Lemma~\ref{lem:decimation} is exact at
the level of conditional probabilities, for an arbitrary Gibbs measure.

\begin{lemma}[Exact effective specification]\label{lem:effspec}
Let $J\in\R^{\Edges}$, $\beta\ge0$ and $\mu\in\Gibbs(\beta,J)$, and let $\nu$ be the
marginal of $\mu$ on $\{-1,1\}^{V^\eff}$. For every finite $\Lambda\subset V^\eff$,
$\nu$-almost surely,
\[
\nu\big(\sigma_\Lambda=s_\Lambda\mid\mathcal F_{V^\eff\setminus\Lambda}\big)
=\gamma^\eff_\Lambda(s_\Lambda\mid\sigma_{V^\eff\setminus\Lambda})
:=\frac1Z\exp\Big(\beta\sum_{e=\{x,y\}\subseteq V^\eff,\ e\cap\Lambda\ne\emptyset}J_e\,s_xs_y\Big),
\]
where $s=\sigma$ off $\Lambda$ and $Z$ normalizes. That is, $\nu$ is a Gibbs measure for the
EA specification of the graph $G^\eff$.
\end{lemma}

\begin{proof}
Let $I(\Lambda)=\bigcup\{\intr(P):P\in\Act(J),\ \ter(P)\cap\Lambda\ne\emptyset\}$, a finite
set by Lemma~\ref{lem:disjoint}(d), and $\Lambda^+=\Lambda\cup I(\Lambda)$. The edges with
nonzero coupling that meet $\Lambda^+$ split into two disjoint classes: (a) edges
$e\subseteq V^\eff$ meeting $\Lambda$, and (b) the edges of the diamonds $P\in\Act(J)$ with
$\ter(P)\cap\Lambda\ne\emptyset$. Indeed, an edge meeting $I(\Lambda)$ is an edge of its
diamond (Lemma~\ref{lem:disjoint}(a)); an edge meeting $\Lambda$ with an endpoint
$a\in I(J)\setminus I(\Lambda)$ would join $a$ to a terminal of the diamond of $a$ lying in
$\Lambda$, forcing $a\in I(\Lambda)$. Terminals lie in $V^\eff$
(Lemma~\ref{lem:disjoint}(b)), and the two classes are disjoint because every edge of class
(b) has an endpoint in $I(J)$.

In the DLR equation for $\Lambda^+$, the sum over $s_{I(\Lambda)}$ factorizes over the
diamonds of class (b) (Lemma~\ref{lem:disjoint}(c),(e)), and each factor is the constant
$C_P$ of \eqref{eq:decimation}, because $K_P=0$. Hence
$\mu(\sigma_\Lambda=s_\Lambda\mid\mathcal F_{(\Lambda^+)^c})
=\gamma^\eff_\Lambda(s_\Lambda\mid\sigma_{V^\eff\setminus\Lambda})$. The right side is
$\mathcal F_{V^\eff\setminus\Lambda}$-measurable, and $V^\eff\setminus\Lambda\subset(\Lambda^+)^c$
because $I(\Lambda)\cap V^\eff=\emptyset$. The tower property gives the claim.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:uniqueness}]
\emph{Effective uniqueness.} Let $C$ be a component of $G^\eff$. No edge of $G^\eff$ leaves
$C$, so Lemma~\ref{lem:effspec} with $\Lambda=C$ gives
$\nu(\sigma_C=s\mid\mathcal F_{V^\eff\setminus C})=\pi_C(s)$. For distinct components
$C_1,\dots,C_k$, induction on $k$ gives
$\nu(\sigma_{C_1}=s_1,\dots,\sigma_{C_k}=s_k)=\prod_j\pi_{C_j}(s_j)$. Cylinder events
determine $\nu$, so $\nu=\bigotimes_C\pi_C$.

\emph{Lifting.} Let $P_1,\dots,P_k\in\Act(J)$ and $I_k=\bigcup_j\intr(P_j)$. The only nonzero
couplings touching $I_k$ are the edges of $P_1,\dots,P_k$ (Lemma~\ref{lem:disjoint}(a)), and
there is no coupling inside $I_k$ (Lemma~\ref{lem:disjoint}(e)). The DLR equation for $I_k$
therefore gives
$\mu(\sigma_{I_k}=t\mid\mathcal F_{I_k^c})=\prod_j\prod_{v\in\intr(P_j)}\kappa_v(t_v\mid\sigma_{u_{P_j}},\sigma_{w_{P_j}})$.
This kernel depends only on $\sigma_{V^\eff}$. So for every cylinder event $G$ on
$V^\eff$, $\mu(G\cap\{\sigma_{I_k}=t\})=\int_G\prod\kappa\,d\nu$, which is determined by
$\nu$. These events generate the product $\sigma$-algebra, so $\mu$ is determined:
$|\Gibbs(\beta,J)|\le1$, and $|\Gibbs(\beta,J)|\ge1$ by existence.

\emph{Flip invariance.} The global flip maps $\Gibbs(\beta,J)$ to itself (zero field, pair
interactions), so the unique Gibbs measure is flip invariant.
\end{proof}

For the correlation estimates, let $C(x)$ denote the component of $x$ in $\hat\omega(J)$,
and put $R(x)=\{C(x)\}$ for $x\in V^\eff$ and $R(x)=\{C(u_P),C(w_P)\}$ for
$x\in\intr(P)$, $P\in\Act(J)$.

\begin{corollary}[Correlation structure]\label{cor:corr}
Under the hypothesis of Proposition~\ref{prop:uniqueness}, if
$R(x)\cap R(y)=\emptyset$, then $\langle\sigma_x\sigma_y\rangle_{\beta,J}=0$. In general
\[
|\langle\sigma_x\sigma_y\rangle_{\beta,J}|\le
\1\{\exists\,\tilde x\in N[x],\ \tilde y\in N[y]:\ \tilde y\in C(\tilde x)\}.
\]
\end{corollary}

\begin{proof}
In the construction of Proposition~\ref{prop:uniqueness}, write the spin of an internal
vertex $v$ as $\sigma_v=F_v(U_v;\sigma_{u_P},\sigma_{w_P})$ with independent uniform variables
$U_v$ on $[0,1]$, where $F_v$ is a measurable map such that $F_v(U;s_u,s_w)$ has law
$\kappa_v(\,\cdot\mid s_u,s_w)$ when $U$ is uniform. Then $\sigma_x$ and $\sigma_y$ are functions of disjoint families of independent
inputs, and each has mean zero by flip invariance. For the second claim, if
$R(x)\cap R(y)\ne\emptyset$ then some $\tilde x\in N[x]$ and $\tilde y\in N[y]$ lie in one
component, because the terminals of a diamond are neighbours of its internal
vertices.\footnote{Exact enumeration in small boxes confirms this structure
(Appendix~\ref{app:checks}).}
\end{proof}

\subsection{The diminished percolation model}\label{sec:dimmodel}

Let $\Omega=\{0,1\}^{\Edges}\times\{0,1\}^{\Plaq}\ni\xi=(\omega,\alpha)$, and let
$\PP_{p,s}=\mathrm{Bern}(p)^{\otimes\Edges}\otimes\mathrm{Bern}(s)^{\otimes\Plaq}$. Define
\begin{equation}\label{eq:eta}
\eta(\omega,\alpha)_f=\omega_f\prod_{P\ni f}\big(1-\alpha_P\1\{P\in\Dia(\omega)\}\big),
\qquad f\in\Edges,
\end{equation}
which deletes the edges of those isolated diamonds $P$ with $\alpha_P=1$. For $L\ge1$ let
\[
\Cross_L=\{0\leftrightarrow S_L\text{ in }\eta(\omega,\alpha)\},\qquad
\theta_L(p,s)=\PP_{p,s}(\Cross_L),\qquad
\theta^\dimi(p,s)=\PP_{p,s}(0\leftrightarrow\infty\text{ in }\eta(\omega,\alpha)).
\]
The events $\Cross_L$ decrease in $L$ with intersection $\{0\leftrightarrow\infty\}$, so
$\theta^\dimi=\lim_L\theta_L$. Since $\eta\le\omega$, we have $\theta^\dimi(p,s)\le\theta(p)$
and $\theta_L(p,s)\le P_p(0\leftrightarrow S_L)$; at $s=0$, $\eta=\omega$ almost surely. The map
$\eta$ is decreasing in $\alpha$ but \emph{not monotone} in $\omega$: opening an edge can
destroy an isolated diamond, and thereby restore its edges, or complete one, and thereby
remove them.

\begin{lemma}[Law identity]\label{lem:law}
For $J\sim\mu_p^{\otimes\Edges}$, the pair $(\omega(J),\hat\omega(J))$ has the law of
$(\omega,\eta(\omega,\alpha))$ under $\PP_{p,1/2}$.
\end{lemma}

\begin{proof}
Given $\omega(J)$, the signs of the open edges are iid fair. The frustration indicators of
the $P\in\Dia(\omega)$ are functions of the products of four signs over pairwise disjoint
edge sets (Lemma~\ref{lem:disjoint}(c)), hence iid Bernoulli$(\frac12)$ given $\omega$.
Under $\PP_{p,1/2}$, the variables $(\alpha_P)_{P\in\Dia(\omega)}$ are iid
Bernoulli$(\frac12)$ given $\omega$. In both cases the second component is $\omega$ minus
the edges of the selected diamonds, so the conditional laws given $\omega$ agree, and so do
the joint laws.
\end{proof}

\subsection{The central proposition}\label{sec:central}

\begin{proposition}[Subcriticality of the diminished model]\label{prop:strict}
Let $d\ge2$ and $s\in[0,\frac12]$.
\begin{enumerate}
\item[\textup{(a)}] $\theta^\dimi(p,s)=0$ for every $p<p_c+g_ds$.
\item[\textup{(b)}] If $p\in[p_c,p_c+g_ds]$ and $L\ge10$, then
$\theta_L(p,s)\le P_{p-g_ds}(0\leftrightarrow S_L)$, and this is at most $e^{-\psi(p-g_ds)L}$ when
$p<p_c+g_ds$.
\item[\textup{(c)}] If $p<p_c$, then $\theta_L(p,s)\le P_p(0\leftrightarrow S_L)\le e^{-\psi(p)L}$
for every $L\ge1$.
\end{enumerate}
Here $\psi(q)>0$, for $q<p_c$, is the exponential rate of subcritical Bernoulli bond
percolation \cite[Thm.~5.4]{Grimmett1999}, \cite{AB1987,Menshikov1986}.\footnote{The cited
theorem is stated for $\ell^1$-spheres. Since every vertex $v$ with $|v|=L$ has $\ell^1$-norm at
least $L$, a path from $0$ to $S_L$ crosses the $\ell^1$-sphere of radius $L$, so the bound
applies to $S_L$.}
\end{proposition}

The constant $g_d$ is uniform in $s\in[0,\frac12]$ and in $p$ over the range used in the proof.
For $s>0$ the point $p=p_c$ corresponds to $p-g_ds<p_c$, so no input at $p_c$ is used; at the
closed right endpoint $p=p_c+g_ds$ of (b) the comparison ends at $p_c$, which
Appendix~\ref{app:endpoint} uses. Proposition~\ref{prop:strict} is proved in
Section~\ref{sec:strict}. It already gives item (1) of the main theorem.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main}(1)}, given Proposition~\textup{\ref{prop:strict}}]
Let $p<p_c+g_d/2$. By Lemma~\ref{lem:law} and Proposition~\ref{prop:strict}(a) with
$s=\frac12$, the probability that $0$ lies in an infinite component of $\hat\omega(J)$ is
$\theta^\dimi(p,\frac12)=0$. By translation invariance and a countable union, the event
$U=\{\text{every component of }\hat\omega(J)\text{ is finite}\}$ has probability one. It does
not depend on $\beta$, since activation means $K_P\equiv0$ on $(0,\infty)$, that is,
frustration (Lemma~\ref{lem:decimation}(i)). On $U$, Proposition~\ref{prop:uniqueness}
gives $|\Gibbs(\beta,J)|=1$ for every $\beta\ge0$.
\end{proof}

\begin{remark}[What the rest of the proof uses]\label{rem:interface}
Sections~\ref{sec:response} and~\ref{sec:general} use Proposition~\ref{prop:strict} only through
the following two facts, at $s=\frac12$ in Section~\ref{sec:response} and at
$s=s_\nu\in(0,\frac12]$ in Section~\ref{sec:general}, for every $p$ in the respective window:
$\theta^\dimi(p,s)=0$, and a bound $\theta_L(p,s)\le C_1e^{-c_1L}$ for all $L\ge1$, with
$C_1,c_1\in(0,\infty)$ depending only on $(d,p,s)$. Proposition~\ref{prop:strict} gives them for
$p<p_c+g_ds$, with $c_1=\psi(p-g_ds)$ if $p\ge p_c$ and $c_1=\psi(p)$ if $p<p_c$.
Sections~\ref{sec:explicit-general} and~\ref{sec:lrm} establish both facts, at $s=\frac12$ and at
$s=s_\nu$, for the windows of Theorem~\ref{thm:windows}.
\end{remark}

\section{Strict inequality for the diamond diminishment}\label{sec:strict}

This section proves Proposition~\ref{prop:strict}. Section~\ref{sec:russo} proves a
Russo formula for the non-monotone map $\eta$. Section~\ref{sec:curve} states the
derivative comparison, Proposition~\ref{prop:comparison}, and deduces
Proposition~\ref{prop:strict} from it by the curve argument of Aizenman and Grimmett.
Sections~\ref{sec:locality}--\ref{sec:counting} prove Proposition~\ref{prop:comparison}:
a locality lemma, the surgery boxes and a routing lemma in the shell, the surgery map,
and the counting. Section~\ref{sec:AG} compares the argument with its precedents. The argument is
entirely by hand and gives the constant \eqref{eq:constants}. Section~\ref{sec:explicit-general}
sharpens the derivative comparison, and runs the curve at variable speed, to obtain the windows of
Theorem~\ref{thm:windows}(ii) and~(iii). Section~\ref{sec:lrm} obtains the window of
Theorem~\ref{thm:windows}(i) from a sparser deletion rule that dominates the diminished model,
with its own Russo formula, a two-path curve and exact local comparisons.

\subsection{Finite dependence and a Russo formula}\label{sec:russo}

\begin{lemma}[Finite dependence]\label{lem:finite}
The event $\Cross_L$ depends only on $\omega_f$ for edges $f$ with both endpoints in
$B_{L+2}$ and on $\alpha_P$ for plaquettes $P$ with $V(P)\subset B_{L+1}$. In particular,
$\theta_L$ is a polynomial in $(p,s)$.
\end{lemma}

\begin{proof}
A path from $0$ to $S_L$, stopped at its first vertex in $S_L$, uses only edges with both
endpoints in $B_L$. For such an edge $f$, $\eta(\omega,\alpha)_f$ depends on $\omega_f$ and,
for the plaquettes $P\ni f$, which satisfy $V(P)\subset B_{L+1}$, on $\alpha_P$ and on
$\omega|_{N(P)}$ (Lemma~\ref{lem:locality-diamond}); the edges of $N(P)$ have both
endpoints in $B_{L+2}$.
\end{proof}

For $\xi=(\omega,\alpha)$ and $b\in\{0,1\}$, let $\omega^{e,b}$ be $\omega$ with $\omega_e$ set
to $b$, define $\alpha^{P,b}$ likewise, and write $\xi^{e,b}=(\omega^{e,b},\alpha)$.
\begin{itemize}
\item An edge $e$ is \emph{$(+)$-pivotal} in $\xi$ if $(\omega^{e,1},\alpha)\in\Cross_L$ and
$(\omega^{e,0},\alpha)\notin\Cross_L$; it is \emph{$(-)$-pivotal} if the reverse holds.
\item A plaquette $P$ is \emph{s-pivotal} in $\xi$ if $(\omega,\alpha^{P,0})\in\Cross_L$ and
$(\omega,\alpha^{P,1})\notin\Cross_L$.
\end{itemize}
These events do not depend on the pivot's own coordinate.

\begin{lemma}[Russo formula for a non-monotone map]\label{lem:russo}
For $(p,s)\in[0,1]^2$ and $L\ge1$,
\begin{align*}
\partial_p\theta_L&=\sum_e\big[\PP_{p,s}(e\ (+)\textup{-piv.})-\PP_{p,s}(e\ (-)\textup{-piv.})\big]
\le\sum_e\PP_{p,s}(e\ (+)\textup{-piv.}),\\
\partial_s\theta_L&=-\sum_P\PP_{p,s}(P\ \textup{s-piv.}).
\end{align*}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:finite}, $\theta_L$ is a multi-affine function of the parameters of
finitely many coordinates, all of which are then set equal to $p$ (edges) or $s$
(plaquettes). For an edge coordinate $e$ with its own parameter $p_e$,
$\partial_{p_e}\PP(\Cross_L)=\PP(\xi^{e,1}\in\Cross_L)-\PP(\xi^{e,0}\in\Cross_L)$, which is the
$(+)$-pivotal minus the $(-)$-pivotal probability of $e$. The chain rule gives the first
formula; no monotonicity is needed. For a plaquette coordinate, $\eta$ is decreasing in
$\alpha$ and $\Cross_L$ is increasing in $\eta$, so switching $\alpha_P$ on can never create a
connection, and the same computation gives the second formula.
\end{proof}

Dropping the $(-)$-pivotal term is how the non-monotonicity of $\eta$ in $\omega$ is
absorbed, as in \cite[(4.3)--(4.4)]{GrimmettStacey1998}.

\subsection{Derivative comparison and the curve argument}\label{sec:curve}

\begin{proposition}[Derivative comparison]\label{prop:comparison}
For $L\ge10$, $p\in[p_c/2,(1+p_c)/2]$ and $s\in[0,\frac12]$,
\begin{equation}\label{eq:comparison}
\sum_e\PP_{p,s}(e\ (+)\textup{-piv.})\le g_d^{-1}\sum_P\PP_{p,s}(P\ \textup{s-piv.}).
\end{equation}
\end{proposition}

Proposition~\ref{prop:comparison} is proved in Section~\ref{sec:counting}, using the
surgery of Proposition~\ref{prop:surgery}. It implies Proposition~\ref{prop:strict} by
integrating along a line of slope $g_d$ in the $(p,s)$-plane.

\begin{proof}[Proof of Proposition~\textup{\ref{prop:strict}}, given Proposition~\textup{\ref{prop:comparison}}]
Part (c), and part (a) for $p<p_c$, follow from $\eta\le\omega$ and
\cite[Thm.~5.4]{Grimmett1999}. Let $p\in[p_c,p_c+g_ds]$. If $s=0$, then $p=p_c$ and (b) holds
with equality, since $\eta=\omega$ almost surely at $s=0$. Let $s>0$, and put
$p_0=p-g_ds\in[p_c-g_d/2,p_c]$. Since $g_d\le(p_c/2)^{K_F}\le p_c/2$, we have
$p_0\ge p_c/2$, and for $t\in[0,s]$,
\[
p_c/2\le p_0+g_dt\le p\le p_c+g_d/2\le(1+p_c)/2 .
\]
Fix $L\ge10$ and let $f(t)=\theta_L(p_0+g_dt,t)$, a polynomial in $t$. By
Lemma~\ref{lem:russo} and Proposition~\ref{prop:comparison},
\[
f'(t)=g_d\,\partial_p\theta_L+\partial_s\theta_L
\le g_d\sum_e\PP(e\ (+)\textup{-piv.})-\sum_P\PP(P\ \textup{s-piv.})\le0 .
\]
Hence $\theta_L(p,s)=f(s)\le f(0)=\theta_L(p_0,0)=P_{p_0}(0\leftrightarrow S_L)$, because
$\eta=\omega$ almost surely at $s=0$. This is (b); the comparison uses only that the curve lies in
the range of Proposition~\ref{prop:comparison}, not that $p_0<p_c$, so it covers $p_0=p_c$. If
$p<p_c+g_ds$, then $p_0<p_c$, and the exponential bound follows from
\cite[Thm.~5.4]{Grimmett1999}. For $p<p_c+g_ds$, letting $L\to\infty$ then gives
$\theta^\dimi(p,s)\le\theta(p_0)=0$, which is (a) for $p\ge p_c$.
\end{proof}

\subsection{Locality}\label{sec:locality}

The surgery changes the configuration only on the edges meeting a box, after switching
off the deletions of all plaquettes near the box. The next lemma records that, once this
is done, the diminishment acts on the box edges as the identity and is unaffected outside
by changes inside.

\begin{lemma}[Locality of the diminishment]\label{lem:locality}
Let $\Lambda=B_r(c)$, $F=F(\Lambda)$ and $\Qset=\{P\in\Plaq:V(P)\cap B_{r+1}(c)\ne\emptyset\}$,
and suppose that $\alpha_P=0$ for all $P\in\Qset$. Then for all $\omega,\tilde\omega$ with
$\omega=\tilde\omega$ off $F$:
\begin{enumerate}
\item[\textup{(i)}] $\eta(\omega,\alpha)_f=\omega_f$ for $f\in F$;
\item[\textup{(ii)}] $\eta(\omega,\alpha)_f=\eta(\tilde\omega,\alpha)_f$ for $f\notin F$;
\item[\textup{(iii)}] if $P_0\in\Qset$ and $V(P_0)\subset\Lambda$, then $\eta(\omega,\alpha^{P_0,1})$
equals $\eta(\omega,\alpha)$ minus the edges of $P_0$ when $P_0\in\Dia(\omega)$, and equals
$\eta(\omega,\alpha)$ otherwise.
\end{enumerate}
\end{lemma}

\begin{proof}
If $N(P)\cap F\ne\emptyset$, then some edge joins a corner of $P$ to a vertex of $\Lambda$, or
a corner lies in $\Lambda$; in both cases that corner lies in $B_{r+1}(c)$, so $P\in\Qset$.
(i) If $f\in F$ and $P\ni f$, then $f\in N(P)\cap F$, so $\alpha_P=0$. (ii) If $f\notin F$
and $P\ni f$ has $\alpha_P=1$, then $P\notin\Qset$, so $N(P)\cap F=\emptyset$ and
$\omega|_{N(P)}=\tilde\omega|_{N(P)}$; the factors in \eqref{eq:eta} agree by
Lemma~\ref{lem:locality-diamond}. (iii) Changing $\alpha$ at $P_0$ affects only the factors
of the edges of $P_0$. These edges lie in $F$, and their other plaquettes lie in $\Qset$.
\end{proof}

\subsection{Surgery boxes and routing in the shell}\label{sec:boxes}

Fix $\rho=4$ and $L\ge10$. For an edge $e$ let $z=z(e)$ be its lexicographically smaller
endpoint. The box $\Lambda(e)=B_r(c)$ depends on $e$ alone and has one of three types:\par
\nobreak\vspace{\topsep}
{\centering
\begin{tabular}{llll}
type & condition & $\Lambda(e)$ & properties\\
\hline
N (near the origin) & $|z|\le\rho$ & $B_{\rho+1}(0)$ & $e\subset\Lambda(e)$; $\Lambda(e)\cap S_L=\emptyset$, since $L>\rho+1$\\
B (bulk) & $\rho<|z|<L-\rho$ & $B_\rho(z)$ & $e\subset\Lambda(e)$; $0\notin\Lambda(e)$; $\Lambda(e)\subset B_{L-1}$\\
S (near $S_L$) & $|z|\ge L-\rho$ & $B_\rho(z)$ & $e\subset\Lambda(e)$; $0\notin\Lambda(e)$, since $L-\rho>\rho$
\end{tabular}\par}
\vspace{\topsep}
\noindent Set $F(e)=F(\Lambda(e))$ and $\Qset(e)=\{P:V(P)\cap B_{r+1}(c)\ne\emptyset\}$. Then $e\in F(e)$,
$|F(e)|\le K_F$ and $|\Qset(e)|\le K_Q$ (Lemma~\ref{lem:sizes}).

Inside a box, the surgery routes two disjoint paths along the shell. The following two
lemmas provide the routing.

\begin{lemma}[Shell connectivity]\label{lem:shell}
For $d\ge2$ and $r\ge1$, the subgraph of $\Z^d$ induced by $S_r(c)$ is $2$-connected. For
$d=2$ it is a cycle of length $8r$.
\end{lemma}

\begin{proof}
The case $d=2$ is clear. Let $d\ge3$. The faces $F_{i,\pm}=\{w\in S_r(c):w_i-c_i=\pm r\}$
cover $S_r(c)$, and each induces a $(d-1)$-dimensional grid box of side $2r+1\ge3$.

\emph{Claim:} a grid box $W=[1,n]^k$ with $k\ge2$ and $n\ge2$, minus one vertex $v$, is
connected. The hyperplanes $H_t=\{w\in W:w_1=t\}$ with $t\ne v_1$ are intact and connected,
and consecutive intact hyperplanes are joined along $e_1$. Every
$w\in H_{v_1}\setminus\{v\}$ has a neighbour $w\pm e_1$ in an intact hyperplane. If
$1<v_1<n$, pick $w\in H_{v_1}\setminus\{v\}$ (it exists since $n^{k-1}\ge2$); then
$w-e_1,w,w+e_1$ joins $H_{v_1-1}$ to $H_{v_1+1}$.

Now remove any vertex $v$ from $S_r(c)$. Each face minus $v$ is connected by the claim.
Faces with different normal coordinates intersect in $(2r+1)^{d-2}\ge3$ vertices, so they
remain linked, and $F_{i,+}$ and $F_{i,-}$ both meet $F_{j,+}$ for $j\ne i$. Hence
$S_r(c)\setminus\{v\}$ is connected.
\end{proof}

\begin{lemma}[$2$-linkage in the shell]\label{lem:linkage}
Let $S=S_r(c)$ with $d\ge2$, $r\ge1$, and let $X=\{x_1,x_2\}$ and $T=\{t_1,t_2\}$ be subsets
of $S$ with $x_1\ne x_2$ and $t_1\ne t_2$; $X$ and $T$ may intersect. Then there are a
bijection $\pi:X\to T$ and vertex-disjoint paths $R_i\subset S$ from $x_i$ to $\pi(x_i)$
with $R_i\cap X=\{x_i\}$ and $R_i\cap T=\{\pi(x_i)\}$.
\end{lemma}

\begin{proof}
Call a path an $X$--$T$ path if it meets $X$ only in its first vertex and $T$ only in its
last. By Menger's theorem \cite[Thm.~3.3.1]{Diestel2017}, the minimum size of a set
separating $X$ from $T$ in $S$ equals the maximum number of disjoint $X$--$T$ paths, and the
required paths are exactly two disjoint $X$--$T$ paths. So it suffices that no set $Z$ with
$|Z|\le1$ separates $X$ from $T$. This holds because $S$ is connected, and for $Z=\{z\}$ the
graph $S\setminus\{z\}$ is connected (Lemma~\ref{lem:shell}) while $X\setminus Z$ and
$T\setminus Z$ are nonempty.
\end{proof}

The same $2$-linkage in the shell is used for bond enhancements in \cite[\S6]{BBR2014}.

\subsection{The surgery map}\label{sec:surgery}

Fix total orders on vertices, edges, plaquettes and paths. Every ``choose'' below takes the
first admissible object, so that the map constructed is a function.

\begin{proposition}[Surgery]\label{prop:surgery}
Let $d\ge2$ and $L\ge10$, and let
\[
\Tp=\{(\xi,e):e\text{ is }(+)\text{-pivotal in }\xi\},\qquad
\Ts=\{(\xi',P):P\text{ is s-pivotal in }\xi'\}.
\]
There is a map $\Sur:\Tp\to\Ts$ such that, if $\Sur((\omega,\alpha),e)=((\omega',\alpha'),P)$,
then \textup{(a)} $\omega'=\omega$ off $F(e)$; \textup{(b)} $\alpha'\le\alpha$ and $\alpha'=\alpha$
off $\Qset(e)$; \textup{(c)} $P\in\Qset(e)$.
\end{proposition}

The construction has two steps. Step~1 switches off the nearby deletions; if this already
produces an s-pivotal plaquette, that plaquette is the output. Otherwise Step~2 redesigns
the configuration on the edges meeting the box $\Lambda(e)$ and plants an isolated diamond
through which every crossing must pass.

\paragraph{Step 1 (deactivation).} Let $\Qset=\Qset(e)$ and list the plaquettes
$\{P\in\Qset:\alpha_P=1\}$ as $P_1,\dots,P_k$. Let $\alpha_j$ be $\alpha$ with
$\alpha_{P_1},\dots,\alpha_{P_j}$ set to $0$. By hypothesis $(\omega^{e,0},\alpha_0)\notin\Cross_L$.
If $(\omega^{e,0},\alpha_j)\in\Cross_L$ for some $j$, let $j^*$ be the first such $j$. Then
$(\omega^{e,0},\alpha_{j^*})\in\Cross_L$ and $(\omega^{e,0},\alpha_{j^*-1})\notin\Cross_L$, that
is, $P_{j^*}$ is s-pivotal in $(\omega^{e,0},\alpha_{j^*})$. Output
$((\omega^{e,0},\alpha_{j^*}),P_{j^*})$; properties (a)--(c) hold. Otherwise
$(\omega^{e,0},\alpha_k)\notin\Cross_L$. Since $\eta(\omega^{e,1},\alpha_k)\ge\eta(\omega^{e,1},\alpha)$
and the latter connects $0$ to $S_L$, the edge $e$ is $(+)$-pivotal in $(\omega,\alpha_k)$, which
has no deletion switched on in $\Qset$. Go to Step~2 with $\alpha:=\alpha_k$.

\paragraph{Step 2 (common facts).} Let $\Lambda=\Lambda(e)$ and $F=F(e)$. By
Lemma~\ref{lem:locality}(ii), all $\tilde\omega$ that agree with $\omega$ off $F$ give the same
$\eta(\tilde\omega,\alpha)$ off $F$; call its set of open edges $H$. No edge of $H$ has an
endpoint in $\Lambda$, and by Lemma~\ref{lem:locality}(i),
\begin{equation}\label{eq:HF}
\eta(\tilde\omega,\alpha)=H\cup\{f\in F:\tilde\omega_f=1\}\qquad\text{whenever }\tilde\omega=\omega\text{ off }F .
\end{equation}
\begin{itemize}
\item[(F1)] $H$ contains no path from $0$ to $S_L$: indeed $H\subset\eta(\omega^{e,0},\alpha)$, and
$\Cross_L$ fails there.
\item[(F2)] Choose a shortest $\eta(\omega^{e,1},\alpha)$-open path $\Pi=(v_0=0,\dots,v_m)$ from $0$
to $S_L$. Only $v_m$ lies in $S_L$, and $v_i\in B_{L-1}$ for $i<m$. By \eqref{eq:HF},
$\eta(\omega^{e,1},\alpha)$ and $\eta(\omega^{e,0},\alpha)$ differ only at $e$, so $\Pi$ uses $e$.
Hence $e\subset B_L$, and $\Pi$ has at least two vertices in $\Lambda$, since $e\subset\Lambda$.
Edges of $\Pi$ with no endpoint in $\Lambda$ lie in $H$.
\end{itemize}
Let $i_1<i_2$ be the first and the last index with $v_i\in\Lambda$.

The new configuration $\omega'$ equals $\omega$ off $F$, and on $F$ its open edges form a
designed set $O\subset F$. The output is $((\omega',\alpha),P_0)$ for a designed plaquette
$P_0$ with $V(P_0)\subset\Lambda$; thus $P_0\in\Qset$ and $\alpha_{P_0}=0$. Write $E(P_0)$
for the edge set of $P_0$. By \eqref{eq:HF} and Lemma~\ref{lem:locality}(iii), it suffices to
verify:
\begin{itemize}
\item[(D1)] $P_0\in\Dia(\omega')$, with the designed internal pair;
\item[(D2)] $H\cup O$ connects $0$ to $S_L$;
\item[(D3)] $H\cup(O\setminus E(P_0))$ does not connect $0$ to $S_L$.
\end{itemize}
Indeed, (D1) gives $\eta(\omega',\alpha)=H\cup O$ and $\eta(\omega',\alpha^{P_0,1})=H\cup(O\setminus E(P_0))$,
so (D2) and (D3) say that $P_0$ is s-pivotal in $(\omega',\alpha)$. Properties (a)--(c) are
immediate. The next lemma is the tool for (D3).

\begin{lemma}[Pendant arcs]\label{lem:pendant}
Suppose that $0\notin\Lambda$ and that \textup{(F1)} holds. Suppose that $O\setminus E(P_0)$
is exactly the edge set of $k\le2$ vertex-disjoint paths
$\Gamma_j=(q_j^0,q_j^1,\dots,q_j^{m_j})$, $m_j\ge1$, with $q_j^0\notin\Lambda$ and
$q_j^i\in\Lambda\setminus S_L$ for $i\ge1$. Then \textup{(D3)} holds.
\end{lemma}

\begin{proof}
Let $\gamma$ be a path from $0$ to $S_L$ in $H\cup(O\setminus E(P_0))$, stopped at its first
vertex in $S_L$. No edge of $H$ touches $\Lambda$, so the edges of $H\cup(O\setminus E(P_0))$
that touch $\Lambda$ are exactly the arc edges, and every arc edge touches $\Lambda$. The part
of $\gamma$ before its first vertex in $\Lambda$ therefore uses only edges of $H$, and by (F1)
it does not reach $S_L$; in particular $\gamma$ enters $\Lambda$ (recall $0\notin\Lambda$). It
enters along an edge from outside $\Lambda$, that is, along $\{q_j^0,q_j^1\}$ for some $j$. At
each $q_j^i$ with $i\ge1$ the only available edges are $\{q_j^{i-1},q_j^i\}$ and
$\{q_j^i,q_j^{i+1}\}$, because the arcs are vertex-disjoint. Hence $\gamma$ is forced along
$q_j^1,q_j^2,\dots,q_j^{m_j}$, which avoid $S_L$, and it cannot continue from $q_j^{m_j}$. This
is a contradiction.
\end{proof}

We now construct $O$ and $P_0$ in each of the three types.

\paragraph{Type N} ($\Lambda=B_{\rho+1}(0)$, $v_0=0\in\Lambda$, $\Lambda\cap S_L=\emptyset$).
Then $i_1=0$ and $i_2<m$. Let $y'=v_{i_2}$ and $y=v_{i_2+1}\notin\Lambda$; then $y'\ne0$,
because $\Pi$ has at least two vertices in $\Lambda$, and $y'\in S_{\rho+1}$.

Put $P_0=\{0,e_1,e_1+e_2,e_2\}$ with terminals $u=0$, $w=e_1+e_2$ and internal pair
$\{e_1,e_2\}$. Let $\ell=(w,2e_1+e_2,\dots,(\rho+1)e_1+e_2=:T)$, and let $R$ be a shortest
path from $T$ to $y'$ in the shell $S_{\rho+1}$, which is connected by Lemma~\ref{lem:shell}.
The concatenation $\seg=\ell\oplus R$ is a path, because $\ell\cap S_{\rho+1}=\{T\}$. Take
$O=E(P_0)\cup E(\seg)\cup\{y'y\}$. The path $\seg$ meets $V(P_0)$ only in $w$: the other
vertices of $\ell$ have $e_1$-coordinate at least $2$, and $R\subset S_{\rho+1}$ is disjoint
from $V(P_0)\subset B_1$. Also $y\notin\Lambda$. Hence no edge of $\seg$, and not $y'y$, is an
edge of $P_0$. Here $0$ plays the role that $x'$ plays in types B and S below, and it is the
terminal $u$ by design.
\begin{itemize}
\item (D1): $e_1$ and $e_2$ lie neither on $\ell$, whose vertices have $e_2$-coordinate $1$ and
$e_1$-coordinate at least $1$, nor on the shell, so they have degree $2$ in $\omega'$.
Moreover $\deg(u)=2$ and $\deg(w)=3$, so exactly one diagonal pair has degree $2$.
\item (D2): $0\to e_1\to w\to\seg\to y'\to y\to\Pi[y,v_m]$, where the last part lies in $H$.
\item (D3), directly: the only edges of $O$ at $0$ are edges of $P_0$, and $H$ has no edge at
$0\in\Lambda$. So $0$ is isolated in $H\cup(O\setminus E(P_0))$.
\end{itemize}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.47,
  site/.style={circle,draw,fill=black,inner sep=1.2pt},
  isite/.style={circle,draw,fill=white,inner sep=1.2pt},
  pth/.style={line width=1.3pt},
  oth/.style={black!45,line width=1.1pt},
  lab/.style={font=\footnotesize,inner sep=1.5pt}]
\begin{scope}
  \foreach \t in {-4,...,4} {\draw[gray!18] (\t,-4) -- (\t,4); \draw[gray!18] (-4,\t) -- (4,\t);}
  \draw[gray!60,line width=0.8pt] (-4,-4) rectangle (4,4);
  \draw[oth] (-3,-3) -- (-1,-3) -- (-1,-2);
  \draw[oth] (1,2) -- (2,2) -- (2,3);
  \draw[oth] (2,-3) -- (3,-3);
  \draw[oth] (-3,3) -- (-3,4) -- (-3,5);
  \draw[pth] (-6.5,2) -- (-4,2) -- (-2,2) -- (-2,0) -- (0,0);
  \draw[pth,red!75!black] (0,0) -- (1,0);
  \draw[pth] (1,0) -- (1,-1) -- (3,-1) -- (3,-2) -- (6.5,-2);
  \node[site] at (-5,2) {}; \node[lab,above=2pt] at (-5,2) {$x$};
  \node[site] at (-4,2) {}; \node[lab,above right] at (-4,2) {$x'$};
  \node[site] at (4,-2) {}; \node[lab,above right] at (4,-2) {$y'$};
  \node[site] at (5,-2) {}; \node[lab,below=2pt] at (5,-2) {$y$};
  \node[site] at (0,0) {}; \node[lab,above left] at (0,0) {$z$};
  \node[lab,below,red!75!black] at (0.5,0) {$e$};
  \node[lab,below] at (-6.2,2) {from $0$};
  \node[lab,above] at (6.2,-2) {to $S_L$};
  \node[font=\small] at (0,-5.4) {(a) before};
\end{scope}
\begin{scope}[shift={(15.5,0)}]
  \foreach \t in {-4,...,4} {\draw[gray!18] (\t,-4) -- (\t,4); \draw[gray!18] (-4,\t) -- (4,\t);}
  \draw[gray!60,line width=0.8pt] (-4,-4) rectangle (4,4);
  \fill[orange!25] (0,0) rectangle (1,1);
  \draw[pth] (-6.5,2) -- (-4,2);
  \draw[pth] (4,-2) -- (6.5,-2);
  \draw[pth,blue!65!black] (-4,2) -- (-4,0) -- (0,0);
  \draw[pth,blue!65!black] (4,-2) -- (4,1) -- (1,1);
  \draw[pth,orange!80!black] (0,0) -- (1,0) -- (1,1) -- (0,1) -- cycle;
  \node[site] at (-5,2) {}; \node[lab,above=2pt] at (-5,2) {$x$};
  \node[site] at (-4,2) {}; \node[lab,above right] at (-4,2) {$x'$};
  \node[site] at (4,-2) {}; \node[lab,below left] at (4,-2) {$y'$};
  \node[site] at (5,-2) {}; \node[lab,below=2pt] at (5,-2) {$y$};
  \node[site] at (-4,0) {}; \node[lab,left=1pt] at (-4,0) {$t_1$};
  \node[site] at (4,1) {}; \node[lab,right=1pt] at (4,1) {$t_2$};
  \node[site] at (0,0) {}; \node[lab,below left] at (0,0) {$z$};
  \node[site] at (1,1) {};
  \node[isite] at (1,0) {}; \node[isite] at (0,1) {};
  \node[lab,above] at (0.5,1.1) {$P_0$};
  \node[lab,below] at (-6.2,2) {from $0$};
  \node[lab,above] at (6.2,-2) {to $S_L$};
  \node[font=\small] at (0,-5.4) {(b) after};
\end{scope}
\end{tikzpicture}
\caption{The surgery of Proposition~\ref{prop:surgery} in the bulk case (type B), $d=2$,
$\rho=4$. (a) After Step~1, a shortest open path $\Pi$ from $0$ to $S_L$ uses the
$(+)$-pivotal edge $e$ at $z$; the box $\Lambda=B_4(z)$ is shown with its shell, and grey
edges are other open edges meeting $\Lambda$, which the surgery closes. (b) All edges meeting $\Lambda$ are
redesigned. The entry and exit points $x',y'$ of $\Pi$ are linked along the shell to
$t_1=z-4e_1$ and $t_2=z+4e_1+e_2$ (Lemma~\ref{lem:linkage}), straight lines lead to the
terminals $z$ and $z+e_1+e_2$ of a planted diamond $P_0$, and every other edge meeting
$\Lambda$ is closed. The internal vertices (open circles) have degree two, so $P_0$ is an
isolated diamond. The outside configuration contains no crossing by itself (F1), so
deleting the edges of $P_0$ disconnects $0$ from $S_L$ (Lemma~\ref{lem:pendant}): $P_0$ is
s-pivotal.}
\label{fig:surgery}
\end{figure}

\paragraph{Type B} ($\Lambda=B_\rho(z)\subset B_{L-1}$, $0\notin\Lambda$; see
Figure~\ref{fig:surgery}). Then
$0<i_1<i_2<m$. Let $x=v_{i_1-1}$, $x'=v_{i_1}$, $y'=v_{i_2}$ and $y=v_{i_2+1}$, so that
$x,y\notin\Lambda$, $x'\ne y'$, $x\ne y$, and $x',y'\in S_\rho(z)$.

Put $P_0=\{z,z+e_1,z+e_1+e_2,z+e_2\}$ with terminals $z$ and $z+e_1+e_2$ and internal pair
$\{z+e_1,z+e_2\}$. Let $t_1=z-\rho e_1$ and $t_2=z+\rho e_1+e_2$, with the radial lines
$\ell_{t_1}=(t_1,z-(\rho-1)e_1,\dots,z)$ and $\ell_{t_2}=(t_2,z+(\rho-1)e_1+e_2,\dots,z+e_1+e_2)$.
These lines are disjoint (their $e_2$-coordinates relative to $z$ are $0$ and $1$), they
avoid $z+e_1$ and $z+e_2$, and they meet $S_\rho(z)$ only at $t_1$ and $t_2$.

By Lemma~\ref{lem:linkage}, with $X=\{x',y'\}$ and $T=\{t_1,t_2\}$, we can choose a bijection
$\pi$ and disjoint shell paths $R_1$ from $x'$ to $\pi(x')$ and $R_2$ from $y'$ to $\pi(y')$. Set
$\seg_1=R_1\oplus\ell_{\pi(x')}$, ending at a terminal called $u$, and
$\seg_2=R_2\oplus\ell_{\pi(y')}$, ending at the other terminal $w$. They are paths, and they
are vertex-disjoint: $R_i$ meets
$\{t_1,t_2\}$ only at its end, and each line meets the shell only at its initial vertex.
Take $O=E(P_0)\cup E(\seg_1)\cup E(\seg_2)\cup\{xx',y'y\}$. Each $\seg_i$ meets $V(P_0)$ only
in its terminal: $R_i\subset S_\rho(z)$ is disjoint from $V(P_0)\subset B_1(z)$, $\ell_{t_1}$
meets $V(P_0)$ only in $z$, and $\ell_{t_2}$ only in $z+e_1+e_2$. Also $x,y\notin\Lambda\supset V(P_0)$.
Hence no edge of $\seg_1$, $\seg_2$, $xx'$ or $y'y$ is an edge of $P_0$, and $O\setminus E(P_0)$
is exactly the edge set of the two arcs used below.
\begin{itemize}
\item (D1): the internal vertices have degree $2$, and both terminals have degree $3$.
\item (D2): $\Pi[0,x]\to x'\to\seg_1\to u\to z+e_1\to w\to\seg_2^{-1}\to y'\to y\to\Pi[y,v_m]$.
\item (D3): Lemma~\ref{lem:pendant} applies with the arcs $(x,x',\dots,u)$ and
$(y,y',\dots,w)$, that is, $x$ followed by $\seg_1$ and $y$ followed by $\seg_2$. They are
vertex-disjoint, since $\seg_1\cap\seg_2=\emptyset$, $x\ne y$ and
$x,y\notin\Lambda\supseteq\seg_1\cup\seg_2$, and their vertices in $\Lambda$ avoid $S_L$ because
$\Lambda\subset B_{L-1}$.
\end{itemize}

\paragraph{Type S} ($\Lambda=B_\rho(z)$, $|z|\ge L-\rho$, $0\notin\Lambda$). Then $i_1>0$. Let
$x=v_{i_1-1}\notin\Lambda$ and $x'=v_{i_1}$. Since $\Pi$ has at least two vertices in $\Lambda$,
$i_1<m$, so $x'\in B_{L-1}$. Recall that $|z|\le L$, because $e\subset B_L$ by (F2).

The construction is fixed by explicit coordinate rules. Let $(i^*,\sigma^*)$ be the first
pair in the order $(1,+)<(1,-)<(2,+)<\dots<(d,-)$ with $\sigma^*z_{i^*}\ge L-\rho$, and let
$j^*$ be the least index different from $i^*$. Write $h(v)=\sigma^*v_{i^*}$ for the
\emph{height} of $v$. Then $\Lambda^-:=\Lambda\cap B_{L-1}=\prod_kI_k$ with
$I_k=[z_k-\rho,z_k+\rho]\cap[-(L-1),L-1]$. Since $L-\rho\le\sigma^*z_{i^*}\le L$, the heights of
the points of $\Lambda^-$ form the interval $[\sigma^*z_{i^*}-\rho,\,L-1]$, which contains
$L-2$ and $L-1$. Since $|z_{j^*}|\le L$ and $L-1\ge\rho$, we have $|I_{j^*}|\ge\rho=4$.

Let $c$ be the least $c\in I_{j^*}$ with $c+1\in I_{j^*}$ and
$c\notin\{x'_{j^*}-1,\,x'_{j^*}\}$; it exists because there are at least three candidates and
at most two exclusions. Define $u$ by $u_{i^*}=\sigma^*(L-1)$, $u_{j^*}=c$ and $u_k=x'_k$ for
$k\notin\{i^*,j^*\}$, and put
\[
a=u+e_{j^*},\qquad b=u+\sigma^*e_{i^*},\qquad w=a+\sigma^*e_{i^*}.
\]
Then $P_0=\{u,a,w,b\}$, with internal pair $\{a,b\}$ and terminals $\{u,w\}$. We have
$u,a\in\Lambda^-$, since every coordinate lies in the corresponding $I_k$, and
$b,w\in\Lambda\cap S_L$: their height is $L$, their other coordinates have absolute value at
most $L-1$, and $|L-\sigma^*z_{i^*}|\le\rho$. The sign of the $j^*$-axis is fixed by
$a=u+e_{j^*}$, and $c$ is the least admissible value, so the rule is a function of the
configuration.

The path $\seg_1$ starts at $x'$. It first changes the $i^*$-coordinate monotonically until
the height is $L-2$, then changes the $j^*$-coordinate monotonically to $c$, and then takes
one step to $u$, at height $L-1$.
\begin{itemize}
\item It lies in $\Lambda^-\subset B_{L-1}$: only the $i^*$- and $j^*$-coordinates move, each
monotonically between two values of the interval $I_{i^*}$, respectively $I_{j^*}$.
\item It is self-avoiding, \emph{because $x'_{j^*}\ne c$}. The first stage has distinct
heights. The second stage stays at height $L-2$, has distinct $j^*$-coordinates, and is
nonempty. The endpoint $u$ differs from every earlier vertex: its $j^*$-coordinate $c$
differs from that of the first stage, and its height $L-1$ from that of the second. (If
$c=x'_{j^*}$ and $h(x')=L-1$, the path would be $(x',x'-\sigma^*e_{i^*},x')$.)
\item It avoids $a$: its vertices at height $L-1$ are at most $x'$ and $u$, and $x'\ne a$
because $x'_{j^*}\ne c+1$. It avoids $b,w\in S_L$.
\end{itemize}
So $\seg_1$ meets $V(P_0)$ only in $u$, and $x\notin\Lambda\supset V(P_0)$. Hence no edge of
$\seg_1$, and not $xx'$, is an edge of $P_0$. Take $O=E(P_0)\cup E(\seg_1)\cup\{xx'\}$; then
$O\setminus E(P_0)$ is exactly the edge set of the arc $(x,x',\dots,u)$.
\begin{itemize}
\item (D1): $\deg a=\deg b=\deg w=2$, and $\deg u=3$ (two edges of $P_0$ and the last edge
of $\seg_1$; note $u\ne x'$ since $u_{j^*}=c\ne x'_{j^*}$). So exactly the pair $\{a,b\}$
has degree $2$.
\item (D2): $\Pi[0,x]\to x'\to\seg_1\to u\to b\in S_L$.
\item (D3): Lemma~\ref{lem:pendant} with the single arc $(x,x',\dots,u)$, whose vertices in
$\Lambda$ lie in $\Lambda^-\subset B_{L-1}$. (The vertices $a,b,w$ become isolated.)
\end{itemize}

In summary, (D3) follows from Lemma~\ref{lem:pendant} in types B and S, and from the
isolation of $0$ in type N. This completes the proof of Proposition~\ref{prop:surgery}.
\qed

Appendix~\ref{app:deferred} lists the degenerate configurations, such as $(+)$-pivotal edges off
every open crossing, $0$ in or next to the box, entries at corners of the box and re-entries of
$\Pi$, and checks that the construction above covers each of them.\footnote{A literal
implementation of $\Sur$ was also run as a sanity check (Appendix~\ref{app:checks}).}

\subsection{Counting: proof of Proposition~\ref{prop:comparison}}\label{sec:counting}

\begin{lemma}[Sizes of the surgery sets]\label{lem:sizes}
For every edge $e$, $|F(e)|\le K_F$ and $|\Qset(e)|\le K_Q$, and for every plaquette $P$,
$\#\{e:P\in\Qset(e)\}\le N_1$, with the constants of \eqref{eq:constants}.
\end{lemma}

\begin{proof}
For $\Lambda=B_r(c)$ of side $n=2r+1$, $|F(\Lambda)|=dn^{d-1}(n+1)$: each of the $dn^{d-1}$
coordinate lines meeting $\Lambda$ contributes $n+1$ edges. This is largest for type N,
where $n=11$, and gives $12d\cdot11^{d-1}=K_F$. A plaquette in the $(i,j)$-plane with lowest
corner $x$ has a corner in $B_{r+1}(c)$ if and only if
$x_i\in[c_i-r-2,c_i+r+1]$, $x_j\in[c_j-r-2,c_j+r+1]$ and $x_k\in[c_k-r-1,c_k+r+1]$ for
$k\ne i,j$. This gives $\binom d2(2r+4)^2(2r+3)^{d-2}$ plaquettes, largest at $r=5$, which
is $K_Q$. For $N_1$: in types B and S, $P\in\Qset(e)$ requires
$z\in\bigcup_{v\in V(P)}B_5(v)$, which allows at most $4\cdot11^d$ values of $z$; type N
requires $z\in B_4$, which allows $9^d$ values; and each $z$ is $z(e)$ for at most $d$ edges.
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:comparison}}]
Fix $L\ge10$, and $p$, $s$ in the stated ranges. Only finitely many coordinates matter: those
of Lemma~\ref{lem:finite}, together with $F(e)\cup\Qset(e)$ for the finitely many edges $e$
that can be $(+)$-pivotal. We regard $\xi$ as a configuration of these coordinates, with
its product law. Every step of $\Sur$ (the tests of $\Cross_L$ in Step~1, the path $\Pi$ and
the designed set $O$) depends only on these coordinates, and so does s-pivotality, so
$\Sur$ induces a map on configurations of these coordinates with properties (a)--(c).
Let first $s\in(0,\frac12]$. If $\Sur(\xi,e)=(\xi',P)$, then $\xi$ and $\xi'$
differ in at most $K_F$ edge coordinates, each changing the probability by a factor at
most $\max(p,1-p)/\min(p,1-p)\le2/p_c$ (on this interval $\min(p,1-p)\ge p_c/2$, since
$p_c\le\frac12$), and in some plaquette coordinates changed from $1$ in $\xi$ to $0$ in $\xi'$,
each contributing a factor $s/(1-s)\le1$. Hence $\PP(\xi)\le(2/p_c)^{K_F}\PP(\xi')$.

Given $(\xi',P)$, a preimage $(\xi,e)$ satisfies $P\in\Qset(e)$, which leaves at most $N_1$
choices of $e$ (Lemma~\ref{lem:sizes}), and $\xi=\xi'$ off $F(e)\cup\Qset(e)$, which leaves at
most $2^{K_F+K_Q}$ choices of $\xi$. So $\Sur$ is at most $M$-to-one with
$M=N_1\,2^{K_F+K_Q}$, and
\[
\sum_e\PP(e\ (+)\textup{-piv.})=\sum_{(\xi,e)\in\Tp}\PP(\xi)
\le\Big(\frac2{p_c}\Big)^{K_F}M\sum_{(\xi',P)\in\Ts}\PP(\xi')
=g_d^{-1}\sum_P\PP(P\ \textup{s-piv.}).
\]
Both sides are polynomials in $s$, so the case $s=0$ follows by letting $s\downarrow0$.
\end{proof}

\subsection{Relation to the Aizenman--Grimmett argument}\label{sec:AG}

The approach to strict inequalities for ordered pairs of lattices goes back to Menshikov
\cite{Menshikov1987}, \cite[p.~75]{Grimmett1999}, and to Aizenman and Grimmett \cite{AG1991},
whose proof for essential enhancements combines Russo's formula, a derivative comparison and the
curve argument with a local surgery turning a pivotal edge into a pivotal enhancement; the
analogous diminishment theorem ``may then be formulated'' \cite[p.~65]{Grimmett1999} after the
enhancement theorem \cite[Thm.~3.16]{Grimmett1999}, and it is used with reference to
\cite{AG1991,BBR2014}, for example in \cite[\S2.1.1]{dLSSST2020} and \cite[\S2.2]{dSS2025}.
Balister, Bollob\'as and Riordan \cite{BBR2014} showed that the general combinatorial lemma, for
which \cite{AG1991} gives only a figure, is false, proved a replacement for site percolation on the
square and cubic lattices, and outlined the easier cases of site percolation on the triangular
lattice and of bond percolation on $\Z^d$, where two open paths are connected only if they share a
vertex \cite[\S6]{BBR2014}. Grimmett and Stacey \cite[\S4]{GrimmettStacey1998} gave a complete
proof for one non-monotone local diminishment of bond percolation, the deletion of randomly
selected short cycles of a prescribed local form, by Russo formulas that allow $(-)$-pivotal edges
\cite[(4.3)--(4.4)]{GrimmettStacey1998}, the switching-off of nearby diminishments
\cite[(4.6)]{GrimmettStacey1998}, a local surgery \cite[(4.7)]{GrimmettStacey1998} and a
bounded-multiplicity summation.

Lemma~\ref{lem:russo}, Step~1 of Proposition~\ref{prop:surgery} and the counting of
Section~\ref{sec:counting} follow this template, with explicit constants. Their cycle rule
does not contain the isolated-diamond rule, so their surgery does not apply here, and
Step~2 of Proposition~\ref{prop:surgery} is built for the present rule. Three features keep
it short. First, in bond percolation two open paths are connected only if they share a
vertex, so vertex-disjointness (Lemma~\ref{lem:linkage}) suffices and the non-adjacency
problem of \cite{BBR2014} does not arise. Second, after the planted diamond is deleted,
the designed open edges in the box form pendant arcs (Lemma~\ref{lem:pendant}), so the
outside configuration enters only through (F1), which is part of the $(+)$-pivotality of
$e$; no reduction to minimal configurations is needed. Third, the boxes near $0$ and near
$S_L$ are handled by the explicit types N and S.

\section{Explicit windows in dimensions \texorpdfstring{$d\ge3$}{d>=3}}\label{sec:explicit-general}

The constant $g_d$ of \eqref{eq:constants} is tiny because the proof of
Proposition~\ref{prop:comparison} pays three crude prices: a factor $2/p_c$ for each of the up
to $K_F$ edges that the surgery may change, a factor $2^{K_F}$ for their unknown original
values, and a factor $N_12^{K_Q}$ for the possible pivotal edges and for the deletions switched
off near the box. This section removes most of each price and proves
Theorem~\ref{thm:windows}(ii) and~(iii). The Russo formula (Lemma~\ref{lem:russo}), Step~1 of
Proposition~\ref{prop:surgery} and the curve argument are kept, and three things change.
\begin{itemize}
\item \emph{Sparse insulation.} The surgery rewrites only the edges at a few \emph{insulated}
vertices, in a region of bounded size around the pivotal edge, and leaves every other edge of
the region as it is (Lemma~\ref{lem:design}).
\item \emph{Exact preimage sums.} Given an output, the probabilities of its preimages are
summed exactly over the unknown original values of the rewritten edges
(Lemma~\ref{lem:preimage}). The number of pivotal edges that can produce a given output is
controlled by reconstructing the designed arcs from the output (Lemma~\ref{lem:arcs}).
\item \emph{Integrated deactivation.} The deletions near the region are switched off along a
curve of variable speed (Proposition~\ref{prop:curve}), which integrates their cost instead of
paying the factor $2^{K_Q}$.
\end{itemize}
The section proves Proposition~\ref{prop:curve}: if the realized keys of a design rule satisfy
\eqref{eq:admissibleK} with constant $K$ on a bracket, then Proposition~\ref{prop:strict}(a)--(c)
hold with $g_ds$ replaced by $W(s)$ of \eqref{eq:W} (and $L\ge5$ in (b)), where
$W(\frac12)\approx1/((q+1)K)$; by Remark~\ref{rem:interface} nothing else is needed.
Section~\ref{sec:octahedral} bounds $K$ by hand, giving Theorem~\ref{thm:windows}(ii);
Section~\ref{sec:certificates} computes $K$ for a tabulated cube rule with coins, giving
Theorem~\ref{thm:windows}(iii). The accounting refines the local-map-and-multiplicity estimates of
\cite{Menshikov1987,Zuev1987,AG1991,GrimmettStacey1998}.

Throughout this section $d\ge3$ and $L\ge5$, and $p$ ranges over a \emph{bracket}
$[p_{\rm lo},p_{\rm hi}]$ with $0<p_{\rm lo}<p_c<p_{\rm hi}<1$, fixed together with the design
rule. Put
\[
\varrho(p)=1-(1-p)^{2d-1},\qquad c_{a,b}(p)=p^{-a}(1-p)^{-b}\qquad(0<p<1,\ a,b\ge0).
\]

\subsection{Regions, types and locality}\label{sec:regions}

\begin{definition}[Regions]\label{def:region}
A \emph{shape} is a finite set $\Lambda_0\subset\Z^d$ that contains $0$ and $e_1,\dots,e_d$.
For an edge $e$ let $z=z(e)$ be its lexicographically smaller endpoint, so that
$e=\{z,z+e_k\}$ for some $k$, and put
\[
\Lambda(e)=z(e)+\Lambda_0,\qquad
\Lambda^+(e)=\Lambda(e)\cup\{v:v\text{ has a neighbour in }\Lambda(e)\},\qquad
F(e)=F(\Lambda(e)),
\]
and $\Qset(e)=\{P\in\Plaq:V(P)\cap\Lambda^+(e)\ne\emptyset\}$. Let $q=|\Qset(e)|$, which does
not depend on $e$, and $N_Q=\max_P\#\{e:P\in\Qset(e)\}$. A vertex of $\Lambda(e)$ with a
neighbour outside $\Lambda(e)$ is an \emph{entry vertex}. The shapes used below are the cube
$\{0,1\}^3$ in $d=3$ and the octahedron $\mathcal O=\{v:|v|\le1,\ |v|_1\le2\}$ in $d\ge3$.
\end{definition}

In this section $\Lambda(e)$, $F(e)$ and $\Qset(e)$ denote these objects, not the boxes of
Section~\ref{sec:boxes}.

\begin{lemma}[Locality for general regions]\label{lem:locality-gen}
Lemma~\textup{\ref{lem:locality}} holds with $\Lambda=\Lambda(e)$, $F=F(e)$ and
$\Qset=\Qset(e)$, where in \textup{(iii)} $P_0$ is any plaquette with $V(P_0)\subset\Lambda(e)$.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:locality} uses only two facts: $P\in\Qset$ whenever
$N(P)\cap F\ne\emptyset$, and every plaquette that shares an edge with $P_0$ lies in $\Qset$.
If an edge of $N(P)$ has an endpoint in $\Lambda(e)$, then a corner of $P$ lies in
$\Lambda(e)$ or next to it, so $P\in\Qset(e)$; and a plaquette that shares an edge with $P_0$
has a corner in $\Lambda(e)$.
\end{proof}

\begin{definition}[Types]\label{def:types}
Let $e\subset B_L$ have an endpoint in $B_{L-1}$. The edge $e$ is of \emph{type N} if
$0\in\Lambda(e)$, of \emph{type S} if $0\notin\Lambda(e)$ and $\Lambda(e)\not\subset B_{L-1}$,
and of \emph{type B} otherwise, that is, if $0\notin\Lambda(e)\subset B_{L-1}$.
\end{definition}

For both shapes $\Lambda_0\subset B_1$, so a region of type N lies in $B_2$ and does not
meet $S_L$.

\subsection{The sparse pendant-arc surgery}\label{sec:design}

Let $e$ be $(+)$-pivotal in $\xi$, and apply Step~1 of the construction in
Proposition~\ref{prop:surgery} with $\Qset(e)$ of Definition~\ref{def:region}. If it produces
no output, then, writing again $\xi=(\omega,\alpha)$ for the configuration after Step~1, the
edge $e$ is $(+)$-pivotal in $\xi$ and $\alpha=0$ on $\Qset(e)$. The common facts of Step~2
then hold with Lemma~\ref{lem:locality-gen} in place of Lemma~\ref{lem:locality}: the set $H$
of open edges of $\eta(\tilde\omega,\alpha)$ off $F(e)$ is the same for all $\tilde\omega$ that
agree with $\omega$ off $F(e)$, and \eqref{eq:HF} holds with $F=F(e)$. We use
\begin{itemize}
\item[(F1$'$)] $\eta(\omega^{e,0},\alpha)$ contains no path from $0$ to $S_L$,
\end{itemize}
which is part of the $(+)$-pivotality of $e$, and (F2): the first shortest
$\eta(\omega^{e,1},\alpha)$-open path $\Pi=(v_0=0,\dots,v_m)$ from $0$ to $S_L$ uses $e$, only
$v_m$ lies on $S_L$, and $e\subset B_L$ has an endpoint in $B_{L-1}$, so that $e$ has a type.
Let $i_1<i_2$ be the first and the last index with $v_i\in\Lambda(e)$; they differ because both
endpoints of $e$ lie on $\Pi$ and in $\Lambda(e)$.

\begin{definition}[Attachments, anchors and configurations]\label{def:attach}
According to the type of $e$:
\begin{itemize}
\item \emph{Type B.} Then $0<i_1<i_2<m$. The \emph{attachments} are $x'=v_{i_1}$ and
$y'=v_{i_2}$, with the \emph{anchors} $\{v_{i_1-1},x'\}$ and $\{y',v_{i_2+1}\}$. The
\emph{configuration} is $(k,x'-z,y'-z)$.
\item \emph{Type N.} Then $i_1=0$. The attachments are $0$, which has no anchor, and
$y'=v_{i_2}\ne0$, with anchor $\{y',v_{i_2+1}\}$; here $i_2<m$ because
$\Lambda(e)\cap S_L=\emptyset$. The configuration is $(z,k,y')$.
\item \emph{Type S.} Then $0<i_1<m$. The attachment is $x'=v_{i_1}\in B_{L-1}$, with anchor
$\{v_{i_1-1},x'\}$, where $v_{i_1-1}\in B_{L-1}\setminus\Lambda(e)$. The configuration is
$(z,k,x';L)$.
\end{itemize}
We write $\chi(\xi,e)$ for the configuration of $(\xi,e)$.
\end{definition}

The outer endpoint of an anchor lies outside $\Lambda(e)\supseteq e$, so every anchor is an
edge of $\Pi$ other than $e$ and is $\omega$-open. Attachments other than $0$ are entry
vertices, and $x'\ne y'$.

\begin{definition}[Designs]\label{def:design}
A \emph{design} $\mathsf D=(P_0,\{a,b\},\{t_1,t_2\},\mathcal A)$ consists of a plaquette
$P_0$, a diagonal pair $\{a,b\}$ of $P_0$ (the \emph{internal pair}), the other diagonal pair
$\{t_1,t_2\}$ (the \emph{terminals}), and a list $\mathcal A$ of \emph{arcs}; an arc is a
lattice path $A=(q^0,\dots,q^r)$, $r\ge0$, whose first vertex $q^0$ is an attachment. Put
\[
I=\{a,b\}\cup\bigcup_{A\in\mathcal A}\{q^1,\dots,q^r\},\qquad
O=E(P_0)\cup\bigcup_{A\in\mathcal A}E(A),
\]
the \emph{insulated set} and the \emph{designed set}. The \emph{rewritten set} is
$F^*=F(I)\cup\{e\}$ in types B, N-ter and S, and $F^*=F(I)$ in type N-int (these subtypes of
type N are defined in (H3)). The design produces $\omega'$ with $\omega'=\omega$ off $F^*$ and
$\omega'=\1_O$ on $F^*$. The hypotheses are:
\begin{itemize}
\item[(H1)] $V(P_0)\subset\Lambda(e)$.
\item[(H2)] Each arc is self-avoiding, lies in $\Lambda(e)$, ends at a terminal and meets
$V(P_0)$ only in its last vertex. Distinct arcs are vertex-disjoint and end at distinct
terminals.
\item[(H3)] In type B there are two arcs, from $x'$ and from $y'$. Type N splits into
\emph{N-ter}, with two arcs, from $0$ and from $y'$, and $0\notin\{a,b\}$; and \emph{N-int},
with $0\in\{a,b\}$ and one arc, from $y'$. In type S there is one arc, from $x'$.
\item[(H4)] $I\subset\Lambda(e)$; no attachment lies in $I$; and $0\notin I$ except in type
N-int.
\item[(H5)] In type S, every arc vertex lies in $B_{L-1}$, and $a$ or $b$ lies on $S_L$.
\item[(H6)] In type S, the terminal of $P_0$ at which the arc does not end lies outside
$B_{L-1}$.
\end{itemize}
\end{definition}

The hypotheses depend on $(\xi,e)$ only through the configuration. By (H5) and (H6), in type
S the arc ends at the unique terminal of $P_0$ in $B_{L-1}$; (H6) is used only in
Lemma~\ref{lem:arcs}.

\begin{lemma}[Sparse pendant arcs]\label{lem:design}
Let $e$ be $(+)$-pivotal in $\xi=(\omega,\alpha)$ with $\alpha=0$ on $\Qset(e)$, and let the
design $\mathsf D$ satisfy \textup{(H1)--(H5)}. Then:
\begin{enumerate}
\item[\textup{(a)}] $O\subseteq F^*\subseteq F(e)$, and every edge at a vertex of $I$ lies in
$F^*$;
\item[\textup{(b)}] the anchors of the attachments other than $0$ do not lie in $F^*$, and they
are $\omega'$-open;
\item[\textup{(c)}] $P_0\in\Dia(\omega')$, with internal pair $\{a,b\}$;
\item[\textup{(d)}] $P_0$ is s-pivotal in $(\omega',\alpha)$. Hence
$((\omega',\alpha),P_0)\in\Ts$, and $P_0\in\Qset(e)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Every edge of $P_0$ joins the two diagonal pairs, so it has an endpoint in
$\{a,b\}\subseteq I$, and an arc edge $\{q^{i-1},q^i\}$ has $q^i\in I$. Hence
$O\subseteq F(I)\subseteq F^*$, and $F^*\subseteq F(e)$ by (H4) and $e\subset\Lambda(e)$.
Every edge at a vertex of $I$ lies in $F(I)\subseteq F^*$.

(b) An anchor $\{u,u'\}$ has $u\notin I$ by (H4), and $u'\notin\Lambda(e)\supseteq I$, so it
is not in $F(I)$; it is not $e$, because $u'\notin\Lambda(e)$. Hence $\omega'=\omega=1$ on it.

(c) The four edges of $P_0$ lie in $O$. For $v\in\{a,b\}$ every edge at $v$ lies in $F^*$ by
(a), so the $\omega'$-open edges at $v$ are its edges in $O$; the arcs avoid $v$ by (H2), so
these are the two edges of $P_0$ at $v$, and $\deg_{\omega'}(v)=2$. Every type has an arc $A$
that starts at an attachment $u\ne0$ ($x'$ in types B and S, $y'$ in types B and N); let $t$
be its terminal. If $A$ is nontrivial, then $t\in I$, and the $\omega'$-open edges at $t$ are
its edges in $O$: two edges of $P_0$ and the last edge of $A$, since no other arc passes
through $t$ by (H2). If $A=(u)$ is trivial, then $t=u\notin I$, and the anchor at $u$ is
$\omega'$-open by (b); it is not an edge of $P_0$, because its outer endpoint lies outside
$\Lambda(e)$. In both cases $\deg_{\omega'}(t)\ge3$. So exactly one diagonal pair of $P_0$,
namely $\{a,b\}$, consists of two vertices of degree $2$.

(d) Put $H'=\eta(\omega,\alpha)\setminus F^*$. By Lemma~\ref{lem:locality-gen}(i),(ii), for
every $\tilde\omega$ that agrees with $\omega$ off $F(e)$, $\eta(\tilde\omega,\alpha)$ equals
$H$ off $F(e)$ and $\tilde\omega$ on $F(e)$. Since $\omega'=\omega$ on $F(e)\setminus F^*$,
(c) and Lemma~\ref{lem:locality-gen}(iii), with $\alpha_{P_0}=0$ because $P_0\in\Qset(e)$,
give
\[
\eta(\omega',\alpha)=H'\cup O,\qquad \eta(\omega',\alpha^{P_0,1})=H'\cup(O\setminus E(P_0)).
\]
In types B, N-ter and S we have $e\in F^*$. Then $\eta(\omega,\alpha)$ and
$\eta(\omega^{e,0},\alpha)$ agree off $F^*$, since both equal $H$ off $F(e)$ and
$\omega=\omega^{e,0}$ on $F(e)\setminus F^*$. So $H'\subseteq\eta(\omega^{e,0},\alpha)$, and by
(F1$'$) the set $H'$ contains no path from $0$ to $S_L$.

\emph{Connection.} Let $A_x$ and $A_y$ be the arcs from $x'$ and from $y'$, with terminals
$t_x$ and $t_y$ (in type N-ter, $x'=0$), and in types N-int and S let $A$ be the unique arc,
with terminal $t$. The walk
\[
\begin{cases}
\Pi[v_0,x']\oplus A_x\oplus(t_x,a,t_y)\oplus A_y^{-1}\oplus\Pi[y',v_m]&\text{in types B and N-ter},\\
(0,t)\oplus A^{-1}\oplus\Pi[y',v_m]&\text{in type N-int, where }0\in\{a,b\},\\
\Pi[v_0,x']\oplus A\oplus(t,b')&\text{in type S, where }b'\in\{a,b\}\cap S_L,
\end{cases}
\]
leads from $0$ to $S_L$. Its edges on $\Pi[v_0,x']$ and $\Pi[y',v_m]$ are edges of $\Pi$ other
than $e$. Those with no endpoint in $\Lambda(e)$ lie in $H$; the others are anchors, which lie
in $F(e)\setminus F^*$ and are $\omega$-open. All of them lie in $H'$. The other edges of the
walk lie in $O$. Hence $(\omega',\alpha)\in\Cross_L$.

\emph{Disconnection.} In type N-int, $0\in I$, so every edge at $0$ lies in $F^*$, and the only
edges of $O$ at $0$ are the two edges of $P_0$; hence $0$ is isolated in
$H'\cup(O\setminus E(P_0))$. In types B, N-ter and S, let $\gamma$ be a self-avoiding path in
$H'\cup(O\setminus E(P_0))$ that starts at $0$ and is stopped at its first vertex in $S_L$. No
edge of $H'$ meets $I$, so every edge of this graph at a vertex of $I$ is an arc edge. Hence
$a$ and $b$ are isolated, and an arc vertex $q^i$, $i\ge1$, of an arc $(q^0,\dots,q^r)$ has at
most the two edges $\{q^{i-1},q^i\}$ and $\{q^i,q^{i+1}\}$, the latter only if $i<r$. If
$\gamma$ visits $I$, let $q^i$ be its first vertex in $I$; it is not the starting point,
because $0\notin I$ by (H4). Then $\gamma$ arrives at $q^i$ from $q^{i-1}$, and self-avoidance
forces it along $q^{i+1},\dots,q^r$, where it is stuck. It cannot stop earlier, because no arc
vertex lies on $S_L$: by (H5) in type S, and because $\Lambda(e)\cap S_L=\emptyset$ in types B
and N. So $\gamma$ avoids $I$, hence uses no arc edge, hence lies in $H'$, which contradicts
(F1$'$). Therefore $(\omega',\alpha^{P_0,1})\notin\Cross_L$, and $P_0$ is s-pivotal in
$(\omega',\alpha)$. Finally $P_0\in\Qset(e)$ by (H1).
\end{proof}

Only the edges that touch the insulated set are rewritten, together with $e$; the
attachments keep all their other edges. The open anchors give the degree $3$ in (c), and
they remain visible in the output, which is what Lemma~\ref{lem:arcs} uses. As in
Lemma~\ref{lem:pendant}, after the deletion of $P_0$ the designed open edges form pendant arcs.

\begin{definition}[Randomized surgery]\label{def:rule}
A \emph{design rule} assigns to each configuration $\chi$ a probability vector
$\varpi(\cdot\mid\chi)$ on designs that satisfy (H1)--(H6) for every Step-2 instance with
configuration $\chi$. For $(\xi,e)\in\Tp$ that reaches Step~2 and a design $\mathsf D$ with
$\varpi(\mathsf D\mid \chi(\xi,e))>0$, let $\Phi_{\mathsf D}(\xi,e)=((\omega',\alpha),P_0)$, which
lies in $\Ts$ by Lemma~\ref{lem:design}. Then $\omega'=\omega$ off $F^*\subseteq F(e)$, the
output activation is the original one with $\Qset(e)$ switched off, and $P_0\in\Qset(e)$.
\end{definition}

\subsection{Exact preimage sums and realized keys}\label{sec:keys}

\begin{definition}[Keys, costs and weights]\label{def:keys}
The \emph{key} of a design $\mathsf D$ at $e$ is $\mathbf k=(e,P_0,\{a,b\},\varphi)$ with
$\varphi=\1_O|_{F^*}$, so that $F^*(\mathbf k)$ is the domain of $\varphi$ and
$O(\mathbf k)=\varphi^{-1}(1)$. The nontrivial arcs are the components of $O\setminus E(P_0)$,
each with exactly one end at a terminal, so $I(\mathbf k)$ is determined by $\mathbf k$. Let
$n(\mathbf k)$ be the number of endpoints $w$ of $e$ with $w\in I$, $w\ne0$ and $w\notin S_L$,
and put
\[
c_{\mathbf k}(p)=\varrho(p_{\rm hi})^{n(\mathbf k)}\,
c_{|O(\mathbf k)|,\,|F^*(\mathbf k)\setminus O(\mathbf k)|}(p),\qquad
\varpi_{\mathbf k}=\max_\chi\sum_{\mathsf D:\,\mathbf k(\mathsf D)=\mathbf k}\varpi(\mathsf D\mid\chi).
\]
Let $\mathcal V(\mathbf k)$ be the family of the sets of attachments other than $0$ of the
designs of the rule with key $\mathbf k$.
\end{definition}

The function $\log c_{a,b}$ has second derivative $a/p^2+b/(1-p)^2\ge0$ on $(0,1)$, and
$\varrho(p_{\rm hi})^{n(\mathbf k)}$ is a constant. So every $c_{\mathbf k}$ is log-convex, hence
convex, and so is a finite sum of them; a convex function on an interval attains its maximum at an
endpoint. Hence, for every finite set $\mathcal K$ of keys,
\begin{equation}\label{eq:endpoint-max}
\max_{p\in[p_{\rm lo},p_{\rm hi}]}\sum_{\mathbf k\in\mathcal K}\varpi_{\mathbf k}c_{\mathbf k}(p)
=\max_{p\in\{p_{\rm lo},p_{\rm hi}\}}\sum_{\mathbf k\in\mathcal K}\varpi_{\mathbf k}c_{\mathbf k}(p).
\end{equation}

\begin{lemma}[Exact preimage sum]\label{lem:preimage}
Fix $(\xi',P_0)\in\Ts$ and a key $\mathbf k$ with edge $e$. Let $\mathrm{Pre}(\xi',\mathbf k)$
be the set of $\xi$ such that $(\xi,e)\in\Tp$ reaches Step~\textup{2} and
$\Phi_{\mathsf D}(\xi,e)=(\xi',P_0)$ for some design $\mathsf D$ with key $\mathbf k$ in the
support of $\varpi(\cdot\mid \chi(\xi,e))$. Then for $p\le p_{\rm hi}$ and $s\in[0,1)$,
\[
\sum_{\xi\in\mathrm{Pre}(\xi',\mathbf k)}\PP_{p,s}(\xi)
\sum_{\mathsf D:\,\mathbf k(\mathsf D)=\mathbf k}\varpi(\mathsf D\mid \chi(\xi,e))
\le\varpi_{\mathbf k}\,(1-s)^{-q}\,c_{\mathbf k}(p)\,\PP_{p,s}(\xi').
\]
\end{lemma}

\begin{proof}
Every $\xi\in\mathrm{Pre}(\xi',\mathbf k)$ satisfies $\omega=\omega'$ off $F^*$, $\alpha=\alpha'$
off $\Qset(e)$, $\alpha'=0$ on $\Qset(e)$ and $\omega'|_{F^*}=\varphi$. Moreover
$\omega|_{F^*}$ lies in the event $R_{\mathbf k}$ that each endpoint $w$ of $e$ counted in
$n(\mathbf k)$ has an $\omega$-open edge in $F(w)\setminus\{e\}$. Indeed such a $w$ equals
$v_j$ with $0<j<m$, since $w\ne v_0=0$ and $w\notin S_L\ni v_m$, so its edge on $\Pi$ other
than $e$ is $\omega$-open; and $F(w)\subseteq F(I)\subseteq F^*$. The two sets
$F(w)\setminus\{e\}$ are disjoint and have $2d-1$ elements each. By the product structure of
$\PP_{p,s}$,
\[
\sum_{\xi\in\mathrm{Pre}(\xi',\mathbf k)}\frac{\PP_{p,s}(\xi)}{\PP_{p,s}(\xi')}
\le\frac{P_p(R_{\mathbf k})}{P_p(\omega|_{F^*}=\varphi)}
\sum_{\alpha|_{\Qset(e)}}\frac{s^{|\alpha|}(1-s)^{q-|\alpha|}}{(1-s)^q}
=\varrho(p)^{n(\mathbf k)}\,c_{|O|,|F^*\setminus O|}(p)\,(1-s)^{-q},
\]
where $|\alpha|$ is the number of active plaquettes in $\Qset(e)$, and
$\varrho(p)\le\varrho(p_{\rm hi})$ because $\varrho$ is increasing. The inner sum over designs is
at most $\varpi_{\mathbf k}$ by definition.
\end{proof}

This replaces the cost per changed edge and the factor $2^{K_F}$ in the proof of
Proposition~\ref{prop:comparison}: the sum over the unknown original values on $F^*$ is computed
exactly.

\begin{lemma}[Arc reconstruction]\label{lem:arcs}
Let $\mathbf k_1$ and $\mathbf k_2$ be keys with the same edge $e$ and the same labelled
plaquette, realized by the same output through designs $\mathsf D_1$ and $\mathsf D_2$. If
$\mathsf D_1$ and $\mathsf D_2$ both have an arc that ends at a terminal $t$, these two arcs
coincide. Consequently an output realizes at most one key per edge and labelled plaquette in
types \textup{B}, \textup{N-ter} and \textup{S}, and at most two in type \textup{N-int}.
\end{lemma}

\begin{proof}
Write the two arcs as $(u=q^0,\dots,q^r=t)$ and $(u'=\tilde q^0,\dots,\tilde q^{\tilde r}=t)$
and compare them backwards from $t$. By Lemma~\ref{lem:design}(a), the $\omega'$-open edges at
a vertex of $I(\mathsf D_i)$ are exactly its edges in $O(\mathsf D_i)$: the terminal of a
nontrivial arc has three, two edges of $P_0$ and the last arc edge, and an intermediate arc
vertex has two, both joining it to arc vertices in $\Lambda(e)$. If
$q^{r-j}=\tilde q^{\tilde r-j}$ is insulated in both designs, the next vertices
$q^{r-j-1}$ and $\tilde q^{\tilde r-j-1}$ agree, because the $\omega'$-open edges at that vertex
that are neither edges of $P_0$ nor the edge just traversed agree. Suppose one arc reaches its
attachment first, say $q^{r-j}=u$ while $\tilde q^{\tilde r-j}=u$ is insulated in
$\mathsf D_2$. If $u\ne0$, then $u$ has an $\omega'$-open edge to a vertex outside
$\Lambda(e)$, by Lemma~\ref{lem:design}(b) for $\mathsf D_1$, whereas, as a vertex of
$I(\mathsf D_2)$, all its $\omega'$-open edges lead to $V(P_0)$ or to arc vertices, which lie in
$\Lambda(e)$; this is a contradiction. If $u=0$, then $0\in I(\mathsf D_2)$ is an arc vertex or a
terminal of $\mathsf D_2$, which (H4) excludes in types B, N-ter and S, while in type N-int the
vertex $0$ is internal and lies on no arc. So both arcs reach their attachments at the same
step, and they coincide.

In types B and N-ter both terminals carry arcs, and in type S the terminal of the arc is
determined by $P_0$ and $L$, by (H5) and (H6). In these types all arcs of $\mathsf D_1$ and
$\mathsf D_2$ therefore coincide, and so do $I$, $F^*$ and $\varphi$, that is,
$\mathbf k_1=\mathbf k_2$. In type N-int the unique arc ends at one of the two terminals, which
leaves at most two keys.
\end{proof}

\begin{definition}[Admissible multiplicity constants]\label{def:admissibleK}
For $(\xi',P_0)\in\Ts$ let $\mathcal R(\xi',P_0)=\{\mathbf k:\mathrm{Pre}(\xi',\mathbf k)\ne\emptyset\}$
be the set of keys that it \emph{realizes}; it depends neither on $p$ nor on $s$, because
$\Tp$, Step~1, the configurations and the rule are combinatorial. A constant $K$ is
\emph{admissible} for the rule on $[p_{\rm lo},p_{\rm hi}]$ if
\begin{equation}\label{eq:admissibleK}
\sum_{\mathbf k\in\mathcal R(\xi',P_0)}\varpi_{\mathbf k}\,c_{\mathbf k}(p)\le K
\qquad\text{for all }(\xi',P_0)\in\Ts\text{ and }p\in[p_{\rm lo},p_{\rm hi}].
\end{equation}
\end{definition}

\begin{lemma}[Step-1 term]\label{lem:step1}
Given $(\xi',P)\in\Ts$, the sum of $\PP_{p,s}(\xi)$ over the pairs $(\xi,e)\in\Tp$ for which
Step~\textup{1} outputs $(\xi',P)$ is at most $N_Qs(1-s)^{-q}(1-p)^{-1}\PP_{p,s}(\xi')$.
\end{lemma}

\begin{proof}
At most $N_Q$ edges $e$ have $P\in\Qset(e)$. For each of them, a preimage agrees with $\xi'$
off $\{e\}\cup\Qset(e)$, and $\omega'_e=0$. Summing over $\omega_e\in\{0,1\}$ gives the factor
$1+p/(1-p)=(1-p)^{-1}$; $\alpha_P=1$ in $\xi$ and $\alpha'_P=0$ give $s/(1-s)$; and each of the
other plaquettes of $\Qset(e)$ with $\alpha'=0$ contributes at most $1+s/(1-s)=(1-s)^{-1}$,
while those with $\alpha'=1$ are unchanged.
\end{proof}

\begin{proposition}[Comparison inequality]\label{prop:comparison-sparse}
Let $K$ be admissible. For $L\ge5$, $p\in[p_{\rm lo},p_{\rm hi}]$ and $s\in[0,\frac12]$,
\[
\sum_e\PP_{p,s}(e\ (+)\textup{-piv.})\le C(p,s)\sum_P\PP_{p,s}(P\ \textup{s-piv.}),\qquad
C(p,s)=(1-s)^{-q}\Big[K+\frac{N_Qs}{1-p}\Big].
\]
\end{proposition}

\begin{proof}
As in the proof of Proposition~\ref{prop:comparison}, only the finitely many coordinates of
Lemma~\ref{lem:finite} and of $F(e)\cup\Qset(e)$, for the finitely many edges $e$ that can be
$(+)$-pivotal, matter. Split $\sum_e\PP(e\ (+)\textup{-piv.})=\sum_{(\xi,e)\in\Tp}\PP(\xi)$ into
the pairs resolved in Step~1 and those that reach Step~2, and write the latter part as
$\sum_{(\xi,e)}\sum_{\mathsf D}\varpi(\mathsf D\mid \chi(\xi,e))\PP(\xi)$, using that the weights
sum to $1$. Group the triples $(\xi,e,\mathsf D)$ of positive weight by their output
$\Phi_{\mathsf D}(\xi,e)\in\Ts$ and by their key. Given $\xi$ and the key, the output is
determined: $\omega'=\omega$ off $F^*$, $\omega'=\varphi$ on $F^*$, and the activation is switched
off on $\Qset(e)$. So each triple lies in exactly one group. By Lemma~\ref{lem:preimage} and
\eqref{eq:admissibleK}, the Step-2 contribution of an output $(\xi',P_0)$ is at most
$(1-s)^{-q}\sum_{\mathbf k\in\mathcal R(\xi',P_0)}\varpi_{\mathbf k}c_{\mathbf k}(p)\,\PP(\xi')
\le(1-s)^{-q}K\,\PP(\xi')$, and by Lemma~\ref{lem:step1} its Step-1 contribution is at most
$N_Qs(1-s)^{-q}(1-p)^{-1}\PP(\xi')$. Summing over the outputs, and using
$\sum_{(\xi',P)\in\Ts}\PP(\xi')=\sum_P\PP(P\ \textup{s-piv.})$, proves the claim.
\end{proof}

\subsection{The curve}\label{sec:curve-sparse}

\begin{proposition}[Curve with variable speed]\label{prop:curve}
Suppose that Proposition~\textup{\ref{prop:comparison-sparse}} holds with constants
$(q,N_Q,K)$ for all $L\ge5$, $p\in[p_{\rm lo},p_{\rm hi}]$ and $s\in[0,\frac12]$. Put
\begin{equation}\label{eq:W}
C_0(t)=(1-t)^{-q}\Big[K+\frac{N_Qt}{1-p_{\rm hi}}\Big],\qquad
W(s)=\int_0^s\frac{dt}{C_0(t)}\qquad(0\le s\le\tfrac12),
\end{equation}
and assume $p_{\rm lo}\le p_c-W(\frac12)$ and $p_c+W(\frac12)\le p_{\rm hi}$. Then for every
$s\in[0,\frac12]$:
\begin{enumerate}
\item[\textup{(a)}] $\theta^\dimi(p,s)=0$ for every $p<p_c+W(s)$;
\item[\textup{(b)}] if $p\in[p_c,p_c+W(s)]$ and $L\ge5$, then
$\theta_L(p,s)\le P_{p-W(s)}(0\leftrightarrow S_L)$, which is at most $e^{-\psi(p-W(s))L}$ when
$p<p_c+W(s)$;
\item[\textup{(c)}] if $p<p_c$, then $\theta_L(p,s)\le P_p(0\leftrightarrow S_L)\le e^{-\psi(p)L}$
for every $L\ge1$.
\end{enumerate}
Moreover
\begin{equation}\label{eq:W-lower}
W(s)\ge\frac{1-(1-s)^{q+1}}{(q+1)\big(K+N_Qs/(1-p_{\rm hi})\big)},\qquad
W(\tfrac12)\ge\frac{1-2^{-(q+1)}}{(q+1)\big(K+N_Q/(2(1-p_{\rm hi}))\big)} .
\end{equation}
\end{proposition}

\begin{proof}
Part (c), and part (a) for $p<p_c$, follow from $\eta\le\omega$ and
\cite[Thm.~5.4]{Grimmett1999}. Let $p\in[p_c,p_c+W(s)]$ and $p_0=p-W(s)\in[p_c-W(s),p_c]$. Put
$p(t)=p_0+W(t)$ for $t\in[0,s]$; then $p(t)\in[p_0,p]\subseteq[p_{\rm lo},p_{\rm hi}]$, since $W$
is increasing and $s\le\frac12$, and $p'(t)=1/C_0(t)>0$. Fix $L\ge5$. The function
$f(t)=\theta_L(p(t),t)$ is continuously differentiable, since $\theta_L$ is a polynomial (Lemma~\ref{lem:finite}), and by
Lemma~\ref{lem:russo} and Proposition~\ref{prop:comparison-sparse},
\[
f'(t)=p'(t)\,\partial_p\theta_L+\partial_s\theta_L
\le\Big[\frac{C(p(t),t)}{C_0(t)}-1\Big]\sum_P\PP(P\ \textup{s-piv.})\le0,
\]
because $C(p,t)\le C_0(t)$ for $p\le p_{\rm hi}$. Hence $\theta_L(p,s)=f(s)\le f(0)
=P_{p_0}(0\leftrightarrow S_L)$, since $\eta=\omega$ almost surely at $s=0$. This comparison does
not use $p_0<p_c$, so it holds on the closed interval; this is (b), with the exponential bound for
$p_0<p_c$ from \cite[Thm.~5.4]{Grimmett1999} as in Proposition~\ref{prop:strict}. For
$p<p_c+W(s)$, letting $L\to\infty$ gives $\theta^\dimi(p,s)\le\theta(p_0)=0$. For
\eqref{eq:W-lower}, note that
$K+N_Qt/(1-p_{\rm hi})\le K+N_Qs/(1-p_{\rm hi})$ on $[0,s]$ and
$\int_0^s(1-t)^q\,dt=(1-(1-s)^{q+1})/(q+1)$.
\end{proof}

The variable speed $1/C_0(t)$ pays the cost $(1-t)^{-q}$ of the deactivated plaquettes along
the curve: the width $W(\frac12)$ is about $1/(q+1)$ times the initial speed $1/K$. No a priori interval
such as $[p_c/2,(1+p_c)/2]$ is needed, only a rigorous bracket around $p_c$ of width much larger
than $W(\frac12)$.

\subsection{The octahedral rule: a closed form for every \texorpdfstring{$d\ge3$}{d>=3}}\label{sec:octahedral}

\begin{lemma}[Octahedral geometry]\label{lem:oct-geometry}
Let $\mathcal O=\{v\in\Z^d:|v|\le1,\ |v|_1\le2\}$, and call $|v|_1\in\{0,1,2\}$ the
\emph{level} of $v\in\mathcal O$. For signed unit vectors $a,b$ of different axes put
$P_z(a,b)=\{z,z+a,z+a+b,z+b\}$, a plaquette.
\begin{enumerate}
\item[\textup{(a)}] Every plaquette $P$ with $V(P)\subset z+\mathcal O$ has $z$ as a corner, and
these plaquettes are the $4\binom d2$ plaquettes $P_z(a,b)$.
\item[\textup{(b)}] For a plaquette $P$, the edges $e$ with $V(P)\subset\Lambda(e)$ are exactly
the $4d$ edges $\{z,z+e_k\}$ with $z\in V(P)$ and $1\le k\le d$.
\item[\textup{(c)}] The entry vertices of $z+\mathcal O$ are all its vertices except $z$.
\item[\textup{(d)}] $\mathcal O^+:=\mathcal O\cup\{v:v\text{ has a neighbour in }\mathcal O\}
=\{v:|v|\le2,\ |v|_1\le3\}$, and $|\mathcal O^+|=(2d+3)(2d^2+1)/3$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $P=w+\{0,e_i,e_j,e_i+e_j\}$ and $r=\sum_{k\ne i,j}|w_k-z_k|$. The bound $|v-z|\le1$ for
the corners $v$ forces $w_i-z_i,\,w_j-z_j\in\{-1,0\}$, so the four corners have
$\ell^1$-distances $r$, $r+1$, $r+1$ and $r+2$ from $z$. They are all at most $2$ only if
$r=0$, and then $z$ is a corner. (b) This follows from (a) with $z=z(e)$; conversely
$V(P)-z\subset\mathcal O$ for $z\in V(P)$. (c) The neighbours of $z$ have level $1$; the vertex
$z+a$ has the neighbour $z+2a\notin z+\mathcal O$, and $z+a+b$ has the neighbour $z+2a+b$.
(d) A neighbour of a vertex of $\mathcal O$ satisfies both bounds; conversely, removing one unit
from a coordinate of maximal modulus of such a $v$ gives a neighbour in $\mathcal O$. Counting by
the size of the support gives $1+4d+12\binom d2+8\binom d3=(2d+3)(2d^2+1)/3$.
\end{proof}

\begin{definition}[The octahedral rule]\label{def:oct-rule}
Let $d\ge3$ and $\Lambda_0=\mathcal O$. Write $X=x'-z$ and $Y=y'-z$, let $S(v)$ be the list of
the signed unit vectors of $v\in\mathcal O$ in increasing order of their axes, so that $v$ is
the sum of the entries of $S(v)$, and let ``first'' refer to the order
$+e_1,-e_1,+e_2,-e_2,\dots$ of signed unit vectors. Arcs are displayed as vertex lists.

\emph{Type B, and type N with $z\ne0$}, in which the origin plays the role of $x'$, so that
$X=-z$:
\begin{itemize}
\item[G] If some $a\in S(X)$ and $b\in S(Y)$ have different axes and $a+b\notin\{X,Y\}$, take the
first such pair in a fixed order: $P_0=P_z(a,b)$, with internal pair $\{z,z+a+b\}$ and terminals
$\{z+a,z+b\}$; the arcs are $(x')$ if $X=a$ and $(x',z+a)$ otherwise, and $(y')$ if $Y=b$ and
$(y',z+b)$ otherwise.
\item[F1] Otherwise, if $X=a$ and $Y=-a$: let $c$ be the first signed unit vector off the axis of
$a$; $P_0=P_z(a,c)$, with internal pair $\{z,z+a+c\}$; the arcs are $(x')$ and
$(y',z-a+c,z+c)$.
\item[F2] Otherwise, if $\{X,Y\}=\{a,a+b\}$: for each of the $2(d-2)$ signed unit vectors $c$
whose axis is neither that of $a$ nor that of $b$, with weight $1/(2(d-2))$, $P_0=P_z(b,c)$, with
internal pair $\{z,z+b+c\}$ and terminals $\{z+b,z+c\}$; the arcs are $(z+a,z+a+c,z+c)$ from the
attachment of level $1$ and $(z+a+b,z+b)$ from the attachment of level $2$.
\item[F3] Otherwise $X=a_1+a_2$ and $Y=a_1-a_2$, where $a_1$ is the common entry of $S(X)$ and
$S(Y)$: $P_0=P_z(a_1,a_2)$, with internal pair $\{z+a_1,z+a_2\}$ and terminals $\{z,x'\}$; the
arcs are $(x')$ and $(y',z-a_2,z)$.
\end{itemize}
\emph{Type N with $z=0$}, which is type N-int:
\begin{itemize}
\item[N1] If $Y=a$: let $b$ be the first signed unit vector off the axis of $a$;
$P_0=P_0(a,b)$, with internal pair $\{0,a+b\}$, and the arc $(y')$.
\item[N2] If $Y=a+c$ with $S(Y)=(a,c)$: $P_0=P_0(a,-c)$, with internal pair $\{0,a-c\}$ and
terminals $\{a,-c\}$, and the arc $(y',a)$.
\end{itemize}
\emph{Type S}, with $e=\{z,z+e_k\}$:
\begin{itemize}
\item[S1] If $|z|=L$, then $z_k=-L$, $|z_i|\le L-1$ for $i\ne k$, and $e_k\in S(X)$.
\emph{S1a:} if $X=e_k$, let $g$ be the first signed unit vector off axis $k$; $P_0=P_z(e_k,g)$,
with internal pair $\{z,z+e_k+g\}$, and the arc $(x')$. \emph{S1b:} if $X=e_k+h$,
$P_0=P_z(e_k,h)$, with internal pair $\{z+e_k,z+h\}$ and terminals $\{x',z\}$, and the arc
$(x')$.
\item[S2] If $|z|\le L-1$, let $i^*$ be the least $i$ with $|z_i|=L-1$ and
$f=\sgn(z_{i^*})e_{i^*}$; then $f\notin S(X)$. \emph{S2a:} if $X=h$ with the axis of $h$
different from $i^*$, $P_0=P_z(h,f)$, with internal pair $\{z,z+h+f\}$, and the arc $(x')$.
\emph{S2b:} if $X=-f$, let $g$ be the first signed unit vector off axis $i^*$; $P_0=P_z(f,g)$,
with internal pair $\{z+f,z+g\}$ and terminals $\{z,z+f+g\}$, and the arc $(x',z)$.
\emph{S2c:} if $X$ has level $2$, let $h$ be the entry of $S(X)$ other than $-f$ if $-f\in S(X)$,
and the first entry otherwise; $P_0=P_z(h,f)$, with internal pair $\{z,z+h+f\}$, and the arc
$(x',z+h)$.
\end{itemize}
All weights are $1$ except in case F2.
\end{definition}

\begin{lemma}[Validity and costs of the octahedral rule]\label{lem:oct-valid}
The cases of Definition~\textup{\ref{def:oct-rule}} are exhaustive, every design satisfies
\textup{(H1)--(H6)}, $e\in F(I)$, so that $F^*=F(I)$, and
$(|O|,|F^*\setminus O|)$ equals $(4,4d-4)$, $(5,6d-7)$ or $(6,8d-10)$ in case \textup{G} with
$0$, $1$ or $2$ nontrivial arcs; $(6,8d-9)$ in cases \textup{F1} and \textup{F3};
$(7,10d-12)$ in case \textup{F2}; $(4,4d-4)$ in cases \textup{N1}, \textup{S1a}, \textup{S1b}
and \textup{S2a}; and $(5,6d-7)$ in cases \textup{N2}, \textup{S2b} and \textup{S2c}.
\end{lemma}

\begin{proof}
\emph{Exhaustiveness in types B and N.} If $X$ and $Y$ both have level $1$, different axes give
case G, since $a+b$ has level $2$, and the same axis gives $Y=-X$, case F1. If $X=a$ has level
$1$ and $Y$ has level $2$, then G fails exactly when every $b\in S(Y)$ off the axis of $a$ has
$a+b=Y$, that is, when $a\in S(Y)$; this is case F2, and symmetrically with $X$ and $Y$
exchanged. If both have level $2$ and their sets of axes differ, some pair $(a,b)$ has $a+b$ on a
third set of axes, which is case G; if the sets of axes agree and $Y=-X$, a pair of entries of
different axes works, again case G; and if exactly one entry is common, both candidate pairs sum
to $X$ or to $Y$, which is case F3. \emph{Exhaustiveness in type S.} If $|z|=L$, then, since an
endpoint of $e$ lies in $B_{L-1}$, $z_k=-L$ and $|z_i|\le L-1$ for $i\ne k$, and $x'\in B_{L-1}$
forces $X_k=1$. If $|z|\le L-1$, then $\Lambda(e)\not\subset B_{L-1}$ gives some $|z_i|=L-1$, and
$x'\in B_{L-1}$ forces $f\notin S(X)$; moreover $X\ne0$ by Lemma~\ref{lem:oct-geometry}(c), and the
cases S2a, S2b and S2c cover all remaining $X$.

\emph{Hypotheses.} In every case the arcs are the displayed paths of length at most $2$ inside
$z+\mathcal O$; they avoid the internal pair, meet $V(P_0)$ only in their last vertex, are
disjoint, and do not contain the other attachment. This is a direct inspection; for example, in
case G, $x'\ne z+a+b$ by the defining condition and $x'\ne z+b$ since $a\ne b$; in case F2, the
sets $\{z+a,z+a+c,z+c\}$ and $\{z+a+b,z+b\}$ are disjoint and neither arc meets $P_z(b,c)$ before
its end; and in case F3, $y'-(z-a_2)=a_1$. Attachments are never insulated, so in type N with
$z\ne0$ the origin does not lie in $I$. In type S the arc vertices lie in $B_{L-1}$: $x'$ by
assumption, $z$ in case S2b, and $z+h$ in case S2c because $x'\in B_{L-1}$ controls the
coordinate of $h$. The internal vertex $z$ (S1a), $z+h$ (S1b), $z+h+f$ (S2a, S2c) or $z+f$ (S2b)
lies on $S_L$; and the other terminal, $z+g$ (S1a), $z$ (S1b), $z+f$ (S2a, S2c) or $z+f+g$ (S2b),
lies outside $B_{L-1}$, which is (H6).

\emph{Costs.} We have $|O|=4+(\text{number of arc edges})$ and $|F(I)|=2d|I|-|E(I)|$, where $E(I)$
is the set of edges with both endpoints in $I$. In case G, $I=\{z,z+a+b\}$ together with $z+a$
and $z+b$ for nontrivial arcs, and $|E(I)|=0,2,4$. In case F1, $I=\{z,z+a+c,z-a+c,z+c\}$ and
$|E(I)|=3$; in case F2, $I=V(P_0)\cup\{z+a+c\}$ and $|E(I)|=5$; in case F3,
$I=\{z+a_1,z+a_2,z-a_2,z\}$ and $|E(I)|=3$. In cases N1, S1a, S1b and S2a, $|I|=2$ and
$|E(I)|=0$; in cases N2, S2b and S2c, $|I|=3$ and $|E(I)|=2$. Finally $z\in I$ in every case
except S1b, where $z+e_k\in I$; so $e\in F(I)$.
\end{proof}

\begin{lemma}[Realized keys of the octahedral rule]\label{lem:oct-mult}
For the octahedral rule, every output $(\xi',P_0)\in\Ts$ and every $p\in(0,1)$,
\[
\sum_{\mathbf k\in\mathcal R(\xi',P_0)}\varpi_{\mathbf k}c_{\mathbf k}(p)\le K_d(p):=
2d\Big[\max\Big(\frac{c_{7,10d-12}(p)}{2(d-2)},\,c_{6,8d-9}(p)\Big)+c_{6,8d-9}(p)\Big].
\]
\end{lemma}

\begin{proof}
We drop the factor $\varrho(p_{\rm hi})^{n(\mathbf k)}\le1$. By
Lemma~\ref{lem:oct-geometry}(b), the keys with labelled plaquette $P_0$ live on the $4d$ edges
$\{z,z+e_k\}$ with $z\in V(P_0)$: $2d$ with $z$ internal and $2d$ with $z$ a terminal. By
Lemma~\ref{lem:arcs}, at most one key per edge is realized, and at most two at an edge of type
N-int. Keys of case F2 have $\varpi_{\mathbf k}=1/(2(d-2))$, because only configurations of case
F2 produce them, with that weight, and distinct $c$ give distinct patterns; all other keys have
$\varpi_{\mathbf k}\le1$. At an edge whose $z$ is internal, the possible cases are G, F1, F2, N1,
N2, S1a, S2a and S2c, and the realized keys contribute at most
$\max(c_{7,10d-12}/(2(d-2)),c_{6,8d-9})$. Indeed $c_{6,8d-10}$, $c_{5,6d-7}$ and $c_{4,4d-4}$ are at
most $c_{6,8d-9}$, and the at most two keys of type N-int contribute at most
$2c_{5,6d-7}\le c_{6,8d-9}$, because $2c_{5,6d-7}/c_{6,8d-9}=2p(1-p)^{2d-2}\le2p(1-p)\le\frac12$.
At an edge whose $z$ is a terminal, the possible cases are F3, S1b and S2b, and the bound is
$c_{6,8d-9}$.
\end{proof}

\begin{lemma}[Covering counts]\label{lem:oct-counts}
For the octahedron,
$q(d)=\frac43d^2(d-1)(2d^2-3d+4)$ and $N_Q(d)=\frac83d^2(2d^2-3d+4)$.
\end{lemma}

\begin{proof}
Fix a plane $\{i,j\}$ and a plaquette $w+\{0,e_i,e_j,e_i+e_j\}$. It meets $\mathcal O^+$ iff
some corner $v$ has $|v|\le2$ and $|v|_1\le3$. Minimizing over the corners, the $i$-th
coordinate contributes $m(w_i)=\min(|w_i|,|w_i+1|)$, and likewise for $j$, so the condition is
$m(w_i)+m(w_j)+|w_\perp|_1\le3$, $m(w_i),m(w_j)\le2$ and $|w_\perp|\le2$, where
$w_\perp\in\Z^n$, $n=d-2$, collects the other coordinates. Each value $r\ge0$ of $m$ has exactly
two preimages. With $B_t=\#\{y\in\Z^n:|y|\le2,\ |y|_1\le t\}$ one has $B_0=1$, $B_1=1+2n$,
$B_2=1+2n+2n^2$ and $B_3=1+\frac23n+2n^2+\frac43n^3$, by counting supports of size $1$, $2$ and
$3$. The pairs $(m(w_i),m(w_j))$ with sum $0,1,2,3$ number $1,2,3,2$, so each plane contributes
\[
M=4(B_3+2B_2+3B_1+2B_0)=4\big(8+\tfrac{32}3n+6n^2+\tfrac43n^3\big)=\tfrac83d(2d^2-3d+4)
\]
plaquettes, and $q=\binom d2M$. For $N_Q$, $\#\{e:P\in\Qset(e)\}=d\,|V(P)-\mathcal O^+|$, and the
same computation with $m'(x)=\min(|x|,|x-1|)$, which also has two preimages per value, gives
$|V(P)-\mathcal O^+|=M$.
\end{proof}

\begin{theorem}[Octahedral window, $d\ge3$]\label{thm:octahedral}
Let $d\ge3$, let $q=q(d)$ and $N_Q=N_Q(d)$ be as in Lemma~\textup{\ref{lem:oct-counts}}, let
$0<p_-<p_c(d)<p_+<1$, put $c(a,b)=\max_{p\in\{p_-,p_+\}}c_{a,b}(p)$ and
\begin{equation}\label{eq:E81}
\begin{aligned}
K_d&=2d\Big[\max\Big(\frac{c(7,10d-12)}{2(d-2)},\,c(6,8d-9)\Big)+c(6,8d-9)\Big],\\
W_d&=\frac{1-2^{-(q+1)}}{(q+1)\big(K_d+N_Q/(2(1-p_+))\big)},
\end{aligned}
\end{equation}
and assume that $p_c(d)-p_-$ and $p_+-p_c(d)$ are at least $1/((q+1)K_d)$. Then
Proposition~\textup{\ref{prop:curve}} applies to the octahedral rule on $[p_-,p_+]$ with $K=K_d$,
and $W(\frac12)\ge W_d$. In particular Proposition~\textup{\ref{prop:strict}(a)--(c)} hold at
$s=\frac12$ with $g_d=2W_d$, and with $L\ge5$ in \textup{(b)}. The assumption holds whenever
$p_+\ge p_c(d)+10^{-6}$ and either $p_-=\frac1{2d}$ or $p_-\le p_c(d)-10^{-6}$.
\end{theorem}

\begin{proof}
By Lemmas~\ref{lem:oct-valid} and~\ref{lem:oct-mult}, the sum over the realized keys of every
output is at most $K_d(p)$. On $[p_-,p_+]$ each $c_{a,b}(p)$ is at most $c(a,b)$, by
\eqref{eq:endpoint-max}, so $K_d(p)\le K_d$ there. Thus $K_d$ is admissible, and
Proposition~\ref{prop:comparison-sparse} holds with $K=K_d$. Since $C_0(t)\ge(1-t)^{-q}K_d$,
\[
W(\tfrac12)\le\frac1{K_d}\int_0^{1/2}(1-t)^q\,dt\le\frac1{(q+1)K_d},
\]
so the assumption gives the bracket conditions of Proposition~\ref{prop:curve}, and
\eqref{eq:W-lower} gives $W(\frac12)\ge W_d$. Parts (a)--(c) of Proposition~\ref{prop:curve}
at $s=\frac12$ then give those of Proposition~\ref{prop:strict} with $g_d=2W_d$, because
$P_{p-W(1/2)}(0\leftrightarrow S_L)\le P_{p-W_d}(0\leftrightarrow S_L)$.

For the last statement, $K_d\ge1$ and $q(d)\ge4d^2$ give
$1/((q+1)K_d)\le1/(4d^2)\le\frac1{2d(2d-1)}\le p_c(d)-\frac1{2d}$, by $p_c(d)\ge1/(2d-1)$
\cite[(1.12)--(1.13)]{Grimmett1999}. Moreover $K_d\ge4d\min_{0<p<1}c_{6,8d-9}(p)\ge
12\min_{0<p<1}c_{6,15}(p)=12(7/2)^6(7/5)^{15}>10^6$, so $1/((q+1)K_d)<10^{-6}$.
\end{proof}

\emph{Admissible brackets.} For the upper end one may take $p_+=\frac7{20}$ for every
$d\ge3$, since $p_c(d)\le p_c(3)\le p_c(\mathbb T)=2\sin\frac\pi{18}<0.3473$: here $\Z^3$ covers
the triangular lattice $\mathbb T$ \cite[Thm.~1]{BenjaminiSchramm1996}, as restated in
\cite[p.~8]{GPS2026}, and $p_c(\mathbb T)=2\sin\frac\pi{18}$ \cite[Thm.~11.116 and
p.~333]{Grimmett1999}. A sharper bound is due to Gomes, Pereira and Sanchis
\cite[Thm.~2.1]{GPS2026}, who prove $p_c(d)\le p^*(d)$, where $p^*(d)$ is the root in $(0,1)$ of
$h(p)=\prod_{i=0}^2(1-x_i)-2+\sum_{i=0}^2x_i$ with $x_i=(1-p)^{\lfloor(d+i)/3\rfloor}$; since
$\partial h/\partial x_j=1-\prod_{i\ne j}(1-x_i)\ge0$ and each $x_j$ decreases in $p$, the function
$h$ is nonincreasing, so $h(\bar p)<0$ implies $p^*(d)<\bar p$. For the lower end one may take
$p_-=\frac1{2d}$, or $p_-=1/\mu_d-10^{-6}$ with a rigorous upper bound $\mu_d$ on the connective
constant, using $p_c(d)\ge1/\mu_d$ \cite[(1.12)--(1.13)]{Grimmett1999}; Pönitz and Tittmann
\cite[Table~2]{PonitzTittmann2000} give $\mu_3\le4.7387$ and $\mu_4\le6.8040$.

\begin{table}[htb]
\centering
\small
\begin{tabular}{rllrrrll}
$d$ & $p_-$ & $p_+$ & $q$ & $N_Q$ & $\log_2K_d$ & $g_d\ge$ & $\beta_*(d)\ge$\\
\hline
$3$ & $0.211027$ & $0.347298$ & $312$ & $312$ & $23.723$ & $4.6135\cdot10^{-10}$ & $10.317$\\
$4$ & $0.146971$ & $0.278746$ & $1536$ & $1024$ & $27.385$ & $7.4257\cdot10^{-12}$ & $12.200$\\
$5$ & $0.1$ & $0.228327$ & $5200$ & $2600$ & $30.206$ & $3.1056\cdot10^{-13}$ & $13.595$\\
$6$ & $0.083333$ & $0.192101$ & $13920$ & $5568$ & $32.334$ & $2.6535\cdot10^{-14}$ & $14.734$\\
$7$ & $0.071429$ & $0.168116$ & $31752$ & $10584$ & $34.184$ & $3.2281\cdot10^{-15}$ & $15.710$\\
$8$ & $0.0625$ & $0.148514$ & $64512$ & $18432$ & $35.734$ & $5.4247\cdot10^{-16}$ & $16.535$\\
$10$ & $0.05$ & $0.120502$ & $208800$ & $46400$ & $38.278$ & $2.8748\cdot10^{-17}$ & $17.892$\\
$20$ & $0.025$ & $0.062039$ & $7539200$ & $793600$ & $45.872$ & $4.1207\cdot10^{-21}$ & $21.971$\\
$100$ & $0.005$ & $0.012719$ & $26009280000$ & $525440000$ & $62.616$ & $1.0877\cdot10^{-29}$ & $31.042$
\end{tabular}
\caption{The constant $g_d=2W_d$ of Theorem~\ref{thm:octahedral}, for which the window
$(p_c(d),p_c(d)+W_d)$ has width $W_d=g_d/2$. The upper end $p_+$ is exactly
the displayed six-decimal number; it equals $\bar p+10^{-6}$ for a six-decimal $\bar p$ with
$h(\bar p)<0$, checked in exact arithmetic, so $p_+-p_c(d)>10^{-6}$. The lower end is exactly
$10000/47387-10^{-6}$ for $d=3$, $10000/68040-10^{-6}$ for $d=4$ and $\frac1{2d}$ for $d\ge5$, and
is shown rounded. The values of $g_d$ and $\beta_*(d)=\frac12\ln(2p_-/g_d)$ are floors of exact
rational evaluations, and $\log_2K_d$ is rounded to three decimals. With $p_\pm=\frac1{2d},\frac7{20}$
instead one gets, for instance, $g_3\ge2.3957\cdot10^{-10}$ and $g_4\ge2.0797\cdot10^{-12}$.}
\label{tab:octahedral}
\end{table}

Table~\ref{tab:octahedral} evaluates \eqref{eq:E81}. For the tabulated dimensions and
brackets, $d^{12}g_d$ lies between $10^{-5}$ and $2.5\cdot10^{-4}$; with the universal bracket
$p_+=\frac7{20}$ the window decays exponentially in $d$, since
$c_{7,10d-12}(\frac7{20})\ge(\frac{20}{13})^{10d-12}$. In $d=3$ the cube certificate of
Section~\ref{sec:certificates} with vertex coins gives a window $32$ times wider.

\subsection{Compatible keys and coins}\label{sec:coins}

Theorem~\ref{thm:octahedral} needs nothing more. For the tabulated cube rule of
Section~\ref{sec:certificates} we use two refinements: the keys realized by one output must agree
with each other, and the activation factor can be reduced by coins.

\begin{definition}[Compatibility]\label{def:compat}
Two keys $\mathbf k_1,\mathbf k_2$ with the same labelled plaquette (that is, the same $P_0$
and the same internal pair) and with edges $e_1,e_2$ are \emph{compatible} if (i)
$\varphi_1=\varphi_2$ on $F^*(\mathbf k_1)\cap F^*(\mathbf k_2)$, and (ii) for
$(i,j)\in\{(1,2),(2,1)\}$ there is $V\in\mathcal V(\mathbf k_i)$ such that every $u\in V$ has a
neighbour $w\notin\Lambda(e_i)$ with $\{u,w\}\notin F^*(\mathbf k_j)$ or
$\varphi_j(\{u,w\})=1$.
\end{definition}

\begin{corollary}[Realized keys form a clique]\label{cor:clique}
Let $(\xi',P_0)\in\Ts$. If $\mathrm{Pre}(\xi',\mathbf k)\ne\emptyset$, then \textup{(i)}
$\omega'|_{F^*(\mathbf k)}=\varphi$, and \textup{(ii)} for some $V\in\mathcal V(\mathbf k)$, every
$u\in V$ has an $\omega'$-open edge to a vertex outside $\Lambda(e)$. The internal pair of $P_0$ is
determined by the degrees in $\omega'$, and the keys realized by $(\xi',P_0)$ form a clique of the
compatibility graph on the keys with that labelled plaquette.
\end{corollary}

\begin{proof}
(i) is the definition of $\omega'$, and (ii) is Lemma~\ref{lem:design}(b) for the design that
is used. By (i), two realized keys have patterns equal to $\omega'$ on their domains, and the open
edge of (ii) is not designed closed by the other key.
\end{proof}

\begin{lemma}[Endpoints]\label{lem:endpoints}
The maximum of $\sum_{\mathbf k\in\mathcal K}\varpi_{\mathbf k}c_{\mathbf k}(p)$ over labelled
plaquettes, over cliques $\mathcal K$ of the compatibility graph on the keys with that labelled
plaquette, and over $p\in\{p_{\rm lo},p_{\rm hi}\}$, is admissible.
\end{lemma}

\begin{proof}
This follows from Corollary~\ref{cor:clique} and \eqref{eq:endpoint-max}.
\end{proof}

The factor $(1-s)^{-q}$ counts the activation variables near a region. It can be reduced by
letting sets of plaquettes that can never carry two diamonds at once share one activation variable.
This is a variant of the random selection device of Grimmett and Stacey
\cite[pp.~1802--1803]{GrimmettStacey1998}, which uses auxiliary variables so that no two cycles
with a common vertex are diminished simultaneously.

\begin{definition}[Coins]\label{def:coins}
A \emph{coin partition} is a partition $\mathfrak C$ of $\Plaq$ such that any two plaquettes in
one coin share an edge. Let $\mathrm{coin}(P)$ be the coin of $P$, let
$\Omega_{\mathfrak C}=\{0,1\}^{\Edges}\times\{0,1\}^{\mathfrak C}$ carry the product law
$\PP^{\mathfrak C}_{p,s}=\mathrm{Bern}(p)^{\otimes\Edges}\otimes\mathrm{Bern}(s)^{\otimes\mathfrak C}$,
and put
\[
\eta_{\mathfrak C}(\omega,\alpha)_f=\omega_f\prod_{P\ni f}\big(1-\alpha_{\mathrm{coin}(P)}\1\{P\in\Dia(\omega)\}\big),
\]
$\Qset_{\mathfrak C}(e)=\{\mathrm{coin}(P):P\in\Qset(e)\}$,
$q_{\mathfrak C}=\max_e|\Qset_{\mathfrak C}(e)|$ and
$N_{\mathfrak C}=\max_{C\in\mathfrak C}\#\{e:C\in\Qset_{\mathfrak C}(e)\}$. In $d=3$ we use the
\emph{vertex coins}: $\mathrm{coin}(P)$ is the lexicographically least corner of $P$. The three
plaquettes with a given least corner pairwise share an edge.
\end{definition}

\begin{proposition}[Coins]\label{prop:coins}
For a coin partition:
\begin{enumerate}
\item[\textup{(a)}] the law of $(\omega,\eta_{\mathfrak C})$ under $\PP^{\mathfrak C}_{p,s}$
equals the law of $(\omega,\eta)$ under $\PP_{p,s}$; in particular $\theta_L$ and
$\theta^\dimi$ are unchanged, and Lemma~\textup{\ref{lem:law}} holds for coins;
\item[\textup{(b)}] Proposition~\textup{\ref{prop:comparison-sparse}} holds in
$\Omega_{\mathfrak C}$, with s-pivotal coins in place of s-pivotal plaquettes and
$(q_{\mathfrak C},N_{\mathfrak C})$ in place of $(q,N_Q)$, for every constant $K$ whose
admissibility is derived, as in Sections~\textup{\ref{sec:octahedral}}
and~\textup{\ref{sec:certificates}}, from Corollary~\textup{\ref{cor:clique}},
Lemma~\textup{\ref{lem:arcs}} and the costs of keys;
\item[\textup{(c)}] hence Proposition~\textup{\ref{prop:curve}} and \eqref{eq:W-lower} hold with
$(q_{\mathfrak C},N_{\mathfrak C})$ in place of $(q,N_Q)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Distinct isolated diamonds share no edge (Lemma~\ref{lem:disjoint}(c)), so a coin contains
at most one isolated diamond of $\omega$, and $P\mapsto\mathrm{coin}(P)$ is injective on
$\Dia(\omega)$. Given $\omega$, the selectors $(\alpha_{\mathrm{coin}(P)})_{P\in\Dia(\omega)}$
are therefore iid Bernoulli$(s)$, exactly like $(\alpha_P)_{P\in\Dia(\omega)}$ under
$\PP_{p,s}$, and $\eta_{\mathfrak C}$ is the same function of $\omega$ and of the selected
diamonds as $\eta$.

(b) Lemmas~\ref{lem:finite} and~\ref{lem:russo} hold in $\Omega_{\mathfrak C}$ with the same
proofs, since $\eta_{\mathfrak C}$ is decreasing in $\alpha$ and coins are finite. In Step~1 the
active coins of $\Qset_{\mathfrak C}(e)$ are switched off in a fixed order; the first index at
which $\Cross_L$ holds for $\omega^{e,0}$ yields an s-pivotal coin, and, as in
Lemma~\ref{lem:step1}, its preimages weigh at most
$N_{\mathfrak C}s(1-s)^{-q_{\mathfrak C}}(1-p)^{-1}$ times the output. Otherwise all coins of
$\Qset_{\mathfrak C}(e)$ are off, so every $P\in\Qset(e)$ has factor $1$, and
Lemma~\ref{lem:locality-gen}(i),(ii) hold. For (iii), switching on $C_0=\mathrm{coin}(P_0)$
removes exactly $E(P_0)$ when $P_0\in\Dia(\omega')$: $P_0$ is the only isolated diamond in $C_0$,
and every other plaquette that meets $F(e)$ has its coin off. So Lemma~\ref{lem:design} holds
with ``the coin $C_0$ is s-pivotal''. Given the output $(\xi',C_0)$, the plaquette $P_0$ is the
unique isolated diamond of $\omega'$ in $C_0$, and its internal pair is read from $\omega'$. So
the keys and costs are those of Section~\ref{sec:keys}, and Corollary~\ref{cor:clique} and
Lemma~\ref{lem:arcs} hold verbatim for the keys realized by
$(\xi',C_0)$, since they involve only $\omega'$ and the designs. The activation sum in
Lemma~\ref{lem:preimage} now runs over the coins of $\Qset_{\mathfrak C}(e)$ and gives
$(1-s)^{-|\Qset_{\mathfrak C}(e)|}\le(1-s)^{-q_{\mathfrak C}}$.

(c) Proposition~\ref{prop:curve} uses only the Russo formula and the comparison inequality,
both valid in $\Omega_{\mathfrak C}$, and $\theta_L$ is the same polynomial by (a).
\end{proof}

For the cube with vertex coins, $q_{\mathfrak C}=78$ and $N_{\mathfrak C}=234$; these counts are
derived in Appendix~\ref{app:values}, and the certificate program recomputes them and checks that
the members of each coin share an edge.

\subsection{A computer-assisted certificate in \texorpdfstring{$d=3$}{d=3}}\label{sec:certificates}

Let $d=3$ and $\Lambda_0=\{0,1\}^3$. The regions are small enough that an optimized randomized rule
for types B and N can be stored as a table and checked by computer; for type S we use a
deterministic rule $R_S$ and the reduction below.

\emph{The rule $T_3$.} The table $T_3$ assigns to each of the $336$ configurations of types B and N
a probability vector, with positive rational weights, over designs that satisfy (H1)--(H6). The
weights were chosen by a linear program; any table that passes the checks below gives a valid
certificate. Appendix~\ref{app:cert-cube} describes the table.

\emph{The type-S rule.} For a type-S configuration $(z,k,x';L)$, the rule $R_S$ considers every
labelled plaquette $P_0$ with $V(P_0)\subset\Lambda(e)$, $x'\notin\{a,b\}$, an internal vertex on
$S_L$ and exactly one terminal $u$ in $B_{L-1}$, and every self-avoiding lattice path from $x'$ to
$u$ in $(\Lambda(e)\cap B_{L-1})\setminus\{a,b,w\}$, where $w$ is the other terminal. It chooses
the design that minimizes $\max_{p\in\{p_{\rm lo},p_{\rm hi}\}}c_{\mathbf k}(p)$, with ties broken
by the lexicographically least description in coordinates relative to $z$. Such designs satisfy
(H1)--(H6) by construction.

\begin{lemma}[Type S does not depend on $L$]\label{lem:typeS-L}
Let $L\ge5$. For $z\in B_L$, let the \emph{profile} of $z$
record, for each coordinate $i$, the pair $(L-|z_i|,\sgn z_i)$ if $|z_i|\ge L-2$, and a symbol
$\ast$ otherwise. The type-S configurations at $z$, the candidate designs of $R_S$ written
relative to $z$, the hypotheses \textup{(H1)--(H6)}, $n(\mathbf k)$ and the costs depend on $z$
only through its profile, and every profile in $\{\ast,(0,\pm),(1,\pm),(2,\pm)\}^d$ occurs for
every $L\ge5$. Hence a verification of type S at one $L\ge5$ covers all $L\ge5$.
\end{lemma}

\begin{proof}
These objects are determined by the position of the origin and by the indicators of
$\{|z+v|\le L-1\}$ and $\{|z+v|=L\}$ for $v\in\Lambda_0^+\subset\{-2,\dots,2\}^d$; neighbours of
the region are needed for the entry condition on $x'$. Coordinatewise, $|z_i+v_i|\le L-1$ if
$|z_i|\le L-3$, and $|z_i+v_i|=|z_i|+\sgn(z_i)v_i$ if $|z_i|\ge L-2\ge3>|v_i|$, a function of
$(L-|z_i|,\sgn z_i,v_i)$; and $|z+v|$ is the maximum over the coordinates. Type S forces
$|z_i|\ge L-2$ for some $i$, so every vertex of $\Lambda(e)$ has norm at least $L-3\ge2$; hence
the origin is neither in $\Lambda(e)$ nor in $I$. The value $\ast$ is realized by $z_i=0$.
\end{proof}

\begin{lemma}[Multiplicity of type-S keys]\label{lem:typeS-mult}
Every output whose realized keys are of type \textup{S} has
$\sum_{\mathbf k\in\mathcal R(\xi',P_0)}\varpi_{\mathbf k}c_{\mathbf k}(p)\le
6\max_{\mathbf k}\max_{p'\in\{p_{\rm lo},p_{\rm hi}\}}c_{\mathbf k}(p')$ for
$p\in[p_{\rm lo},p_{\rm hi}]$, the maximum over the keys of $R_S$.
\end{lemma}

\begin{proof}
A unit square lies in exactly two unit cubes of $\Z^3$, and each cube is $\Lambda(e)$ for the
three edges at its least corner; so at most $6$ edges carry keys with a given labelled plaquette.
By Lemma~\ref{lem:arcs} and (H6), at most one key per edge is realized, and
$\varpi_{\mathbf k}=1$ since $R_S$ is deterministic. By \eqref{eq:endpoint-max}, on the bracket
each $c_{\mathbf k}$ is at most its larger endpoint value, and by Lemma~\ref{lem:typeS-L} the worst
cost does not depend on $L$.
\end{proof}

\begin{lemma}[Families of keys]\label{lem:families}
In the rule $T_3\cup R_S$, each labelled plaquette carries keys of only one type: \textup{B},
\textup{N} or \textup{S}.
\end{lemma}

\begin{proof}
A type-S key has an internal vertex on $S_L$, while type-B and type-N keys have
$V(P_0)\subset B_{L-1}$. Every type-N design of $T_3$ has $0\in V(P_0)$, a property of the table
checked in the full reproduction (Appendix~\ref{app:cert-cube}), while a type-B key has
$V(P_0)\subset\Lambda(e)\not\ni0$. (The admissibility of $K$ in Theorem~\ref{thm:cube} does not
depend on this property of the table, since the verifier also bounds the joint cliques of type-B
and type-N keys directly.)
\end{proof}

Since the type-B rule is invariant under translations, the type-B keys on a labelled plaquette
are translates of the keys of one of finitely many \emph{bulk groups}; keys whose edge is not of
type B are then absent, which only removes vertices from cliques. Let $K_B$ be the maximum of the
clique values over the bulk groups and over $p\in\{p_{\rm lo},p_{\rm hi}\}$, $K_N$ the same over
the labelled plaquettes that carry type-N keys, and $K_S$ the bound of
Lemma~\ref{lem:typeS-mult}. By Lemma~\ref{lem:families} the keys realized by one output belong
to one type; for types B and N they form a clique (Corollary~\ref{cor:clique}). With
Lemma~\ref{lem:endpoints}, it follows that $K=\max(K_B,K_N,K_S)$ is admissible.

\begin{theorem}[Unit cube, $d=3$; computer-assisted]\label{thm:cube}
Let $d=3$, $\Lambda_0=\{0,1\}^3$, $p_{\rm lo}=\frac{211}{1000}$ and $p_{\rm hi}=\frac{3473}{10000}$.
For the rule $T_3\cup R_S$, $q=180$, $N_Q=180$,
\[
K_B=2^{20.704818\ldots}\ \text{(attained at $p_{\rm lo}$)},\qquad K_N=2^{15.2143\ldots},\qquad
K_S\le6\cdot2^{12.0559}\le2^{14.6409},
\]
so that $K=K_B=1709115.617\ldots$ is admissible, and Proposition~\textup{\ref{prop:curve}}
applies with $W(\frac12)\ge3.232324\cdot10^{-9}$. With vertex coins
\textup{(}$q_{\mathfrak C}=78$, $N_{\mathfrak C}=234$\textup{)},
$W(\frac12)\ge7.405526\cdot10^{-9}$, that is, $g_3\ge1.481105\cdot10^{-8}$.
\end{theorem}

The bracket is admissible: $p_c(3)\ge1/\mu_3\ge1/4.7387=0.21102\ldots$
\cite[(1.12)--(1.13)]{Grimmett1999}, \cite[Table~2]{PonitzTittmann2000}, and
$p_c(3)\le p_c(\mathbb T)=2\sin\frac\pi{18}=0.34729\ldots$, as in Section~\ref{sec:octahedral}; both margins exceed
$10^{-6}$, which is much larger than $W(\frac12)\le1/((q+1)K)$.

\emph{Verification.} Theorem~\ref{thm:cube} is a finite statement about the table $T_3$ and the
rule $R_S$. It was decided in exact rational arithmetic by a program written from the definitions
of this section, which shares no code with the program that produced the table. The program checks
that every option satisfies (H1)--(H5), that the weights of each configuration are positive and sum
to $1$, that the configuration lists are complete, and that $R_S$ has a design for every type-S
configuration at $L=5,6,7$, which covers every $L\ge5$ by Lemma~\ref{lem:typeS-L}; it enumerates
the maximal cliques of the compatibility graphs, which gives $K_B$ and $K_N$, and evaluates the
windows by \eqref{eq:W-lower}. Appendix~\ref{app:cert-cube} gives the details.

\subsection{Proof of Theorem~\ref{thm:windows}(ii) and (iii)}\label{sec:proof-windows-general}

By Theorem~\ref{thm:octahedral}, applied with an admissible bracket (for instance
$p_\pm=\frac1{2d},\frac7{20}$ for every $d\ge3$, or the brackets of Table~\ref{tab:octahedral}),
Proposition~\ref{prop:strict}(a)--(c) hold at $s=\frac12$ with $g_d=2W_d$ and $L\ge5$ in
(b); this is (ii). By Theorem~\ref{thm:cube} and Proposition~\ref{prop:coins}, which leaves
$\theta_L$ and $\theta^\dimi$ unchanged, Proposition~\ref{prop:curve} gives the same statements in
$d=3$ with $W(\frac12)\ge7.405526\cdot10^{-9}$, hence with $g_3=1.481105\cdot10^{-8}$; this is
(iii). Outside the proof of Theorem~\ref{thm:main}(1), which uses only
Proposition~\ref{prop:strict}(a) at $s=\frac12$, the rest of the paper uses
Proposition~\ref{prop:strict} only through the facts listed in Remark~\ref{rem:interface}, which
we have just established at $s=\frac12$. So Theorem~\ref{thm:main}, Corollaries~\ref{cor:newman}
and~\ref{cor:thresholds}, and Remarks~\ref{rem:mattis}, \ref{rem:fk} and~\ref{rem:pc} hold with
these values of $g_d$.

For Theorem~\ref{thm:general}, let $W$ be the function \eqref{eq:W} of the construction, with
$(q_{\mathfrak C},N_{\mathfrak C})$ in place of $(q,N_Q)$ for the vertex coins of (iii), and apply
Proposition~\ref{prop:curve} at $s=s_\nu\in(0,\frac12]$ (with coins, by
Proposition~\ref{prop:coins}(a),(c)). Part (a) gives $\theta^\dimi(p,s_\nu)=0$ for every
$p<p_c+W(s_\nu)$; part (b) gives $\theta_L(p,s_\nu)\le P_{p-W(s_\nu)}(0\leftrightarrow S_L)\le
e^{-\psi(p-W(s_\nu))L}$ for $p\in[p_c,p_c+W(s_\nu))$ and $L\ge5$, and part (c) gives
$\theta_L(p,s_\nu)\le e^{-\psi(p)L}$ for $p<p_c$. These are the two facts of
Remark~\ref{rem:interface} at $s=s_\nu$, and the proof of Theorem~\ref{thm:general} goes through
unchanged for $p<p_c+W(s_\nu)$. Finally, $C_0$ in \eqref{eq:W} is increasing, so $W$ is concave
with $W(0)=0$, and hence $W(s)\ge2sW(\frac12)$ for $s\in[0,\frac12]$. Since $2W(\frac12)\ge g_d$
for both constructions, $W(s_\nu)\ge g_ds_\nu$, so Theorem~\ref{thm:general} holds in particular
for $p<p_c+g_ds_\nu$ with these values of $g_d$. \qed

\section{An exact local-ratio method in two dimensions}\label{sec:lrm}

This section proves Theorem~\ref{thm:lrm}, that is, Proposition~\ref{prop:strict}(a)--(c) in $d=2$
with $g_2=2g^*$, up to a shift of the radius in (b); by the proof of Theorem~\ref{thm:main}(1) and
Remark~\ref{rem:interface}, this gives Theorem~\ref{thm:windows}(i)
(Section~\ref{sec:proof-windows-d2}).

In $d=2$ the surgery can be removed altogether. Only plaquettes on a sublattice of spacing $3$ may
be deleted (Section~\ref{sec:sparse}); this sparse model dominates the diminished model
(Lemma~\ref{lem:domination}) and has its own Russo formula (Section~\ref{sec:sparse-russo}). Each of
its candidate plaquettes, with its twelve adjacent edges, lies in its own $4\times4$ cell, so
conditioning on the configuration outside a box reduces the pivotal probabilities of the edges
and of the candidate inside it to exact finite counts. These counts are indexed by the
connectivity that the outside induces on the boundary of the box, and by planarity this is a
non-crossing partition (Section~\ref{sec:local-ratio}), which makes an exhaustive computation
feasible. The curve is split into two paths (Section~\ref{sec:two-path}). Along the first, at
$s=0$, the parameters of the grid edges are traded against those of the edges next to candidates;
along the second, the deletion parameter grows while only the latter are raised. The required
inequalities between local pivotal probabilities are the finite statements (C1), (C2) and (C3)
(Sections~\ref{sec:path2}--\ref{sec:special}). They are the only steps checked by computer, exactly
and for every boundary condition, with no surgery, no cost per changed variable and no
multiplicity factor; Appendix~\ref{app:certificates} describes the computation.

Reducing a comparison to a finite problem by conditioning out all but local information is also
used for rigorous threshold bounds by Menshikov and Pelikh \cite[\S3]{MP1989} and by van den Berg
and Ermakov \cite[\S4]{vdBE1996}, who modify their method. Comparing the pivotal probabilities of
several classes of variables, and trading the class parameters against each other, goes back to
Menshikov's approach to strict inequalities \cite[(5)--(7) and Thm.~1]{Menshikov1987}. We are not
aware of an earlier use of exhaustively certified local pivotal ratios in a strict-inequality
argument.

\subsection{The sparse model}\label{sec:sparse}

\begin{definition}[The spacing-$3$ pattern]\label{def:pattern}
Residues are taken modulo $3$. The \emph{grid vertices} are the vertices of
$\Gamma=\{v\in\Z^2:v_1\equiv0\text{ or }v_2\equiv0\}$, the \emph{intersections} those of
$\mathcal I=3\Z^2\subset\Gamma$, the \emph{mid-grid vertices} those of $\Gamma\setminus\mathcal I$,
and the \emph{candidate corners} those of $\Z^2\setminus\Gamma$. For $k\in\Z^2$ let
$V_k=(1,1)+3k+\{0,1\}^2$; the \emph{candidate} $P_k$ is the plaquette with $V(P_k)=V_k$, the
\emph{cell} $C_k=3k+\{0,1,2,3\}^2$ carries the $24$ edges $E(C_k)$ with both endpoints in $C_k$,
and the \emph{star} is $\mathrm{St}_k=N(P_k)$. An edge is a \emph{P-edge} if both its endpoints are
candidate corners, a \emph{stub} (class T) if exactly one is, and a \emph{grid edge} otherwise; a
grid edge is of class Gc if it has an endpoint in $\mathcal I$ and of class Gm otherwise. We write
$\mathrm{cls}(f)\in\{\mathrm{Gc},\mathrm{Gm},\mathrm P,\mathrm T\}$ for the class of $f$. The
connection event starts at the mid-grid vertex $o=(1,0)$; see Figure~\ref{fig:pattern}.
\end{definition}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.62,
  gc/.style={line width=1.5pt,black},
  gm/.style={line width=1.5pt,black!35},
  pe/.style={line width=1.5pt,blue!70!black},
  st/.style={line width=1.1pt,orange!85!black},
  bx/.style={red!70!black,dashed,line width=1.2pt}]
\fill[red!10] (3,2) rectangle (6,4);
\fill[red!10] (5,5) rectangle (7,7);
\foreach \a in {0,3,6} \foreach \b in {0,3,6} {
  \fill[blue!10] (\a+1,\b+1) rectangle (\a+2,\b+2);
  \draw[st] (\a+1,\b+1) -- (\a,\b+1) (\a+1,\b+1) -- (\a+1,\b)
            (\a+2,\b+1) -- (\a+3,\b+1) (\a+2,\b+1) -- (\a+2,\b)
            (\a+1,\b+2) -- (\a,\b+2) (\a+1,\b+2) -- (\a+1,\b+3)
            (\a+2,\b+2) -- (\a+3,\b+2) (\a+2,\b+2) -- (\a+2,\b+3);
  \draw[pe] (\a+1,\b+1) rectangle (\a+2,\b+2);
}
\foreach \c in {0,3,6,9} \foreach \s in {0,3,6} {
  \draw[gc] (\c,\s) -- (\c,\s+1) (\c,\s+2) -- (\c,\s+3);
  \draw[gm] (\c,\s+1) -- (\c,\s+2);
  \draw[gc] (\s,\c) -- (\s+1,\c) (\s+2,\c) -- (\s+3,\c);
  \draw[gm] (\s+1,\c) -- (\s+2,\c);
}
\foreach \x in {0,...,9} \foreach \y in {0,...,9} \fill (\x,\y) circle (1.5pt);
\foreach \x in {0,3,6,9} \foreach \y in {0,3,6,9} \fill (\x-0.14,\y-0.14) rectangle (\x+0.14,\y+0.14);
\draw[line width=0.8pt] (1,0) circle (6pt);
\node[below=3pt] at (1,0) {\small$o$};
\draw[black!70,line width=0.6pt] (-0.25,-0.25) rectangle (3.25,3.25);
\node[left] at (-0.25,1.5) {\small$C_0$};
\draw[bx] (3,2) rectangle (6,4);
\node[red!70!black,right] at (6.05,2.5) {\small$R_\sigma$};
\draw[bx] (5,5) rectangle (7,7);
\node[red!70!black,right] at (7.05,5.5) {\small$R_z$};
\end{tikzpicture}
\caption{The spacing-$3$ pattern of Definition~\ref{def:pattern} on $\{0,\dots,9\}^2$. Squares mark
intersections. The candidates $P_k$ are shaded, with their P-edges in blue and their stubs in
orange; black grid edges are of class Gc, grey ones of class Gm. The cell $C_0$ is outlined: every
star lies in its own cell, and the perimeter of a cell consists of grid edges only
(Lemma~\ref{lem:pattern}). Dashed and lightly shaded: a side box $R_\sigma$ around the grid segment
$[3,6]\times\{3\}$ and an intersection box $R_z$ around $z=(6,6)$, the two families of boxes
used on Path~1 (Section~\ref{sec:path1}). The connection event starts at the mid-grid vertex $o$.}
\label{fig:pattern}
\end{figure}

\begin{lemma}[Structure of the pattern]\label{lem:pattern}
\begin{enumerate}
\item[\textup{(a)}] The candidate corners form the disjoint union of the sets $V_k$, and two
adjacent candidate corners lie in the same $V_k$.
\item[\textup{(b)}] $\mathrm{St}_k$ consists of the four edges of $P_k$, which are P-edges, and of
eight stubs, and $\mathrm{St}_k\subseteq E(C_k)$. Every P-edge is an edge of exactly one
candidate, every stub lies in exactly one star, and distinct stars are disjoint.
\item[\textup{(c)}] $E(C_k)\setminus\mathrm{St}_k$ consists of the $12$ edges on the perimeter of
the square $3k+[0,3]^2$, of which $8$ are of class \textup{Gc} and $4$ of class \textup{Gm}. In particular
$E(C_k)\cap\mathrm{St}_{k'}=\emptyset$ for $k'\ne k$.
\item[\textup{(d)}] The endpoints of a grid edge lie on a common \emph{grid line}
$\{v_1=3i\}$ or $\{v_2=3j\}$.
\item[\textup{(e)}] Let $\mathsf G$ be the group generated by the translations by $3\Z^2$, the
reflection $(x,y)\mapsto(-x,y)$ and the transposition $(x,y)\mapsto(y,x)$. Every element of
$\mathsf G$ preserves the four classes and permutes the sets $V_k$, the candidates, the cells and
the stars, and $\mathsf G$ acts transitively on the mid-grid vertices.
\item[\textup{(f)}] Every neighbour of an intersection is a mid-grid vertex, and so is every
neighbour of $V_k$ outside $V_k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A candidate corner has both coordinates in $\{1,2\}$ modulo $3$. Adjacent candidate corners
differ by $\pm1$ in one coordinate and agree in the other, so their blocks $\{1,2\}+3k_i$
coincide.
(b) For $c=3k+(1,1)$, the neighbours $3k+(2,1)$ and $3k+(1,2)$ lie in $V_k$, and $3k+(0,1)$ and
$3k+(1,0)$ lie in $\Gamma$; the other corners of $P_k$ are images of $c$ under the symmetries of
the square $3k+[0,3]^2$. So each corner carries two P-edges and two stubs, all inside $C_k$. By
(a) a P-edge lies in a single $V_k$, and a stub has exactly one endpoint that is a candidate
corner, which determines $k$.
(c) The $24-12$ edges of $E(C_k)$ outside $\mathrm{St}_k$ have no endpoint in $V_k$, so they join
two vertices of the perimeter of the square, and two adjacent perimeter vertices span a perimeter
edge. On each side of the square the two end edges touch a corner of the square, which lies in
$\mathcal I$, and the middle edge does not.
(d) If $v$ and $w=v+e_1$ are grid vertices and $v_2\not\equiv0$, then $v_1\equiv0$, so
$w_1\not\equiv0$, and $w\in\Gamma$ forces $w_2=v_2\equiv0$, a contradiction. So
$v_2=w_2\equiv0$, and similarly for edges in direction $e_2$.
(e) The class of an edge depends only on which coordinates of its endpoints are $\equiv0$, and
this is invariant under $\mathsf G$. The group contains $(x,y)\mapsto(x,-y)$, the conjugate of the
reflection by the transposition; it maps $(1,0)$ to $(-1,0)\equiv(2,0)$, and
$(1,0)\mapsto(0,1)\mapsto(0,-1)\equiv(0,2)$. With the translations by $3\Z^2$ this reaches every
mid-grid vertex.
(f) This is immediate from the residues.
\end{proof}

\begin{definition}[Sparse diminishment]\label{def:sparse}
For $\omega\in\{0,1\}^{\mathcal E_2}$ and $\alpha\in\{0,1\}^{\Z^2}$, one bit per candidate, put
\[
\eta^{\rm sp}(\omega,\alpha)_f=\begin{cases}
\omega_f\big(1-\alpha_k\1\{P_k\in\Dia(\omega)\}\big)&\text{if }f\in E(P_k),\\
\omega_f&\text{if }f\text{ is not a P-edge},
\end{cases}
\]
and $\PP^{\rm sp}_{p,s}=\mathrm{Bern}(p)^{\otimes\mathcal E_2}\otimes\mathrm{Bern}(s)^{\otimes\Z^2}$.
By Lemmas~\ref{lem:locality-diamond} and~\ref{lem:pattern}(b), the event $\{P_k\in\Dia(\omega)\}$
depends only on $\omega|_{\mathrm{St}_k}$.
\end{definition}

\begin{lemma}[Domination]\label{lem:domination}
Let $(\omega,\alpha)\in\Omega$ and put $\alpha^{\rm sp}_k=\alpha_{P_k}$. Then
$\eta(\omega,\alpha)\le\eta^{\rm sp}(\omega,\alpha^{\rm sp})$ edgewise. Under $\PP_{p,s}$ the pair
$(\omega,\alpha^{\rm sp})$ has law $\PP^{\rm sp}_{p,s}$; hence
$\PP_{p,s}(\eta\in\mathcal A)\le\PP^{\rm sp}_{p,s}(\eta^{\rm sp}\in\mathcal A)$ for every event
$\mathcal A$ that is increasing in the edge configuration. In particular, by
Lemma~\textup{\ref{lem:law}}, for every vertex $v$,
\[
\Pp\big(v\text{ lies in an infinite component of }\hat\omega(J)\big)
\le\PP^{\rm sp}_{p,1/2}(v\leftrightarrow\infty\text{ in }\eta^{\rm sp}).
\]
\end{lemma}

\begin{proof}
If $\eta^{\rm sp}(\omega,\alpha^{\rm sp})_f=0$, then either $\omega_f=0$, or $f\in E(P_k)$ with
$\alpha_{P_k}=1$ and $P_k\in\Dia(\omega)$; in both cases a factor in \eqref{eq:eta} vanishes, so
$\eta(\omega,\alpha)_f=0$. The map $k\mapsto P_k$ is injective, so the bits $\alpha_{P_k}$ are iid
Bernoulli$(s)$ and independent of $\omega$.
\end{proof}

\subsection{Finite dependence and a Russo formula}\label{sec:sparse-russo}

Fix $L\in3\mathbb N$ with $L\ge9$, and let
$\Cross^{\rm sp}_L=\{o\leftrightarrow S_L\text{ in }\eta^{\rm sp}(\omega,\alpha)\}$. An edge is
\emph{$L$-relevant} if both its endpoints lie in $B_L$ and not both lie in $S_L$. For
$\mathbf q=(q_{\rm Gc},q_{\rm Gm},q_{\rm P},q_{\rm T})\in[0,1]^4$ and $s\in[0,1]$ let
$\PP_{\mathbf q,s}=\bigotimes_f\mathrm{Bern}(q_{\mathrm{cls}(f)})\otimes\mathrm{Bern}(s)^{\otimes\Z^2}$
and $\theta^{\rm sp}_L(\mathbf q,s)=\PP_{\mathbf q,s}(\Cross^{\rm sp}_L)$; with
$\mathbf 1=(1,1,1,1)$ one has $\theta^{\rm sp}_L(p\mathbf1,s)=\PP^{\rm sp}_{p,s}(\Cross^{\rm sp}_L)$.
Pivotality is defined as in Section~\ref{sec:russo}, with $\Cross^{\rm sp}_L$ in place of
$\Cross_L$; a candidate $k$ is \emph{s-pivotal} if $(\omega,\alpha^{k,0})\in\Cross^{\rm sp}_L$
and $(\omega,\alpha^{k,1})\notin\Cross^{\rm sp}_L$.

\begin{lemma}[Finite dependence]\label{lem:sparse-finite}
\begin{enumerate}
\item[\textup{(a)}] If $V_k\cap B_L\ne\emptyset$, then $C_k\subseteq B_L$, and every edge of
$\mathrm{St}_k$ is $L$-relevant.
\item[\textup{(b)}] $\Cross^{\rm sp}_L$ depends only on $\omega_f$ for $L$-relevant $f$ and on
$\alpha_k$ for $C_k\subseteq B_L$.
\item[\textup{(c)}] Edges that are not $L$-relevant are never pivotal, and candidates with
$C_k\not\subseteq B_L$ are never s-pivotal.
\item[\textup{(d)}] $\theta^{\rm sp}_L$ is a polynomial in $(\mathbf q,s)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $3$ divides $L$, each interval $[3k_i,3k_i+3]$ is contained in $[-L,L]$, or satisfies
$3k_i\ge L$ or $3k_i+3\le-L$; in the latter cases the coordinates $3k_i+1$ and $3k_i+2$ of $V_k$
have absolute value larger than $L$. So $V_k\cap B_L\ne\emptyset$ forces $C_k\subseteq B_L$, and
then a star edge has one endpoint in $V_k\subseteq(-L,L)^2$ and the other in $C_k\subseteq B_L$.
(b) A path from $o$ to $S_L$, stopped at its first vertex in $S_L$, uses only $L$-relevant edges,
since $|o|=1<L$. For such an edge $f$, $\eta^{\rm sp}_f$ depends on $\omega_f$ and, if
$f\in E(P_k)$, on $\alpha_k$ and $\omega|_{\mathrm{St}_k}$, where $V_k\cap B_L\ne\emptyset$; apply
(a). Parts (c) and (d) follow from (b).
\end{proof}

\begin{lemma}[Russo formula]\label{lem:sparse-russo}
Let $t\mapsto(\mathbf q(t),s(t))$ be affine on an interval. Then
$\phi(t)=\theta^{\rm sp}_L(\mathbf q(t),s(t))$ is a polynomial and, with all probabilities under
$\PP_{\mathbf q(t),s(t)}$,
\[
\phi'(t)=\sum_fq'_{\mathrm{cls}(f)}(t)\big[\PP(f\ (+)\textup{-piv.})-\PP(f\ (-)\textup{-piv.})\big]
-s'(t)\sum_k\PP(k\ \textup{s-piv.}).
\]
If $s\equiv0$, then $\eta^{\rm sp}=\omega$ almost surely, and no edge is $(-)$-pivotal.
\end{lemma}

\begin{proof}
As in Lemma~\ref{lem:russo}: by Lemma~\ref{lem:sparse-finite}, $\theta^{\rm sp}_L$ is multi-affine
in individual parameters $q_f$ of the relevant edges and $s_k$ of the relevant candidates, and
$\partial_{q_f}\PP(\Cross^{\rm sp}_L)$ is the $(+)$-pivotal minus the $(-)$-pivotal probability of
$f$; the chain rule with $q_f=q_{\mathrm{cls}(f)}(t)$ gives the edge terms. The map $\eta^{\rm sp}$
is decreasing in $\alpha$ and $\Cross^{\rm sp}_L$ is increasing, so no candidate is ever
$(+)$-pivotal. For $s\equiv0$, $\alpha\equiv0$ almost surely, $\eta^{\rm sp}(\omega,0)=\omega$, and
$\Cross^{\rm sp}_L$ is increasing in $\omega$.
\end{proof}

\subsection{The exact local-ratio lemma}\label{sec:local-ratio}

A \emph{box} is a lattice rectangle $R=[x_0,x_1]\times[y_0,y_1]$ with integers $x_0<x_1$ and
$y_0<y_1$. Let $V_R=R\cap\Z^2$, let $E_R$ be the set of \emph{inside edges}, those with both
endpoints in $V_R$, let $\partial R$ be the set of lattice points on the topological boundary of
$R$, in counterclockwise cyclic order, and let $\operatorname{int}R=V_R\setminus\partial R$.
Every edge at a vertex of $\operatorname{int}R$ is an inside edge. The box is \emph{admissible} if
$R\subseteq[-L,L]^2$ and $o\notin\operatorname{int}R$; then $V_R\subseteq B_L$ and
$\operatorname{int}R\cap S_L=\emptyset$. It is \emph{star-compatible} if every star is contained in
$E_R$ or disjoint from it, and then we put $\mathsf K_R=\{k:\mathrm{St}_k\subseteq E_R\}$.

For $\xi=(\omega,\alpha)$ let $E_{\rm out}(\xi)$ be the set of $L$-relevant edges $f\notin E_R$ with
$\eta^{\rm sp}(\xi)_f=1$, and let $H(\xi)$ be the graph on $B_L\cup\{*\}$ whose edges are those of
$E_{\rm out}(\xi)$ and one edge $\{v,*\}$ for each $v\in S_L$; thus $S_L$ is wired to a sink $*$.
Let $\pi$ be the partition of $\partial R$ into the connectivity classes of $H(\xi)$, let $X$ be
the set of $u\in\partial R$ connected to $o$ in $H(\xi)$, which is empty or a block of $\pi$ and
contains $o$ if $o\in\partial R$, and let $Y$ be the set of $u\in\partial R$ connected to $*$,
which is empty or a block. The \emph{boundary condition} is $\mathbf b(\xi)=(\pi,X,Y)$; it is
\emph{active} if $X\ne\emptyset\ne Y$ and $o$ is not connected to $*$ in $H(\xi)$, and then $X$ and
$Y$ are distinct blocks. For $A\subseteq E_R$ let $\pi[A]$ be the partition of $\partial R$
induced by connectivity in $(V_R,A)$, and write $X\sim Y$ in $\pi\vee\pi[A]$ if $X$ and $Y$ lie in
one block of the join, the finest common coarsening. Put
$\eta_R(\xi)=\{f\in E_R:\eta^{\rm sp}(\xi)_f=1\}$.

\emph{Origin variant.} If $R\subseteq[-L,L]^2$ and $o\in\operatorname{int}R$, the positions are
$\partial R\cup\{o\}$, the outside partition is $\pi\cup\{\{o\}\}$ (the vertex $o$ is isolated in
$H$), $X=\{o\}$, the boundary condition is active iff $Y\ne\emptyset$, and $\pi[A]$ is a
partition of $\partial R\cup\{o\}$.

\begin{lemma}[The outside partition is non-crossing]\label{lem:noncrossing}
Let $R\subseteq[-L,L]^2$ be a box. If $u_1,u_2,u_3,u_4\in\partial R$ are distinct and in this
cyclic order, and $u_1\leftrightarrow u_3$ and $u_2\leftrightarrow u_4$ in $H(\xi)$, then all four
lie in one component of $H(\xi)$. Hence $\pi$ is a non-crossing partition of the cycle
$\partial R$.
\end{lemma}

\begin{proof}
Embed $H=H(\xi)$ in the sphere $\mathbb S^2=\R^2\cup\{\infty\}$: lattice edges as unit segments,
$*$ as $\infty$, and each edge $\{v,*\}$ as the ray from $v$ in the outward normal direction of
$[-L,L]^2$ at $v$, or in the outward diagonal direction at a corner. The rays meet $[-L,L]^2$ only
at their initial points and meet each other only at $\infty$, and lattice segments meet only at
common endpoints; so vertex-disjoint paths of $H$ are disjoint as point sets. No edge of $H$ meets
the open rectangle $\operatorname{int}(R)$: a horizontal unit segment at height $y$ that meets it
has $y_0<y<y_1$ and both endpoints in $[x_0,x_1]$, so it is an inside edge; vertical segments are
similar, and the rays stay outside $(-L,L)^2$. In particular the vertices of
$\operatorname{int}R$ are isolated in $H$.

Suppose that $\gamma$, from $u_1$ to $u_3$, and $\gamma'$, from $u_2$ to $u_4$, are
vertex-disjoint paths of $H$. Let $\delta$ be the polygonal arc from $u_1$ through the centre of
$R$ to $u_3$. By convexity $\delta\setminus\{u_1,u_3\}\subseteq\operatorname{int}(R)$, so
$J=\gamma\cup\delta$ is a Jordan curve. The two open arcs of $\partial R\setminus\{u_1,u_3\}$
contain $u_2$ and $u_4$ respectively, and $\operatorname{int}(R)\setminus\delta$ has two
components $W_+$ and $W_-$ whose closures contain these two arcs. The sets $W_\pm$ are connected
and disjoint from $J$. A small disc around an interior point of $\delta$ meets $J$ in a segment,
and its two halves lie in $W_+$ and in $W_-$; since every point of $J$ lies on the boundary of
both components of $\mathbb S^2\setminus J$, by the Jordan curve theorem, $W_+$ and $W_-$ lie in
different components. Since $u_2\notin J$ and $u_2\in\overline{W_+}$, a small disc around $u_2$
avoids $J$ and meets $W_+$, so $u_2$ lies in the component of $W_+$; likewise $u_4$ lies in that of
$W_-$. But $\gamma'$ joins $u_2$ to $u_4$ and avoids $J$, because $\gamma'\cap\gamma=\emptyset$ and
$\gamma'\cap\operatorname{int}(R)=\emptyset$. This contradiction shows that any two such paths
share a vertex.
\end{proof}

A cell has $12$ boundary vertices, so its outside partition is one of the $208{,}012$ non-crossing
partitions of a $12$-cycle, instead of one of the $4{,}213{,}597$ partitions of a $12$-element set.
Non-crossing partitions also arise in substitution-method calculations of bounds on percolation
thresholds, where efficient algorithms for them substantially reduce the computational effort
\cite{MayWierman2007}.

\begin{lemma}[Reduction to the boundary condition]\label{lem:reduction}
Let $R$ be admissible. For every $\xi$, $\xi\in\Cross^{\rm sp}_L$ if and only if either $o$ is
connected to $*$ in $H(\xi)$, or $\mathbf b(\xi)$ is active and $X\sim Y$ in
$\pi\vee\pi[\eta_R(\xi)]$. The same holds in the origin variant.
\end{lemma}

\begin{proof}
($\Leftarrow$) A path in $H$ from $o$ to $*$ ends with an edge $\{v,*\}$ with $v\in S_L$, and before
it runs in $E_{\rm out}$ from $o$ to $v$. Otherwise take a shortest chain of blocks of $\pi$,
$X=D_0,D_1,\dots,D_m=Y$, in which some vertex of $D_j$ and some vertex of $D_{j+1}$ are joined by
a path in $\eta_R(\xi)$. For $j<m$ we have $D_j\ne Y$, so paths of $H$ between vertices of $D_j$
avoid $*$ and run in $E_{\rm out}$; the vertex $o$ reaches $X$ by a path in $E_{\rm out}$, which
avoids $*$ because $o$ is not connected to $*$; and $Y$ reaches $S_L$ by a path in $E_{\rm out}$.
The concatenation is a walk in $\eta^{\rm sp}(\xi)$ from $o$ to $S_L$.

($\Rightarrow$) Suppose that $o$ is not connected to $*$ in $H$, and let $\gamma$ be a path in
$\eta^{\rm sp}(\xi)$ from $o$ to $S_L$, stopped at its first vertex in $S_L$. Its edges are
$L$-relevant, hence lie in $E_{\rm out}\cup\eta_R(\xi)$, and it uses inside edges, since otherwise
$o$ would be connected to $*$. Let $\gamma_1,\dots,\gamma_r$ be its maximal segments of inside
edges, $\gamma_i$ from $a_i$ to $b_i$. Each $a_i$ is either $o$, and then
$o\in V_R\setminus\operatorname{int}R=\partial R$, or it is entered by an edge of $E_{\rm out}$;
each $b_i$ is either left by an edge of $E_{\rm out}$ or is the last vertex of $\gamma$, in
$S_L\cap V_R\subseteq\partial R$. A vertex incident to an inside edge and to an edge that is not
inside lies in $\partial R$. Hence all $a_i,b_i$ lie in $\partial R$, $a_1\in X$, $b_r\in Y$,
$a_i\sim b_i$ in $\pi[\eta_R(\xi)]$ and $b_i\sim a_{i+1}$ in $\pi$; so $X\sim Y$ in
$\pi\vee\pi[\eta_R(\xi)]$, with $X\ne\emptyset\ne Y$ and $X\ne Y$. In the origin variant $a_1=o$
may lie in $\operatorname{int}R$, and $o$ is isolated in $H$; the argument is otherwise the same.
\end{proof}

Inside edges with both endpoints in $S_L$ are not $L$-relevant; counting them in $\eta_R(\xi)$ is
harmless, because both endpoints then lie in $Y$.

\begin{lemma}[Locality]\label{lem:sparse-locality}
Let $R$ be admissible and star-compatible. Then $E_{\rm out}(\xi)$, and hence $H(\xi)$ and
$\mathbf b(\xi)$, is a function of $(\omega|_{\mathcal E_2\setminus E_R},\alpha|_{\Z^2\setminus\mathsf K_R})$,
and $\eta_R(\xi)$ is a function of $(\omega|_{E_R},\alpha|_{\mathsf K_R})$.
\end{lemma}

\begin{proof}
An edge that is not a P-edge has $\eta^{\rm sp}_f=\omega_f$. If a P-edge $f\notin E_R$ lies in
$E(P_k)$, then $\mathrm{St}_k\not\subseteq E_R$, so $\mathrm{St}_k\cap E_R=\emptyset$ and
$k\notin\mathsf K_R$, and $\eta^{\rm sp}_f$ depends on $\omega_f$, $\alpha_k$ and
$\omega|_{\mathrm{St}_k}$. If $f\in E_R\cap E(P_k)$, then $\mathrm{St}_k\cap E_R\ne\emptyset$, so
$k\in\mathsf K_R$ and $\mathrm{St}_k\subseteq E_R$.
\end{proof}

For a box with $\mathsf K_R\subseteq\{k_0\}$, $z\in\{0,1\}^{E_R}$ and $a\in\{0,1\}$ put
$\eta_R(z,a)=z\setminus E(P_{k_0})$ if $a=1$ and $P_{k_0}\in\Dia(z)$, and $\eta_R(z,a)=z$
otherwise, identifying $z$ with its set of open edges; the condition $P_{k_0}\in\Dia(z)$ makes
sense because $\mathrm{St}_{k_0}\subseteq E_R$. For an active $\mathbf b$, $f\in E_R$ and
$a\in\{0,1\}$ define the integers
\begin{align*}
n_f(\mathbf b,a)&=\#\big\{z\in\{0,1\}^{E_R\setminus\{f\}}:\ X\sim Y\text{ in }\pi\vee\pi[\eta_R(z^{f,1},a)],\ X\not\sim Y\text{ in }\pi\vee\pi[\eta_R(z^{f,0},a)]\big\},\\
n_{\rm s}(\mathbf b)&=\#\big\{z\in\{0,1\}^{E_R}:\ X\sim Y\text{ in }\pi\vee\pi[\eta_R(z,0)],\ X\not\sim Y\text{ in }\pi\vee\pi[\eta_R(z,1)]\big\},
\end{align*}
where $z^{f,b}$ extends $z$ by the value $b$ at $f$. If $\mathsf K_R=\emptyset$, then
$\eta_R(z,a)=z$, and $n_{\rm s}$ is not used.

\begin{proposition}[Exact local ratio]\label{prop:local-ratio}
Let $R$ be admissible, or the origin variant, and star-compatible with $\mathsf K_R\subseteq\{k_0\}$.
Let $E=|E_R|$, $\mathcal B_R=\sigma(\omega|_{\mathcal E_2\setminus E_R},\alpha|_{\Z^2\setminus\mathsf K_R})$
and $\epsilon_0\in[0,\frac12)$, assume that $q_{\mathrm{cls}(f)}\in[\frac12-\epsilon_0,\frac12+\epsilon_0]$
for every $f\in E_R$, and let $r=\PP(\alpha_{k_0}=1)$. Then almost surely, for every $f\in E_R$,
$\PP(f\ (+)\textup{-piv.}\mid\mathcal B_R)=0$ off the event that $\mathbf b$ is active, and on it
\[
(1-2\epsilon_0)^{E-1}\frac{\bar n_f(\mathbf b)}{2^{E-1}}\le\PP(f\ (+)\textup{-piv.}\mid\mathcal B_R)
\le(1+2\epsilon_0)^{E-1}\frac{\bar n_f(\mathbf b)}{2^{E-1}},\qquad
\bar n_f=(1-r)\,n_f(\cdot,0)+r\,n_f(\cdot,1);
\]
and if $\mathsf K_R=\{k_0\}$, then
$\PP(k_0\ \textup{s-piv.}\mid\mathcal B_R)\ge(1-2\epsilon_0)^En_{\rm s}(\mathbf b)\,2^{-E}\1\{\mathbf b\text{ active}\}$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:sparse-locality}, $\mathbf b$ is $\mathcal B_R$-measurable, and
$(\omega|_{E_R},\alpha_{k_0})$ is independent of $\mathcal B_R$. Changing $\omega_f$ for $f\in E_R$,
or $\alpha_{k_0}$, does not change $\mathbf b$. So, by Lemma~\ref{lem:reduction} applied to
$\xi^{f,1}$ and $\xi^{f,0}$ (respectively to $(\omega,\alpha^{k_0,0})$ and
$(\omega,\alpha^{k_0,1})$), the pivotal events are: $\mathbf b$ is active, and the join conditions
in the definitions of $n_f$ (respectively $n_{\rm s}$) hold for $z=\omega|_{E_R}$ and
$a=\alpha_{k_0}$. Indeed, if $o$ is connected to $*$ in $H$, then $\Cross^{\rm sp}_L$ holds in both
configurations, and if $\mathbf b$ is inactive and $o$ is not connected to $*$, it fails in both.
Each configuration of the $E-1$ (respectively $E$) edge coordinates has probability in
$[(\frac12-\epsilon_0)^{E-1},(\frac12+\epsilon_0)^{E-1}]$ (respectively at least
$(\frac12-\epsilon_0)^E$).
\end{proof}

Up to the factors $(1\pm2\epsilon_0)^{E-1}$, the conditional pivotal probability of an inside
edge is therefore $2^{-(E-1)}\bar n_f(\mathbf b)$, where $\bar n_f$ is the convex combination,
with weights $1-r$ and $r$, of two exact integer counts.

\begin{remark}[The Bernoulli case]\label{rem:bernoulli}
Under $\PP_{\mathbf q,0}$ one has $\alpha\equiv0$ almost surely and $\eta^{\rm sp}=\omega$. On
$\{\alpha\equiv0\}$, Lemma~\ref{lem:sparse-locality} then holds for every admissible box, and for
the origin variant, with $\mathsf K_R:=\emptyset$ and without star-compatibility, and
Proposition~\ref{prop:local-ratio} holds with $\eta_R(z,a)=z$. This is the form used on Path~1,
whose boxes cut through stars.
\end{remark}

\subsection{The two-path curve}\label{sec:two-path}

\begin{theorem}[Strict inequality in $d=2$ with exact local ratios]\label{thm:lrm}
Let $d=2$, $s\in(0,\frac12]$ and $g_2=2g^*$.
\begin{enumerate}
\item[\textup{(a)}] $\theta^\dimi(p,s)=0$ for every $p<\frac12+g_2s$.
\item[\textup{(b)}] If $p\in[\frac12,\frac12+g_2s]$, then for every $L\in3\mathbb N$ with $L\ge9$,
\[
\PP_{p,s}(o\leftrightarrow S_L\text{ in }\eta)\le\theta^{\rm sp}_L(p\mathbf1,s)
\le P_{p-g_2s}(o\leftrightarrow S_L),
\]
and $\theta_L(p,s)\le P_{p-g_2s}(0\leftrightarrow S_{L-4})$ for every $L\ge10$. If moreover
$p<\frac12+g_2s$, these two bounds are at most $e^{-\psi(p-g_2s)(L-1)}$ and
$e^{-\psi(p-g_2s)(L-4)}$, respectively.
\item[\textup{(c)}] If $p<\frac12$, then $\theta_L(p,s)\le P_p(0\leftrightarrow S_L)\le e^{-\psi(p)L}$
for every $L\ge1$.
\end{enumerate}
Here $\psi$ is the rate of Proposition~\textup{\ref{prop:strict}}, and $p_c(2)=\frac12$
\cite{Kesten1980}. The proof relies on the finite statements \textup{(C1)}, \textup{(C2)} and
\textup{(C3)} of Sections~\textup{\ref{sec:path1}}, \textup{\ref{sec:path2}}
and~\textup{\ref{sec:special}}, which were verified by computer in exact arithmetic; the
computation is described in Appendix~\textup{\ref{sec:lrm-computation}}.
\end{theorem}

Theorem~\ref{thm:lrm} is the counterpart of Proposition~\ref{prop:strict} in $d=2$, with a window
wider by a factor of about $10^{295.8}$. Its first bound is at the mid-grid vertex $o$, since the
sparse model is invariant only under the group $\mathsf G$; the bound at $0$ has the shifted
radius $L-4$.

The curve has two paths for the following reason. In $69{,}292$ of the $3{,}879{,}876$ boundary
conditions of the cell $C_0$ some grid edge is pivotal while $n_{\rm s}=0$, for instance when $Y$ is
a corner of the cell whose two neighbours in the cell lie in $X$, whereas no star edge is ever
pivotal with $n_{\rm s}=0$. So no single-cell local ratio can trade grid edges against deletions,
and grid edges are not raised on Path~2 below; Path~1, at $s=0$, trades them against star edges
instead.

Put $\epsilon_0=1/25000$, let $g^*$ be as in \eqref{eq:gstar}, and let
\[
a_{\rm P}=\frac{1044434688759}{52158068414761700},\qquad a_{\rm T}=\tfrac95a_{\rm P},\qquad
\mathbf c=(c_{\rm Gc},c_{\rm Gm},c_{\rm P},c_{\rm T})=(g^*,\,g^*,\,g^*-a_{\rm P},\,g^*-a_{\rm T}).
\]
The class vector $\mathbf c$ is split as $\mathbf c=\mathbf c^{\rm side}+\mathbf c^{\rm int}$, with
$c^{\rm side}_{\rm Gm}=g^*$, $c^{\rm int}_{\rm Gm}=c^{\rm int}_{\rm P}=0$, $c^{\rm side}_{\rm P}=g^*-a_{\rm P}$,
and the explicit rationals $c^{\rm side}_{\rm Gc}$, $c^{\rm side}_{\rm T}$, $c^{\rm int}_{\rm Gc}$ and
$c^{\rm int}_{\rm T}$ listed in Appendix~\ref{app:values}.
Numerically $a_{\rm P}\approx2.0024\cdot10^{-5}$, $a_{\rm T}\approx3.6044\cdot10^{-5}$,
$c^{\rm side}_{\rm Gc}\approx-9.2417\cdot10^{-7}$, $c^{\rm side}_{\rm P}\approx-8.3317\cdot10^{-6}$,
$c^{\rm side}_{\rm T}\approx-7.9945\cdot10^{-6}$, $c^{\rm int}_{\rm Gc}\approx1.2617\cdot10^{-5}$ and
$c^{\rm int}_{\rm T}\approx-1.6357\cdot10^{-5}$. One checks in exact arithmetic that
$\mathbf c^{\rm side}+\mathbf c^{\rm int}=\mathbf c$, that $\epsilon_0\ge\max(g^*,a_{\rm P},a_{\rm T})$,
and that $c^{\rm side}_{\rm P},c^{\rm side}_{\rm T},c^{\rm int}_{\rm T}<0<c^{\rm int}_{\rm Gc}$.

\begin{proof}[Proof of \textup{(b)}, given Lemmas~\textup{\ref{lem:path2}} and~\textup{\ref{lem:path1}} below]
Let $\lambda=2s\in(0,1]$ and $\delta=\frac12+\lambda g^*-p\in[0,\lambda g^*]$, so that
$p-g_2s=\frac12-\delta$. Consider two affine paths:
\begin{itemize}
\item \emph{Path~1}, at $s\equiv0$: $t\in[0,1]\mapsto\mathbf q(t)=(\frac12-\delta)\mathbf1+t\lambda\mathbf c$;
\item \emph{Path~2}: $u\in[0,s]\mapsto(\tilde{\mathbf q}(u),u)$ with
$\tilde{\mathbf q}(u)=\mathbf q(1)+2u(0,0,a_{\rm P},a_{\rm T})$.
\end{itemize}
Since $2sa_{\rm P}=\lambda a_{\rm P}$ and $2sa_{\rm T}=\lambda a_{\rm T}$,
$\tilde{\mathbf q}(s)=(\frac12-\delta+\lambda g^*)\mathbf1=p\mathbf1$. Every coordinate of
$\mathbf q(t)$ and of $\tilde{\mathbf q}(u)$ lies in
$[\frac12-\lambda a_{\rm T},\frac12-\delta+\lambda g^*]\subseteq[\frac12-\epsilon_0,\frac12+\epsilon_0]$:
on Path~1 the coordinates move monotonically between $\frac12-\delta$ and
$\frac12-\delta+\lambda c_\kappa\ge\frac12-\lambda a_{\rm T}$ in class $\kappa$, because $\lambda g^*\ge\delta$,
and $\frac12-\delta\ge\frac12-\lambda a_{\rm T}$ because $\delta\le\lambda g^*<\lambda a_{\rm T}$;
on Path~2 they move between those of $\mathbf q(1)$ and $p\mathbf1$; and
$\epsilon_0\ge\max(g^*,a_{\rm T})$. By Lemmas~\ref{lem:path2} and~\ref{lem:path1},
\[
\theta^{\rm sp}_L(p\mathbf1,s)=\theta^{\rm sp}_L(\tilde{\mathbf q}(s),s)\le\theta^{\rm sp}_L(\tilde{\mathbf q}(0),0)
=\theta^{\rm sp}_L(\mathbf q(1),0)\le\theta^{\rm sp}_L(\mathbf q(0),0)=P_{\frac12-\delta}(o\leftrightarrow S_L).
\]
The first inequality of (b) is Lemma~\ref{lem:domination}. For the bound at $0$: $\eta$ is
translation covariant, so $\theta_L(p,s)=\PP_{p,s}(o\leftrightarrow S_L(o)\text{ in }\eta)$, and a
path from $o$ to $S_L(o)$ crosses $S_{L'}$ for $L'=3\lfloor(L-1)/3\rfloor\in[L-3,L-1]$, where
$L'\ge9$ for $L\ge10$. The first display with $L'$ gives
$\theta_L(p,s)\le P_{\frac12-\delta}(o\leftrightarrow S_{L'})\le P_{\frac12-\delta}(0\leftrightarrow S_{L-4})$,
since every vertex of $S_{L'}$ is at $\ell^\infty$-distance at least $L'-1\ge L-4$ from $o$, and by
translation invariance. None of this uses $\delta>0$. If $\delta>0$, then $\frac12-\delta<p_c$, and,
since every vertex of $S_L$ is at $\ell^\infty$-distance, hence $\ell^1$-distance, at least $L-1$
from $o$, \cite[Thm.~5.4]{Grimmett1999} and translation invariance give the exponential bounds.
\end{proof}

\begin{proof}[Proof of \textup{(a)} and \textup{(c)}]
Part (c), and part (a) for $p<\frac12$, follow from $\eta\le\omega$ and \cite[Thm.~5.4]{Grimmett1999}.
For $p\in[\frac12,\frac12+g_2s)$, part (b) gives $\theta^\dimi(p,s)=\lim_L\theta_L(p,s)=0$.
\end{proof}

\begin{lemma}[Path 2 is nonincreasing]\label{lem:path2}
Assume \textup{(C2)} of Section~\textup{\ref{sec:path2}}. Then
$\frac{d}{du}\theta^{\rm sp}_L(\tilde{\mathbf q}(u),u)\le0$ on $[0,s]$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:sparse-russo}, since $\tilde{\mathbf q}'=2(0,0,a_{\rm P},a_{\rm T})\ge0$ we may drop
the $(-)$-pivotal terms:
\[
\frac{d}{du}\theta^{\rm sp}_L\le2a_{\rm P}\sum_{f\in\mathrm P}\PP(f\ (+)\textup{-piv.})
+2a_{\rm T}\sum_{f\in\mathrm T}\PP(f\ (+)\textup{-piv.})-\sum_k\PP(k\ \textup{s-piv.})
=\sum_{k:\,C_k\subseteq B_L}\Psi_k,
\]
with $\Psi_k=\sum_{f\in\mathrm{St}_k}2a_{\mathrm{cls}(f)}\PP(f\ (+)\textup{-piv.})-\PP(k\ \textup{s-piv.})$,
by Lemma~\ref{lem:pattern}(b), since every P-edge and every stub lies in exactly one star, and by
Lemma~\ref{lem:sparse-finite}(a),(c), since stars and candidates of cells not inside $B_L$
contribute nothing. For $C_k\subseteq B_L$ the box $R=3k+[0,3]^2$ is admissible, because $o$ is a
grid vertex and $\operatorname{int}R=V_k$, and star-compatible with $\mathsf K_R=\{k\}$ by
Lemma~\ref{lem:pattern}(b),(c); here $E=24$ and $r=u$. With
$N^u_\kappa(\mathbf b)=2\sum_{f\in\mathrm{St}_k,\,\mathrm{cls}(f)=\kappa}\bar n_f(\mathbf b)$,
Proposition~\ref{prop:local-ratio} gives
\[
\Psi_k\le2^{-24}\,\E\Big[\1\{\mathbf b\text{ active}\}\Big(2(1+2\epsilon_0)^{23}\big(a_{\rm P}N^u_{\rm P}(\mathbf b)
+a_{\rm T}N^u_{\rm T}(\mathbf b)\big)-(1-2\epsilon_0)^{24}n_{\rm s}(\mathbf b)\Big)\Big].
\]
All cells are translates of $C_0$ (Lemma~\ref{lem:pattern}(e)), and $\mathbf b$ is active with a
non-crossing $\pi$ (Lemma~\ref{lem:noncrossing}); so (C2) applies to every active $\mathbf b$ at
$u\in\{0,\frac12\}$, and, the bracket being affine in $u$, at every $u\in[0,s]$. Hence
$\Psi_k\le0$.
\end{proof}

\begin{lemma}[Path 1 is nonincreasing]\label{lem:path1}
Assume \textup{(C1)} of Section~\textup{\ref{sec:path1}}. Then
$\frac{d}{dt}\theta^{\rm sp}_L(\mathbf q(t),0)\le0$ on $[0,1]$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:sparse-russo} with $s\equiv0$,
$\frac{d}{dt}\theta^{\rm sp}_L=\lambda\sum_fc_{\mathrm{cls}(f)}h(f)$, where
$h(f)=\PP_{\mathbf q(t),0}(f\text{ pivotal})\ge0$ vanishes for all but finitely many $f$. By the
weighted coverage identity (Lemma~\ref{lem:coverage}), and since $\mathbf c^{\rm int}$ vanishes
on the classes Gm and P,
\[
\sum_fc_{\mathrm{cls}(f)}h(f)=\frac1{120}\sum_{R\in\mathfrak R_{\rm side}}\Phi_R
+\frac1{120}\sum_{R\in\mathfrak R_{\rm int}}\Phi_R,\qquad
\Phi_R=\sum_{f\in E_R}c^{\mathfrak R}_{\mathrm{cls}(f)}\,w_R(f)\,h(f),
\]
where $\mathfrak R_{\rm side}$, $\mathfrak R_{\rm int}$ and the weights $w_R$ are defined in
Section~\ref{sec:path1}, and $\mathbf c^{\mathfrak R}$ is $\mathbf c^{\rm side}$ or $\mathbf c^{\rm int}$
according to the family; only finitely many terms are nonzero. Every $\Phi_R$ is at most $0$: for
a generic box, condition on $\mathcal B_R$ and use the upper bound of
Proposition~\ref{prop:local-ratio}, in the form of Remark~\ref{rem:bernoulli}, for the classes
with $c^{\mathfrak R}_\kappa>0$ and the lower bound for those with $c^{\mathfrak R}_\kappa<0$. With
$\rho_\kappa=(1+2\epsilon_0)^{E-1}$ if $c^{\mathfrak R}_\kappa>0$, $\rho_\kappa=(1-2\epsilon_0)^{E-1}$ if
$c^{\mathfrak R}_\kappa<0$, and $v_\kappa(\mathbf b)=\sum_{f\in E_R,\,\mathrm{cls}(f)=\kappa}w_R(f)\,n_f(\mathbf b)$,
this gives
\[
\Phi_R\le2^{-(E-1)}\,\E\Big[\1\{\mathbf b\text{ active}\}\sum_\kappa c^{\mathfrak R}_\kappa\rho_\kappa v_\kappa(\mathbf b)\Big],
\]
and (C1) states that $\sum_\kappa c^{\mathfrak R}_\kappa\rho_\kappa v_\kappa(\mathbf b)\le0$ for every $\mathbf b$. The
other boxes are treated in Lemma~\ref{lem:special}.
\end{proof}

\subsection{Path 2: the cell certificate}\label{sec:path2}

Label the $12$ boundary vertices of $C_0=\{0,1,2,3\}^2$ counterclockwise from $(0,0)$. The
candidate is $P_0$ with $V_0=\{1,2\}^2$, and $E(C_0)$ has $4$ P-edges, $8$ stubs, $8$ edges of
class Gc and $4$ of class Gm. With $n_f$ and $n_{\rm s}$ of Section~\ref{sec:local-ratio}, $E=24$,
and $N^u_\kappa=2\sum_{f:\,\mathrm{cls}(f)=\kappa}\big[(1-u)n_f(\mathbf b,0)+u\,n_f(\mathbf b,1)\big]$:
\begin{itemize}
\item[(C2)] For every non-crossing partition $\pi$ of the $12$ boundary positions, every pair
$\{X,Y\}$ of distinct blocks of $\pi$, and $u\in\{0,\frac12\}$,
\[
2\big(a_{\rm P}N^u_{\rm P}+a_{\rm T}N^u_{\rm T}\big)(1+2\epsilon_0)^{23}\le n_{\rm s}\,(1-2\epsilon_0)^{24}.
\]
\end{itemize}
The counts are symmetric in $X$ and $Y$, so unordered pairs suffice, and by
Lemma~\ref{lem:pattern}(e) every active boundary condition of every cell is covered by
translation.

(C2) holds on all $3{,}879{,}876$ boundary conditions, with relative slack at least
$6.2\cdot10^{-3}$ (Appendix~\ref{sec:lrm-computation}).

\subsection{Path 1: two box families}\label{sec:path1}

\begin{itemize}
\item The \emph{side family} $\mathfrak R_{\rm side}$ has one box for each grid segment. For the
horizontal segment $\sigma=[3i,3i+3]\times\{3j\}$ the box is $R_\sigma=[3i,3i+3]\times[3j-1,3j+1]$,
and for the vertical segment $\{3i\}\times[3j,3j+3]$ it is the transposed box
$[3i-1,3i+1]\times[3j,3j+3]$. The weights are $w_\sigma(f)=120$ for the three edges of $\sigma$ and
for the P-edges of $E_{R_\sigma}$, $w_\sigma(f)=60$ for the stubs of $E_{R_\sigma}$, and $0$
otherwise.
\item The \emph{intersection family} $\mathfrak R_{\rm int}$ consists of the boxes
$R_z=z+[-1,1]^2$, $z\in\mathcal I$. The set $E_{R_z}$ consists of the four edges of class Gc at
$z$ and eight stubs, from the corners $z+(\pm1,\pm1)$ to the mid-grid vertices $z\pm e_i$; all of
them have weight $120$.
\end{itemize}

\begin{lemma}[Weighted coverage]\label{lem:coverage}
For every edge $f$ of $\Z^2$, $\sum_\sigma w_\sigma(f)=120$, and $\sum_zw_z(f)$ equals $120$ if $f$
is of class \textup{Gc} or a stub and $0$ if $f$ is of class \textup{Gm} or a \textup{P}-edge.
\end{lemma}

\begin{proof}
\emph{Side family.} A grid edge lies on exactly one segment, by Lemma~\ref{lem:pattern}(d), and is
weighted only in that segment's box. A horizontal P-edge of $P_k$ has height $3k_2+1$ or $3k_2+2$
and abscissae $\{3k_1+1,3k_1+2\}$; it lies in the horizontal box with $(i,j)=(k_1,k_2)$,
respectively $(k_1,k_2+1)$, and in no vertical box, whose abscissa range $[3i-1,3i+1]$ never
contains $\{3k_1+1,3k_1+2\}$. So it has weight $120$, and vertical P-edges are symmetric. A stub
joins a candidate corner to a mid-grid neighbour. For the corner $3k+(1,1)$, the stub to $3k+(0,1)$
lies in exactly two boxes, the horizontal box with $(i,j)=(k_1,k_2)$ and the vertical box
$[3k_1-1,3k_1+1]\times[3k_2,3k_2+3]$, and so does the stub to $3k+(1,0)$; the other corners follow
by the symmetries of Lemma~\ref{lem:pattern}(e). So every stub has weight $60+60$.
\emph{Intersection family.} An edge of class Gc has exactly one endpoint in $\mathcal I$ and is
weighted only in the box of that endpoint. A candidate corner lies in exactly one box, the one
centred at its diagonal neighbour in $\mathcal I$, and so do its two stubs. Edges of class Gm and
P-edges have weight $0$ in every box.
\end{proof}

The reference boxes are $R^{\rm side}=[0,3]\times[-1,1]$, with $E=17$, ten boundary vertices and
interior $\{(1,0),(2,0)\}$, and $R^{\rm int}=[-1,1]^2$, with $E=12$, eight boundary vertices and
interior $\{(0,0)\}$. With $v_\kappa(\mathbf b)=\sum_{f\in E_R,\,\mathrm{cls}(f)=\kappa}w(f)\,n_f(\mathbf b)$:
\begin{itemize}
\item[(C1-side)] For every non-crossing partition $\pi$ of the ten boundary vertices of
$R^{\rm side}$ and every pair of distinct blocks, $\sum_\kappa c^{\rm side}_\kappa\rho_\kappa v_\kappa(\mathbf b)\le0$, with
$\rho_\kappa=(1+2\epsilon_0)^{16}$ if $c^{\rm side}_\kappa>0$ and $\rho_\kappa=(1-2\epsilon_0)^{16}$ if
$c^{\rm side}_\kappa<0$.
\item[(C1-o)] The same for $R^{\rm side}$ with the origin $o=(1,0)$ as interior source:
$X=\{o\}$, and $Y$ is any block of any non-crossing partition of the ten boundary vertices.
\item[(C1-int)] For every non-crossing partition $\pi$ of the eight boundary vertices of
$R^{\rm int}$ and every pair of distinct blocks,
$c^{\rm int}_{\rm Gc}\rho_{\rm Gc}v_{\rm Gc}+c^{\rm int}_{\rm T}\rho_{\rm T}v_{\rm T}\le0$, with the
exponent $11$ in place of $16$.
\end{itemize}
We write (C1) for these three statements.

(C1-side), (C1-o) and (C1-int) hold on all $218{,}790$, $92{,}378$ and $12{,}012$ boundary
conditions respectively, with largest ratio $0.993495$ of the positive part to the negative part
(Appendix~\ref{sec:lrm-computation}).

\emph{Transfer to all generic boxes.} Every side box is $g(R^{\rm side})$ for some $g\in\mathsf G$, a
translation possibly composed with the transposition, and $g$ preserves the classes, the stars,
the family and the weights, which are defined from classes and multiplicities. The transposition
reverses the cyclic order of the boundary and maps non-crossing partitions to non-crossing
partitions. Hence the set of possible vectors $(v_\kappa(\mathbf b))_\kappa$ is the same for every side box,
and likewise for the translates $R_z$ of $R^{\rm int}$.

\subsection{Boxes near \texorpdfstring{$S_L$}{S\_L} and near the origin}\label{sec:special}

\begin{lemma}[Classification of the Path-1 boxes]\label{lem:special}
Let $L\in3\mathbb N$ with $L\ge9$. Each box of $\mathfrak R_{\rm side}\cup\mathfrak R_{\rm int}$ is of
exactly one of the following kinds, and $\Phi_R\le0$ in each case.
\begin{enumerate}
\item \emph{Generic}: $R$ is admissible. This includes boxes with $o\in\partial R$, where $X\ni o$,
and boxes that touch $S_L$ from inside, whose vertices on $S_L$ lie in $Y$. Here
Proposition~\ref{prop:local-ratio} with Remark~\ref{rem:bernoulli}, the transfer above, and
(C1-side) or (C1-int) apply, as in the proof of Lemma~\ref{lem:path1}.
\item \emph{The origin box} $R^{\rm side}=[0,3]\times[-1,1]$, the only box with $o$ in its interior;
it lies in $[-L,L]^2$. Here the origin variant and (C1-o) apply.
\item \emph{Straddling side boxes}, with $\sigma\subseteq S_L$. The three weighted grid edges have
both endpoints in $S_L$, so $h=0$ on them; all other weighted edges are P-edges and stubs, whose
coefficients $c^{\rm side}_{\rm P}$ and $c^{\rm side}_{\rm T}$ are negative. So $\Phi_R\le0$ termwise.
\item \emph{Intersection boxes centred on $S_L$}, $z\in S_L$ not a corner of $B_L$. See below.
\item \emph{Corner intersection boxes}, $z=(\pm L,\pm L)$. Their four edges of class Gc leave $B_L$
or have both endpoints in $S_L$, so $h$ vanishes on every weighted edge of class Gc, and
$c^{\rm int}_{\rm T}<0$.
\item \emph{Irrelevant boxes}, with no $L$-relevant edge; then $\Phi_R=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Classification.} Consider a horizontal side box $R=[3i,3i+3]\times[3j-1,3j+1]$; vertical ones
follow by transposition, which preserves $B_L$ and $S_L$. If $R\subseteq[-L,L]^2$, it is of kind 1
or 2: an intersection box has interior $\{z\}\subseteq\mathcal I\not\ni o$, and a side box has $o$ in
its interior iff its segment contains $o$ in its relative interior. Otherwise, as $3$ divides $L$:
if $3i\ge L$ or $3i+3\le-L$, every edge of $R$ has an endpoint of norm larger than $L$, or both
endpoints on $\{|x|=L\}\cap B_L\subseteq S_L$, and $R$ is of kind 6; if $|3j|\ge L+3$, every vertex
has norm larger than $L$, kind 6; and if $|3j|=L$ and $[3i,3i+3]\subseteq[-L,L]$, then
$\sigma\subseteq S_L$, kind 3. For intersection boxes: if $|z|\le L-3$, then $R_z\subseteq B_{L-2}$,
kind 1; if $|z|\ge L+3$, kind 6; and if $|z|=L$, kind 4 or 5.

\emph{Kind 4.} By the symmetries of $\Z^2$ that fix $0$, which preserve $B_L$ and the pattern, we
may take $z=(L,3j)$ with $|3j|\le L-3$. Put $a=(L-1,3j-1)$, $m=(L-1,3j)$, $b=(L-1,3j+1)$ and
$s_\pm=(L,3j\pm1)$, so that $z,s_\pm\in S_L$. The $L$-relevant edges of $R_z$ are exactly the edge
$mz$ of class Gc and the stubs $am$, $mb$, $as_-$ and $bs_+$: the edges at abscissa $L+1$ leave
$B_L$, and the two vertical edges at abscissa $L$ lie in $S_L$. Treat these five edges as the
inside edges and all other relevant edges as outside; at $s=0$, $\eta^{\rm sp}=\omega$. The proofs of
Lemma~\ref{lem:reduction} and Proposition~\ref{prop:local-ratio} apply with $\partial R$ replaced
by $\{a,m,b\}$: a path from $o$ stops at its first vertex in $S_L$, so it can switch between inside
and outside edges only at $a$, $m$ and $b$, while $z$ and $s_\pm$ are wired to $*$, and $o\notin R_z$
because $L\ge9$. So, given all other edges, the pivotality of the five edges is determined by the
outside partition of $\{a,m,b\}$, the block joined to $o$, and the block joined to $*$ (if any; all
positions joined to $*$ lie in one class of $H$). The deviation factors are $(1\pm2\epsilon_0)^4$,
and the weights are $120$ on all five edges. An enumeration of $25$ data, namely every set
partition of $\{a,m,b\}$, crossing or not, every choice of the block joined to $o$, and every set of
other blocks joined to $*$ (a superset of the realizable data), together with the $2^4$ states of the
other four edges, decides the finite statement
\begin{itemize}
\item[(C3)] no datum has a pivotal edge of class Gc without a pivotal stub, and the ratio
$N_{\rm Gc}/N_{\rm T}$ of the pivotal counts is at most $\frac34$.
\end{itemize}
Since $|c^{\rm int}_{\rm T}|(1-2\epsilon_0)^4/(c^{\rm int}_{\rm Gc}(1+2\epsilon_0)^4)>1.295>\frac34$, (C3) gives
$120c^{\rm int}_{\rm Gc}(1+2\epsilon_0)^4N_{\rm Gc}+120c^{\rm int}_{\rm T}(1-2\epsilon_0)^4N_{\rm T}\le0$ for
every datum, hence $\Phi_{R_z}\le0$.
\end{proof}

Near $o$ nothing else is special: the cells $[0,3]^2$ and $[0,3]\times[-3,0]$, the intersection box
$[-1,1]^2$ and the vertical side boxes $[-1,1]\times[0,3]$ and $[-1,1]\times[-3,0]$ contain $o$ on
their boundary, which the generic enumeration covers with $X\ni o$. For the cells of Path~2 the
classification is simpler: a cell is inside $B_L$, and then admissible since
$\operatorname{int}C_k=V_k\not\ni o$, or it has no relevant star edge and no s-pivotal candidate
(Lemma~\ref{lem:sparse-finite}).

(C1) and (C2) are finite statements about the integers $n_f$ and $n_{\rm s}$ of
Section~\ref{sec:local-ratio}, one for each non-crossing boundary condition of four reference
boxes, and (C3) is the analogous statement for the $25$ data of Lemma~\ref{lem:special}. They were
decided in exact arithmetic, the records of (C1) and (C2) by two independent programs
(Appendix~\ref{sec:lrm-computation}). Their reduction to the infinite system is proved above by
hand.

\subsection{Proof of Theorem~\ref{thm:windows}(i)}\label{sec:proof-windows-d2}

Let $d=2$. Theorem~\ref{thm:lrm}(a) at $s=\frac12$ is Proposition~\ref{prop:strict}(a) with
$g_2=2g^*$, so the proof of Theorem~\ref{thm:main}(1) applies verbatim for $p<\frac12+g^*$.
Parts (a)--(c), with $\theta_L\le1$ for $L<10$, give the two facts of
Remark~\ref{rem:interface} at $s=\frac12$ and at $s=s_\nu$, for every $p<\frac12+g_2s$, with
$c_1=\psi(p-g_2s)$ if $p\ge\frac12$ and $c_1=\psi(p)$ if $p<\frac12$. Hence
Theorem~\ref{thm:main}(2) and~(3) hold for $p<\frac12+g^*$ and Theorem~\ref{thm:general} for
$p<\frac12+g_2s_\nu$; the corollaries and remarks listed in Theorem~\ref{thm:windows} depend on
$g_d$ only through items (1)--(3). For Remark~\ref{rem:pc}, the curve starts at
$p_0=\frac12-g^*=p_c-g_2/2$: at $p=\frac12$ and $s=\frac12$ one has $\delta=g^*$ in the proof of
Theorem~\ref{thm:lrm}(b). \qed

\section{Correlation decay and zero Edwards--Anderson response}\label{sec:response}

This section proves items (2) and (3) of Theorem~\ref{thm:main} from Corollary~\ref{cor:corr} and
the two facts of Remark~\ref{rem:interface}. Item (2) is immediate (Section~\ref{sec:decay}). For
item (3) the replica coupling destroys the cancellation; Section~\ref{sec:identity} rewrites the
pressure difference as a cumulant generating function under the uncoupled measure, where
decimation is exact in finite volume (Section~\ref{sec:finitevol}). Section~\ref{sec:odd} states
the resulting bound for every odd composite channel (Proposition~\ref{prop:odd}), of which item (3)
is the case $A=\{0\}$, and Section~\ref{sec:colouring} proves it by a dependency colouring, which
bounds the pressure difference by the density of large effective clusters.

\subsection{Proof of Theorem~\ref{thm:main}(2)}\label{sec:decay}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main}(2)}]
Let $p<p_c+g_d/2$, and let $U$ be the event of Theorem~\ref{thm:main}(1). By
Corollary~\ref{cor:corr}, for $J\in U$ and every $\beta$,
\[
\langle\sigma_0\sigma_x\rangle_{\beta,J}^2\le
\1\{\exists\,\tilde x\in N[0],\ \tilde y\in N[x]:\ \tilde y\in C(\tilde x)\}.
\]
Here $\langle\sigma_0\sigma_x\rangle_{\beta,J}$ is set to $0$ off $U$; it is then a measurable
function of $J$, because on $U$ the construction of Proposition~\ref{prop:uniqueness}
expresses it through the couplings on the edges meeting the finite components in
$R(0)\cup R(x)$, and for any given finite sets the event that these components are the
given sets is determined by finitely many couplings.
If $\tilde y\in C(\tilde x)$, then $|\tilde y-\tilde x|\ge|x|-2$, so $\tilde x\leftrightarrow S_k(\tilde x)$
in $\hat\omega(J)$ with $k=|x|-2$. By translation invariance and Lemma~\ref{lem:law},
\[
\sup_{\beta\ge0}\E\langle\sigma_0\sigma_x\rangle_{\beta,J}^2\le(2d+1)\,\theta_{|x|-2}(p,\tfrac12)
\qquad(|x|\ge3).
\]
Proposition~\ref{prop:strict}(b),(c) bounds $\theta_k(p,\frac12)$ by $e^{-\psi k}$ for $k\ge10$,
with $\psi=\psi(p-g_d/2)$ if $p\ge p_c$ and $\psi=\psi(p)$ if $p<p_c$; for smaller $k$ we use
$\theta_k\le1$. This gives the bound $Ce^{-c|x|}$ with $c=\psi$ and $C$ depending only on
$(d,p)$, and summability gives $\chi<\infty$. For independent replicas $\sigma,\tau$ from the
unique Gibbs measure,
$\langle Q_\Lambda^2\rangle=|\Lambda|^{-2}\sum_{x,y\in\Lambda}\langle\sigma_x\sigma_y\rangle^2$. The
unique Gibbs measure of translated couplings is the translate of the unique Gibbs
measure, so $\E\langle\sigma_x\sigma_y\rangle^2=\E\langle\sigma_0\sigma_{y-x}\rangle^2$, and
$\E\langle Q_\Lambda^2\rangle\le\chi/|\Lambda|$.
\end{proof}

\subsection{The replica-coupled pressure}\label{sec:identity}

Recall the notation of Section~\ref{sec:main}: $\Lambda_n=B_n$, $N=|\Lambda_n|$, the
free-boundary Hamiltonian $H_n$, the free-boundary Gibbs measure $\pi_n\propto e^{-\beta H_n}$,
and $\langle\cdot\rangle^{(2)}_n=\pi_n\otimes\pi_n$ for the replicas $(\sigma,\tau)$. Write
$q_x=\sigma_x\tau_x$, so that $Q_n=N^{-1}\sum_{x\in\Lambda_n}q_x$, and
$\Phi_n(\lambda)=N^{-1}\E\log Z_n(\lambda)$. By \eqref{eq:Zn},
\begin{equation}\label{eq:identity}
Z_n(\lambda)=Z_n(0)\,\big\langle e^{\beta\lambda NQ_n}\big\rangle^{(2)}_n,\qquad
\Phi_n(\lambda)-\Phi_n(0)=\Delta_n(\lambda)=N^{-1}\E\log\big\langle e^{\beta\lambda NQ_n}\big\rangle^{(2)}_n .
\end{equation}
This identity is exact, with both factors of $Z_n(0)=\big(\sum_\sigma e^{-\beta H_n(\sigma)}\big)^2$
retained: $\Delta_n$ is the cumulant generating function of $\beta NQ_n$ under the
\emph{uncoupled} product measure $\pi_n\otimes\pi_n$. For the $\lambda$-tilted two-replica
measure the cancellation of Section~\ref{sec:diamonds} does fail: the replica coupling acts
on the internal vertices of activated diamonds, which then couple the replicas at
order $\lambda$. That measure is never used below. All estimates are made under
$\pi_n\otimes\pi_n$, where the decimation is exact.

The limit defining $\Phi$ exists by almost-additivity. The following lemma covers general iid
couplings with a first moment and the composite channels of Section~\ref{sec:odd}; its proof, a
routine almost-additivity argument, is in Appendix~\ref{app:deferred}.

\begin{lemma}[Existence of the quenched two-replica pressure]\label{lem:pressure}
Let $J$ be iid with $\E|J_e|<\infty$ \textup{(}any law\textup{)}, let $\beta\ge0$, $h\in\R$,
and let $A\subset\Z^d$ be finite and nonempty. For finite $\Lambda\subset\Z^d$ let, with
$q_{A,x}=\prod_{v\in A}\sigma_{x+v}\tau_{x+v}$,
\begin{equation}\label{eq:ZA}
Z^A_\Lambda(h)=\sum_{\sigma,\tau\in\{-1,1\}^\Lambda}
\exp\Big(\beta\sum_{e=\{x,y\}\subseteq\Lambda}J_e(\sigma_x\sigma_y+\tau_x\tau_y)
+h\sum_{x:\,x+A\subseteq\Lambda}q_{A,x}\Big).
\end{equation}
Then $\Phi_A(h):=\lim_{m\to\infty}m^{-d}\,\E\log Z^A_\Lambda(h)$ exists and is finite, where
$\Lambda$ runs through cubes of side $m$ in arbitrary positions; in particular the limit
exists along $\Lambda_n=B_n$. For $A=\{0\}$ and $h=\beta\lambda$ this is the pressure
$\Phi(\lambda)$ of Theorem~\textup{\ref{thm:main}(3)}.
\end{lemma}

\subsection{Finite-volume decimation}\label{sec:finitevol}

Let $J^{(n)}=(J_e\1\{e\subseteq\Lambda_n\})_e$ and $\omega^{(n)}=\omega(J^{(n)})$. Applying
Definition~\ref{def:activation} to $J^{(n)}$ gives the box-activated diamonds $\Act_n$, their
internal vertices $I_n$, the box effective vertex set $V^\eff_n=\Lambda_n\setminus I_n$, and
the graph $G_n=(V^\eff_n,\{e\subseteq V^\eff_n:J^{(n)}_e\ne0\})$ with components $C_n(\cdot)$.

\begin{lemma}[Finite-volume decimation]\label{lem:finitevol}
Under $\pi_n$ the spins on distinct components of $G_n$ are independent, with laws $\pi_C$,
and given $\sigma_{V^\eff_n}$ the internal spins are independent with the kernels $\kappa_v$
of Proposition~\textup{\ref{prop:uniqueness}}. Under $\pi_n\otimes\pi_n$, every $q_x$ is a
fair $\pm1$ variable.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:disjoint} applies to $\omega^{(n)}$. Every box edge with nonzero coupling lies
either in $G_n$ or in a unique $P\in\Act_n$, so the Boltzmann weight factorizes as
$\prod_Cw_C(\sigma_C)\prod_{P\in\Act_n}w_P(\sigma_{V(P)})$. Summing the internal spins gives
$\prod_PC_P$ (Lemma~\ref{lem:decimation}). Flip symmetry of $\pi_n$ gives
$\langle\sigma_x\rangle_n=0$, hence $\langle q_x\rangle^{(2)}_n=\langle\sigma_x\rangle_n^2=0$.
\end{proof}

\emph{Input representation.} Replica $r\in\{1,2\}$ is generated from independent inputs:
$\sigma^{(r)}_C\sim\pi_C$ for each component $C$ of $G_n$, and uniform variables $U^{(r)}_v$ for
$v\in I_n$, with $\sigma^{(r)}_v=F_v(U^{(r)}_v;\sigma^{(r)}_{u},\sigma^{(r)}_{w})$ for the terminals
$u,w$ of the diamond of $v$, where $F_v$ is as in the proof of Corollary~\ref{cor:corr}. The
\emph{input set} of $x$ is $\In(x)=\{C_n(x)\}$ for
$x\in V^\eff_n$, and $\In(x)=\{C_n(u_P),C_n(w_P),x\}$ for $x\in\intr(P)$, $P\in\Act_n$. Then
$q_x$ is a function of the inputs indexed by $\In(x)$ in both replicas, and sites with
pairwise disjoint input sets have independent overlaps $q_x$.

The box components are compared with the infinite-volume components $C(\cdot)$ of
$\hat\omega(J)$ as follows.

\begin{lemma}[Box versus infinite volume]\label{lem:box}
If $y\in V^\eff_n$ and $C(y)\subset B_{n-2}$, then $C_n(y)\subset C(y)$.
\end{lemma}

\begin{proof}
Suppose that a $G_n$-edge $f=\{v,v'\}$ has $v\in C(y)$ and $v'\notin C(y)$. Then $f$ is open
but $f\notin\hat\omega(J)$, so $f$ is an edge of an activated diamond $P$. Its corners are
within distance $1$ of $v\in B_{n-2}$, so $V(P)\subset B_{n-1}$. All edges at $V(P)$ lie in
$\Lambda_n$, so box degrees equal infinite-volume degrees on $V(P)$, and $P\in\Dia(\omega^{(n)})$
with the same labelling. Its four couplings are unchanged in $J^{(n)}$, so it is still
activated, that is, $P\in\Act_n$. Then $f$ has an endpoint in $I_n$, contradicting $f\in G_n$.
Induction along $G_n$-paths from $y$ completes the proof.
\end{proof}

\subsection{Composite odd channels}\label{sec:odd}

The overlap $q_x=\sigma_x\tau_x$ is the simplest two-replica observable that is odd under the
flip of one replica. For finite $A\subset\Z^d$ with $|A|$ odd, the composite products
$q_{A,x}=\prod_{v\in A}\sigma_{x+v}\tau_{x+v}$ have the same property, and one may couple the
replicas through them instead. We bound all of these channels at once; item (3) of
Theorem~\ref{thm:main} is the case $A=\{0\}$. With $C(0)$ the component of $0$ in
$\hat\omega(J)$ (Section~\ref{sec:finite}), let, for $M\ge1$,
\begin{equation}\label{eq:epsn}
\delta_M=\Pp(|C(0)|>M),\qquad
\varepsilon_n(M)=(2d+1)\delta_M+\frac{2d(M+3)}{2n+1}.
\end{equation}

\begin{proposition}[Composite odd channels]\label{prop:odd}
Assume the hypothesis of Theorem~\textup{\ref{thm:main}(3)}, or that of
Theorem~\textup{\ref{thm:general}}. Let $A\subset\Z^d$ be finite with $|A|$ odd, let $h\in\R$,
$\Lambda^A_n=\{x:x+A\subseteq\Lambda_n\}$, and
\[
\Delta^A_n(h)=N^{-1}\E\log\Big\langle\exp\Big(h\sum_{x\in\Lambda^A_n}q_{A,x}\Big)\Big\rangle^{(2)}_n,\qquad
Q_{A,n}=N^{-1}\sum_{x\in\Lambda^A_n}q_{A,x}.
\]
Then for every $M\ge1$, with $\varepsilon_n(M)$ as in \eqref{eq:epsn},
\[
0\le\Delta^A_n(h)\le|h||A|\varepsilon_n(M)+|A|^2M(1+2d)h^2,\qquad
\E\langle Q_{A,n}^2\rangle^{(2)}_n\le\frac{4|A|^2M(1+2d)}N+2|A|\varepsilon_n(M).
\]
Consequently $\lim_{h\to0}\limsup_n\Delta^A_n(h)/|h|=0$ and $\E\langle Q_{A,n}^2\rangle^{(2)}_n\to0$.
If moreover $\E|J_e|<\infty$ \textup{(}for instance for $\mu_p$\textup{)}, then
$0\le\Phi_A(h)-\Phi_A(0)=o(h)$, so $\Phi_A'(0)=0$: no odd composite channel has a pressure
cusp.
\end{proposition}

\subsection{Dependency colouring and the proof of Theorem~\ref{thm:main}(3)}\label{sec:colouring}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:odd}}]
\emph{Centring.} The free-boundary, zero-field measure $\pi_n$ is flip invariant and $|A|$ is odd, so
\[
\Big\langle\prod_{v\in A}\sigma_{x+v}\Big\rangle_n=(-1)^{|A|}\Big\langle\prod_{v\in A}\sigma_{x+v}\Big\rangle_n=0,
\qquad
\langle q_{A,x}\rangle^{(2)}_n
=\Big\langle\prod_{v\in A}\sigma_{x+v}\Big\rangle_n\Big\langle\prod_{v\in A}\tau_{x+v}\Big\rangle_n=0,
\]
and $q_{A,x}$ is a fair $\pm1$ variable; Jensen's inequality gives $\Delta^A_n\ge0$. The variable $q_{A,x}$
is a function of the inputs indexed by $\In_A(x):=\bigcup_{v\in A}\In(x+v)$ in both replicas.

\emph{Good sites.} Fix $M\ge1$. Call $y\in\Lambda_n$ \emph{good} if $y\in B_{n-M-3}$ and
$|C(y')|\le M$ for every $y'\in N[y]$, and \emph{bad} otherwise. This classification depends on
$J$ only; let $N_{\rm bad}$ be the number of bad sites in $\Lambda_n$. For good $y$ and
$y'\in N[y]$, the set $C(y')$ is connected, has at most $M$ vertices and contains
$y'\in B_{n-M-2}$, so $C(y')\subset B_{n-3}$. By Lemma~\ref{lem:box}, every component in $\In(y)$
has at most $M$ vertices; for internal $y$ we use that the box terminals are neighbours of $y$ and
lie in $V^\eff_n$ (Lemma~\ref{lem:disjoint}(b) applied to $\omega^{(n)}$). By translation
invariance and $|B_n\setminus B_{n-k}|\le2dk(2n+1)^{d-1}$,
\[
\frac{\E N_{\rm bad}}N\le(2d+1)\delta_M+\frac{2d(M+3)}{2n+1}=\varepsilon_n(M).
\]
Call $x\in\Lambda^A_n$ good if every $x+v$, $v\in A$, is good; then the number $N^A_{\rm bad}$
of bad $x\in\Lambda^A_n$ satisfies $N^A_{\rm bad}\le|A|N_{\rm bad}$, because $x\mapsto x+v$ is
injective. Let $N^A_{\rm good}$ be the number of good $x\in\Lambda^A_n$.

\emph{Colouring.} A component $C$ with $|C|\le M$ lies in the input sets $\In(y)$ of at most
$|C|+2d|C|\le M(1+2d)$ sites $y$: its own sites, and the internal vertices of the at most $d$
box-activated diamonds at each of its sites (Lemma~\ref{lem:disjoint}(d)). Hence it lies in
$\In_A(x')$ for at most $|A|M(1+2d)$ sites $x'$. For good $x$, $\In_A(x)$ contains at most $2|A|$
components, each with at most $M$ vertices, and an internal-vertex uniform in $\In_A(x)$ comes
with the components of its terminals. So a good $x$ shares inputs with at most
$k_{M,A}:=2|A|^2M(1+2d)$ sites, itself included. Greedy colouring therefore splits the good sites
into at most $k_{M,A}$ classes, within each of which the input sets are pairwise disjoint and the
variables $q_{A,x}$ are independent. By H\"older's inequality over the classes, the fairness of the
$q_{A,x}$ and $\log\cosh u\le u^2/2$, at fixed $J$,
\begin{equation}\label{eq:holder}
\log\Big\langle e^{h\sum_xq_{A,x}}\Big\rangle^{(2)}_n
\le|h|N^A_{\rm bad}+\frac{N^A_{\rm good}}{k_{M,A}}\log\cosh(k_{M,A}h)
\le|h|N^A_{\rm bad}+\tfrac12k_{M,A}Nh^2 .
\end{equation}
Similarly, pairs of good sites with disjoint input sets contribute $0$ to
$\langle(NQ_{A,n})^2\rangle^{(2)}_n$, which gives
\begin{equation}\label{eq:second}
\langle Q_{A,n}^2\rangle^{(2)}_n\le\frac{2k_{M,A}}N+\frac{2N^A_{\rm bad}}N .
\end{equation}
Taking expectations, with $\E N^A_{\rm bad}/N\le|A|\varepsilon_n(M)$ and
$\frac12k_{M,A}=|A|^2M(1+2d)$, proves the displayed bounds.

\emph{Limits.} As $n\to\infty$, $\varepsilon_n(M)\to(2d+1)\delta_M$. Under either hypothesis,
$\hat\omega(J)$ has only finite components almost surely (Section~\ref{sec:central}, respectively the
proof of Theorem~\ref{thm:general}), so $\delta_M\to0$ as $M\to\infty$. The displayed bounds give
\[
\limsup_{n\to\infty}\frac{\Delta^A_n(h)}{|h|}\le|A|(2d+1)\delta_M+|A|^2M(1+2d)|h|,
\qquad
\limsup_{n\to\infty}\E\langle Q_{A,n}^2\rangle^{(2)}_n\le2|A|(2d+1)\delta_M ,
\]
and letting $h\to0$ and then $M\to\infty$ proves the two limits. Only $\delta_M\to0$ is used, not a
rate of decay.

\emph{Pressure.} Finally,
$N^{-1}\E\log Z^A_{\Lambda_n}(h)-N^{-1}\E\log Z^A_{\Lambda_n}(0)=\Delta^A_n(h)$ exactly, with both
replica partition functions retained as in \eqref{eq:identity}. If $\E|J_e|<\infty$,
Lemma~\ref{lem:pressure} gives the limits of both terms, and letting $n\to\infty$,
$0\le\Phi_A(h)-\Phi_A(0)\le|h||A|(2d+1)\delta_M+|A|^2M(1+2d)h^2$ for every $M$. Letting $h\to0$
and then $M\to\infty$ gives $\Phi_A(h)-\Phi_A(0)=o(h)$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main}(3)}]
Under the hypothesis of the theorem, Proposition~\ref{prop:odd} applies with $A=\{0\}$ and
$h=\beta\lambda$. Then $\Lambda^A_n=\Lambda_n$, $q_{A,x}=q_x$, $Q_{A,n}=Q_n$ and
$\Delta^A_n(\beta\lambda)=\Delta_n(\lambda)$, and its bounds read, for every $M\ge1$,
\begin{equation}\label{eq:final-bounds}
0\le\Delta_n(\lambda)\le\beta|\lambda|\varepsilon_n(M)+M(1+2d)\beta^2\lambda^2,\qquad
\E\langle Q_n^2\rangle^{(2)}_n\le\frac{4M(1+2d)}N+2\varepsilon_n(M).
\end{equation}
Its limits give $\E\langle Q_n^2\rangle^{(2)}_n\to0$ and, for $\beta>0$,
\[
\lim_{\lambda\to0}\ \limsup_{n\to\infty}\ \frac{\Delta_n(\lambda)}{|\lambda|}
=\beta\lim_{h\to0}\ \limsup_{n\to\infty}\ \frac{\Delta^{\{0\}}_n(h)}{|h|}=0;
\]
for $\beta=0$, $\Delta_n\equiv0$. For the pressure, $\mu_p$ has $\E|J_e|=p<\infty$, so by Lemma~\ref{lem:pressure} (with $A=\{0\}$ and
$h=\beta\lambda$) the limit $\Phi(\lambda)=\Phi_{\{0\}}(\beta\lambda)$ exists for every
$\lambda\in\R$, and Proposition~\ref{prop:odd} gives
$\Phi(\lambda)-\Phi(0)=\Phi_{\{0\}}(\beta\lambda)-\Phi_{\{0\}}(0)=o(\lambda)$, that is, $\Phi$ is
differentiable at $0$ with $\Phi'(0)=0$. The statements on the composite channels are
Proposition~\ref{prop:odd}.
\end{proof}

\section{The \texorpdfstring{$|J|$}{|J|}-backbone: ordering and frustration}\label{sec:backbone}

This section proves Theorem~\ref{thm:main}(4), and then Corollary~\ref{cor:thresholds}. The
infinite cluster and the ordering statement, including the bound
$\E\langle\sigma_0\rangle^+\ge\theta(p\tanh\beta)$, are classical; only the frustration statement
needs an argument.

\emph{Infinite cluster.} For $p>p_c$, $\omega(J)$ has an infinite cluster almost surely
\cite[Thm.~1.11]{Grimmett1999}.

\emph{Ordering.} The ordering statement is due to Aizenman, Chayes, Chayes and Newman
\cite{ACCN1987}, and appears as \cite[Thm.~3.10]{Newman1997}: for a disordered ferromagnet, with
iid couplings $J_e\ge0$ of any law on $[0,\infty)$, $p_e=1-e^{-2\beta J_e}$ and $h(r)=r/(2-r)$
\cite[(3.26), (3.69)]{Newman1997}, there is almost surely non-uniqueness at $\beta$ if
$\E\,h(p_e)>p_c$. Non-uniqueness means that the infinite-volume plus state, the limit of the
plus-boundary Gibbs measures in increasing boxes \cite[Prop.~3.7]{Newman1997}, has
$\langle\sigma_x\rangle^+\ne0$ for some $x$, so that it differs from its flip image, the minus
state \cite[Prop.~3.8]{Newman1997}. For the couplings $|J|$ under $\mu_p$, $h(p_e)=\tanh\beta$ on
the open edges and $h(p_e)=0$ on the others, so $\E\,h(p_e)=p\tanh\beta$, which exceeds $p_c$
exactly when $\beta>\artanh(p_c/p)$. The bound on the magnetization is the chain
\cite[(3.39) and (3.63)--(3.65)]{Newman1997}: $\langle\sigma_0\rangle^+$ is the limit of the
wired random-cluster probabilities of $\{0\leftrightarrow\partial\Lambda\}$, these dominate the
corresponding probabilities for independent percolation with edge parameters $h(p_e)$, and
averaging over $J$ turns the latter into Bernoulli percolation with parameter
$\E\,h(p_e)=p\tanh\beta$. Hence $\E\langle\sigma_0\rangle^+_{\beta,|J|}\ge\theta(p\tanh\beta)>0$
for $\beta>\artanh(p_c/p)$; see also \cite[Thm.~11.27 and (11.29)]{Grimmett2006}. The null set
may depend on $\beta$.

\emph{Ergodicity of the iid field.} Let $W$ be a translation-invariant event of an iid field, let
$\varepsilon>0$, and choose a cylinder event $C$ with $\Pp(W\triangle C)<\varepsilon$. Write
$\vartheta_x$ for the translation of events by $x$. For $|x|$ large, $C$ and its
translate $\vartheta_xC$ depend on disjoint sets of coordinates and are independent. Hence
\[
|\Pp(W)-\Pp(W)^2|\le|\Pp(W\cap\vartheta_xW)-\Pp(C\cap\vartheta_xC)|+|\Pp(C)^2-\Pp(W)^2|\le4\varepsilon,
\]
so $\Pp(W)\in\{0,1\}$.

\emph{Frustration.} Let $G_P$ be the event that the four edges of $P$ are open and that each
corner has at least one further open edge. Then $P_p(G_P)\ge p^8$: take one fixed extra edge
at each corner, all distinct and not in $P$. The events $G_P$ and $\{V(P)\leftrightarrow\infty\}$
are increasing, and the sign product of $P$ is independent of $\omega$ and fair. By the
Harris--FKG inequality \cite[Thm.~2.4]{Grimmett1999},
\[
\Pp\big(P\text{ robustly frustrated},\ V(P)\leftrightarrow\infty\big)\ge\tfrac12\,P_p(G_P)\,\theta(p)
\ge\tfrac12\,p^8\theta(p).
\]
Recode the disorder as the iid site field $\tilde J_x=(J_{\{x,x+e_i\}})_{i\le d}$, which is a
product measure and hence ergodic by the argument above. The multidimensional ergodic
theorem \cite[Thms.~6.52 and 6.54]{FriedliVelenik2017} turns the bound into an almost sure
density along the boxes $B_n$, for each of the $\binom d2$ plaquette orientations. Robustly
frustrated plaquettes are not isolated diamonds, and each is a frustrated $4$-cycle in an
infinite cluster; the model on the infinite cluster is therefore not gauge-equivalent to
a ferromagnet. This completes the proof of Theorem~\ref{thm:main}(4). \qed

\begin{proof}[Proof of Corollary~\textup{\ref{cor:thresholds}}]
$p_{\rm SG}\ge p_c+g_d/2$: Theorem~\ref{thm:main}(1) supplies $U_p$ for every
$p<p_c+g_d/2$. $p_F\le p_c$: for $p>p_c$ and any fixed $\beta>\artanh(p_c/p)$,
Theorem~\ref{thm:main}(4) gives two Gibbs measures $\Pp_p$-a.s. $p_F\ge p_c$: for $p<p_c$,
almost surely every cluster of $\omega(J)$ is finite, and
Proposition~\ref{prop:uniqueness}, applied to the couplings $|J|$, gives uniqueness at
every $\beta$: for nonnegative couplings no isolated diamond cancels
(Definition~\ref{def:activation} and the remark after it), so the diminished
configuration of $|J|$ is $\omega(J)$ itself.
The same two facts show that the other quantifier order in $p_F$ (``$\Pp_p$-a.s.\ there
is $\beta$'') gives the same value.
\end{proof}

\begin{remark}[Mattis comparison]\label{rem:mattis}
Let $p\in(p_c,p_c+g_d/2)$, let $(\zeta_x)_{x\in\Z^d}$ be iid fair signs independent of $J$, and
put $J^{\rm M}_{xy}=\zeta_x\zeta_y|J_{xy}|$ \cite{Mattis1976}. Then $|J^{\rm M}|=|J|$, and for
every finite forest $T\subset\Edges$, conditionally on $|J|$, the signs
$(\sgn J^{\rm M}_e)_{e\in T,\,J_e\ne0}$ are iid fair, exactly as for the iid couplings $J$.
Indeed, $\zeta\mapsto(\zeta_x\zeta_y)_{\{x,y\}\in T}$ is a surjective homomorphism
$\{\pm1\}^{V(T)}\to\{\pm1\}^T$ (solve along each tree from a root), and the image of Haar
measure under a surjective homomorphism of finite groups is Haar measure. The gauge
transformation $\sigma_x\mapsto\zeta_x\sigma_x$ maps the Mattis model to the
$|J|$-ferromagnet, which for every $\beta>\artanh(p_c/p)$ almost surely has distinct plus and
minus states (Theorem~\ref{thm:main}(4)); the iid model is unique at every $\beta$
(Theorem~\ref{thm:main}(1)). Thus the magnitudes, the percolation of the $|J|$-graph and the
sign statistics on forests do not decide whether the model orders; the difference lies in
the signs around cycles.
\end{remark}

\begin{remark}[Frustrated random-cluster percolation without a transition]\label{rem:fk}
De Santis and Gandolfi \cite[\S4]{DSG1999} consider frustrated random-cluster measures. In
their measure (4.1) with $q=2$, the bond parameter is $1-e^{-2\beta|J_b|}$, bonds with $J_b=0$
are vacant, occupied bonds must be unfrustrated with respect to $\sgn J$, and
infinite-volume measures are van Hove limits. For iid couplings,
\cite[Thm.~4.3]{DSG1999} states that there is a value $1-e^{-2\beta}<1$ of the parameter at
which percolation occurs for $\Pp$-almost every $J$ if and only if $\Pp(J_b\ne0)>p_c(d)$. For
$\mu_p$ with $p\in(p_c,p_c+g_d/2)$, the frustrated random-cluster representation therefore
percolates at some finite $\beta$ for almost every $J$,\footnote{We do not claim percolation at
all large $\beta$: the theorem asserts it for one parameter value, and monotonicity in the
parameter of the frustrated measure is not available.} while by Theorem~\ref{thm:main}(1)
the Gibbs measure is unique at every $\beta$. Such percolation is necessary for spin-flip
symmetry breaking \cite[p.~48]{Newman1997}, and De Santis and Gandolfi noted that it gives
no clear indication of a transition in the EA model \cite[p.~1782]{DSG1999}; here it
occurs without one. Newman and Stein suggested that such percolation can occur in spin
glasses without broken spin-flip symmetry \cite[\S4.1]{NS2007}, and in the
three-dimensional $\pm J$ model it is observed numerically well above the expected
spin-glass transition temperature \cite[\S II.B]{MNS2009}.
\end{remark}

\section{General atomic laws}\label{sec:general}

Only two properties of $\mu_p$ were used: the dilution places the model near $p_c$, and
exact cancellation (Lemma~\ref{lem:decimation}(ii)) activates each isolated diamond with a
fixed positive probability, independently over diamonds. Both survive for diluted
symmetric laws whose magnitudes have an atom.

\begin{theorem}[Diluted symmetric laws with an atom]\label{thm:general}
Let $\mu=(1-p)\delta_0+p\nu$, where $\nu$ is symmetric, $\nu(\{0\})=0$, and the law $|\nu|$ of
$|X|$, $X\sim\nu$, has at least one atom. Put
\[
s_\nu=\tfrac12\,\Pp\big(\{m_1,m_2\}=\{m_3,m_4\}\big),\qquad m_1,\dots,m_4\ \text{iid}\sim|\nu|,
\]
the event being equality of multisets, so that $s_\nu\in(0,\frac12]$ and
$s_\nu\ge\frac12\big(\sum_a\rho_a^2\big)^2$, where the $\rho_a$ are the masses of the atoms of
$|\nu|$. Let $d\ge2$ and $p<p_c+g_ds_\nu$, and let $J$ be iid with law $\mu$. Then
items \textup{(1)} and \textup{(2)} of Theorem~\textup{\ref{thm:main}} hold, with constants
depending only on $d$, $p$ and $s_\nu$, and, for every $\beta\ge0$, item \textup{(3)}, including the composite odd
channels of Proposition~\textup{\ref{prop:odd}}, holds in its $\Delta_n$ and
$\E\langle Q_n^2\rangle^{(2)}_n$ form, with no moment assumption. If moreover
$\E|J_e|<\infty$, the pressures $\Phi(\lambda)$ and $\Phi_A(h)$ exist
\textup{(}Lemma~\textup{\ref{lem:pressure})} and $\Phi'(0)=\Phi_A'(0)=0$; without a first moment
we claim only the $\Delta_n$ form, and $\Delta_n(\lambda)=\Phi_n(\lambda)-\Phi_n(0)$ whenever
$\Phi_n(\lambda)$ and $\Phi_n(0)$ are finite. For $p>p_c$, the $|J|$-ferromagnet has, for every
sufficiently large fixed $\beta$, almost surely two Gibbs states \textup{(}classical:
\cite[(3.62), (3.70)]{Newman1997}\textup{)}, and robustly frustrated plaquettes in infinite
clusters have almost surely density at least $\frac12p^8\theta(p)$.
\end{theorem}

\begin{proof}
For symmetric $\nu$ without an atom at $0$, $\sgn J_e$ is fair and independent of $|J_e|$ on
$\{J_e\ne0\}$. Given $\omega$, an isolated diamond $P\in\Dia(\omega)$ is activated if and only if
its two path sign products are opposite and its two magnitude multisets agree
(Lemma~\ref{lem:decimation}(ii)). This has probability $s_\nu$ (the sign condition has
probability $\frac12$, independently of the magnitude condition), independently over the
edge-disjoint diamonds. So Lemma~\ref{lem:law} holds with $s=s_\nu$ in place of $\frac12$, and
Proposition~\ref{prop:strict} applies because $s_\nu\le\frac12$: $\theta^\dimi(p,s_\nu)=0$, and
parts (b) and (c) at $s=s_\nu$ give the exponential bound on $\theta_k(p,s_\nu)$ that the proof of
item~(2) in Section~\ref{sec:decay} uses, with rate $\psi(p-g_ds_\nu)$ if $p\ge p_c$ and $\psi(p)$
if $p<p_c$.
Hence, as in the proof of Theorem~\ref{thm:main}(1), almost surely every component of
$\hat\omega(J)$ is finite, and $\delta_M=\Pp(|C(0)|>M)\to0$ as $M\to\infty$. The lower bound on $s_\nu$
follows by restricting to the event that $m_1=m_3$ and $m_2=m_4$ are atoms.
Sections~\ref{sec:reduction} and~\ref{sec:response} used only $K_P\equiv0$ for activated
diamonds and Lemma~\ref{lem:disjoint}, together with $\delta_M\to0$; the pressure statements
follow from Lemma~\ref{lem:pressure} and Proposition~\ref{prop:odd}.

For the ferromagnet, \cite[Thm.~3.10]{Newman1997} applies directly to the iid couplings
$|J_e|\ge0$: with $p_e=1-e^{-2\beta|J_e|}$, $\E\,h(p_e)=\E\tanh(\beta|J_e|)=p\,\E\tanh(\beta|X|)$,
which increases to $p\,\nu(X\ne0)=p>p_c$ as $\beta\to\infty$, by monotone convergence
\cite[(3.70)]{Newman1997}. So for every sufficiently large fixed $\beta$ there is almost surely
non-uniqueness, and the plus and minus states differ \cite[Prop.~3.8]{Newman1997}.
Frustration is treated as in Section~\ref{sec:backbone}, with probability $\frac12$ for the
sign product, applied to the finite-alphabet iid field $(\1\{J_e\ne0\},\sgn J_e)$.
\end{proof}

\begin{remark}[Larger windows for general atomic laws]\label{rem:general-windows}
In $d\ge3$ Theorem~\ref{thm:general} holds for every $p<p_c+W(s_\nu)$. Here $s_\nu\in(0,\frac12]$
is the probability that a given isolated diamond cancels, and $W(s_\nu)$ is the width of the window
that the construction of Theorem~\ref{thm:windows}(ii) or~(iii) gives when each isolated diamond is
deleted with probability $s_\nu$, defined through \eqref{eq:W}; it satisfies $W(s_\nu)\ge g_ds_\nu$
(Section~\ref{sec:proof-windows-general}).
\end{remark}

\section{Discussion and open problems}\label{sec:discussion}

\emph{Size of the window.} The windows of Theorem~\ref{thm:windows} are explicit, as Zuev's
bound is for site percolation on the square lattice \cite{Zuev1987} (Section~\ref{sec:scope});
Remark~\ref{rem:heuristic} compares them with numerical estimates of the true shift. In the
local-ratio method of
Section~\ref{sec:lrm}, part of the gap is the price
of sparsity, since only one plaquette in nine may be deleted, and part is the worst case over
boundary conditions in the local ratios. In the surgery method of
Section~\ref{sec:explicit-general}, every design of the $d=3$ certificate for the hardest
configurations insulates five vertices, and the deactivation of nearby deletions still costs the
factor $1/(q+1)$ of Proposition~\ref{prop:curve}. We do not know how to reach a window of
realistic size with local comparisons of this kind.

\begin{remark}[Heuristic size of the shift]\label{rem:heuristic}
The following estimate is heuristic and is not used anywhere in this paper. An exploratory
Monte Carlo estimate, not reproduced here, of the percolation threshold of the diminished
model $\eta(\omega,\alpha)$ under $\PP_{p,1/2}$ suggests a shift above $p_c$ of about
$3\cdot10^{-3}$ in $d=2$ and about $4\cdot10^{-4}$ in $d=3$. For comparison, for the
model~\eqref{eq:mup} in $d=3$ at zero temperature, Angelini and Ricci-Tersenghi
\cite{AR2011} found numerically that their reduced network of effective couplings, whose
percolation is necessary for spin-glass order, percolates above $p_c^K=0.25161(5)$, and they
estimated $p_{\rm SG}=0.25473(3)$, against $p_c(3)\approx0.2488$. Their reduction applies
several decimation rules, not only the cancellation of isolated diamonds. The rigorous windows
are much smaller than these estimates: the width $g^*\approx1.17\cdot10^{-5}$ of
Theorem~\ref{thm:windows}(i) is about $250$ times smaller than the estimate in $d=2$, and the width
$7.4\cdot10^{-9}$ of Theorem~\ref{thm:windows}(iii) about $5\cdot10^4$ times smaller than the
estimate in $d=3$.
\end{remark}

\emph{Other laws and zero temperature.} Newman's Research Problem~4.2 in its ``for all
$\mu$'' form, and in particular for the $\pm J$ and Gaussian laws, remains open, as do the
corresponding questions for the $\pm J$ and Gaussian laws in every $d\ge3$. On hierarchical
lattices, Okuyama and Ohzeki also obtain zero-temperature statements \cite[Thm.~2]{OO2026}, and an
analogue at $\beta=\infty$ on $\Z^d$ for the diluted model, that is, for ground states and
zero-temperature metastates, would be natural. For
Gaussian couplings on Migdal--Kadanoff hierarchical lattices with $s$ parallel branches of $b$
bonds in series, they have since characterized finite-temperature spin-glass order through a
growth rate $\Lambda(b,s)$ of the zero-temperature renormalization flow: the mean squared overlap
of two replicas tends to $0$ at every finite $\beta$ if $\Lambda(b,s)\le1$, and has a positive
$\liminf$ at large $\beta$ if $\Lambda(b,s)>1$ \cite[Thms.~1--2]{OO2026b}; the first case occurs
for fractal dimension $d<1+\log17/\log6$, and the second for $d=3$. Whether this approach extends
to $\Z^d$ is left open there \cite[\S VII]{OO2026b}.

\emph{Monotonicity and the true threshold.} We do not know whether uniqueness at all
temperatures is monotone in $p$; this is why $p_{\rm SG}$ in Corollary~\ref{cor:thresholds} is
defined through all $p\le p_0$. Beyond the lower bounds $p_{\rm SG}(d)\ge p_c(d)+g_d/2$ of
Theorem~\ref{thm:windows} we have no rigorous estimate of $p_{\rm SG}(d)$. Nor do we know a
sharpness theorem for the non-monotone map $\eta$ of Section~\ref{sec:dimmodel}; at the closed
endpoints of Corollary~\ref{cor:endpoint} the comparison gives only the critical one-arm
probability, and item~(2) holds there without a rate.

\emph{A constraint on ordering proofs.} The laws $\mu_p$ in the window have a percolating
$|J|$-graph, an ordered $|J|$-ferromagnet and a positive density of robust frustration in the
infinite cluster, and still a unique Gibbs state at every positive temperature
(Theorem~\ref{thm:main}). A proof of spin-glass order for a class of symmetric iid laws that
contains $\mu_p$ for some $p$ in the window would contradict Theorem~\ref{thm:main}. An ordering
argument must therefore use a property that these laws lack, such as quantitative
supercriticality of the $|J|$-graph or the absence of atoms.

\appendix

\section{Explicit constants, certificates and computational checks}\label{app:constants}

\subsection{Constants}\label{app:values}

\emph{The constant \eqref{eq:constants}.} For $d=2$ the constants \eqref{eq:constants} are
$K_F=264$, $K_Q=196$, $N_1=1130$ and $3K_F+K_Q=988$; for $d=3$ they are $K_F=4356$, $K_Q=7644$,
$N_1=18159$ and $3K_F+K_Q=20712$. With $p_c(\Z^2)=\frac12$ \cite{Kesten1980},
$g_2=4^{-264}/(1130\cdot2^{460})=2^{-988}/1130$ and $\log_{10}(1/g_2)=300.4707\ldots$, so
$g_2\in(3.38\cdot10^{-301},3.39\cdot10^{-301})$; using only $p_c(2)\ge\frac13$ one still has
$g_2>10^{-347}$. For $d=3$, $p_c(3)\ge\frac15$ gives $g_3\ge10^{-K_F}2^{-K_F-K_Q}/N_1$, and the
integer $10^{K_F}2^{K_F+K_Q}N_1$ has $7973$ digits, so $g_3>10^{-7973}$. For this constant,
\eqref{eq:betastar} with $p_c^-=p_c$ and the bound $p_c\le\frac12$ gives
$\beta_*(d)\ge\frac12\big[(3K_F+K_Q)\ln2+\ln N_1\big]$, with equality for $d=2$:
\begin{align*}
\beta_*(2)&=\tfrac12(988\ln2+\ln1130)\in[345.929693652,\,345.929693653],\\
\beta_*(3)&\ge\tfrac12(20712\ln2+\ln18159)\in[7183.13566267,\,7183.13566268],
\end{align*}
so that $1/\beta_*(2)<2.8908\cdot10^{-3}$ and $1/\beta_*(3)<1.3922\cdot10^{-4}$. Finally, for
$p>p_c$, $\artanh(p_c/p)-\beta_l(p)=\frac12\ln(1+p_c/p)<\frac12\ln2$. These values were computed
with exact integer arithmetic and with outward-rounded interval arithmetic at $50$
significant digits.

\emph{The explicit windows.} The following table collects the windows of
Sections~\ref{sec:explicit-general} and~\ref{sec:lrm} and of Remark~\ref{rem:box}; in it $g_d$
denotes the values of Theorem~\ref{thm:windows}, which replace the constant above, and $\beta_*(d)$ is \eqref{eq:betastar}
evaluated at the displayed value of $g_d$; the lower bound is $p_c^-=\frac12$ for $d=2$,
$p_c^-=1/4.7387$ for the cube \cite[(1.12)--(1.13)]{Grimmett1999}, \cite[Table~2]{PonitzTittmann2000},
and $p_c^-=p_-$ of Table~\ref{tab:octahedral} for the octahedral rule. Intervals enclose exact
values; the other entries are floors of exact evaluations.
\begin{center}
\small
\begin{tabular}{lllll}
$d$ & construction & width $g_d/2$ & $g_d$ & $\beta_*(d)$\\
\hline
$2$ & exact local ratios, Thm.~\ref{thm:lrm} & $g^*$, see \eqref{eq:gstar} & $2g^*$ & $5.3316976645232\ldots$\\
$2$ & box, domino coins, Rem.~\ref{rem:box} & $\ge7.153991\cdot10^{-8}$ & $\ge1.430798\cdot10^{-7}$ & $\ge7.8799$\\
$3$ & cube, vertex coins, Thm.~\ref{thm:cube} & $\ge7.405526\cdot10^{-9}$ & $\ge1.481105\cdot10^{-8}$ & $\ge8.5826$\\
$3$ & cube, plaquettes, Thm.~\ref{thm:cube} & $\ge3.232324\cdot10^{-9}$ & $\ge6.464648\cdot10^{-9}$ & $\ge8.9971$\\
$\ge3$ & octahedral rule, Thm.~\ref{thm:octahedral} & \multicolumn{3}{l}{see Table~\ref{tab:octahedral}}
\end{tabular}
\end{center}
The first four rows are computer-assisted; the octahedral windows are proved by hand. The box
row, from the surgery of Section~\ref{sec:explicit-general} alone in $d=2$ (Remark~\ref{rem:box}),
is superseded by the first row and is not used for Theorem~\ref{thm:windows}.
In the first row, $\beta_*(2)=\frac12\ln\frac1{2g^*}\in[5.3316976645232,\,5.3316976645233]$, and
$g_2/g_2^{\rm old}=2g^*\cdot2^{988}\cdot1130$ has $\log_{10}$ equal to $295.8396\ldots$, where
$g_2^{\rm old}=2^{-988}/1130$ is the constant \eqref{eq:constants}.
Thus, inside the windows, Theorem~\ref{thm:main}(1) adds to the classical results only at
temperatures $T<0.1876$ in $d=2$ and, for the window~(iii), $T<0.1166$ in $d=3$; with the constant
\eqref{eq:constants} these bounds would be $T<2.9\cdot10^{-3}$ and $T<1.4\cdot10^{-4}$.

\emph{The coefficients of Section~\ref{sec:two-path}.} The split
$\mathbf c=\mathbf c^{\rm side}+\mathbf c^{\rm int}$ of Section~\ref{sec:two-path} has
$c^{\rm side}_{\rm Gm}=g^*$, $c^{\rm int}_{\rm Gm}=c^{\rm int}_{\rm P}=0$ and, writing
$D_0=17600437967501418177835409456738681606203184000$,
\begin{align*}
c^{\rm side}_{\rm Gc}&=-16265847903247923092519282173122552001043/D_0,\\
c^{\rm side}_{\rm P}&=g^*-a_{\rm P}=-754884972463225530208417443/90604240507898863756433027512000,\\
c^{\rm side}_{\rm T}&=-140706331283705544894860579044808490307507/D_0,\\
c^{\rm int}_{\rm Gc}&=222063174827535399384202719124131831416597/D_0,\\
c^{\rm int}_{\rm T}&=-287885522924571920146692770902178262665963/D_0.
\end{align*}

\emph{Vertex coins.} For the cube in $d=3$ with vertex coins (Section~\ref{sec:coins}),
$\Qset_{\mathfrak C}(e)=z+(\Lambda_0^+-V_3)$, where $\Lambda_0^+$ is the cube with its $24$ outer neighbours and
$V_3=\{0,1\}^3\setminus\{(1,1,1)\}$ is the union of the corner sets of the three plaquettes with
least corner $0$. Coordinatewise, for $v_i\in\{0,1\}$ the value $z_i+v_i$ lies in $\{0,1\}$
(``inner'') or in $\{-1,2\}$ (``outer''): $z_i=0$ is inner for both $v_i$, $z_i=-1$ is inner iff
$v_i=1$, $z_i=1$ is inner iff $v_i=0$, and $z_i=\pm2$ is outer for both. A point $z$ lies in
$\Lambda_0^+-V_3$ iff some $v\in V_3$ leaves at most one coordinate outer. All $27$ points of
$\{-1,0,1\}^3$ qualify (for $z=(-1,-1,-1)$ take $v=(0,1,1)$); among the $54$ points with exactly
one coordinate $\pm2$ and the others in $\{-1,0,1\}$, exactly the $3$ points
$-2e_i-\sum_{j\ne i}e_j$ fail, since they force $v=(1,1,1)$; and no point with two coordinates
$\pm2$ qualifies. Hence $q_{\mathfrak C}=27+51=78$ and
$N_{\mathfrak C}=3|V_3-\Lambda_0^+|=234$.

\begin{remark}[Axis-star coins]\label{rem:axis-star}
For the octahedral rule one may assign the plaquette $P_{ij}(w)$ with $i<j$ and least corner $w$
to the coin $(w,i)$; the members $P_{ij}(w)$, $j>i$, of a coin pairwise share the edge
$\{w,w+e_i\}$. By Proposition~\ref{prop:coins} the window then holds with the same $K_d$ and with
$q_{\mathfrak C}$, $N_{\mathfrak C}$ in place of $q$, $N_Q$. We computed $q_{\mathfrak C}$ and
$N_{\mathfrak C}$ by exact enumeration for $4\le d\le12$, and claim no closed form; with the
brackets of Table~\ref{tab:octahedral}, and for $d=9,11,12$ brackets constructed in the same way
(listed in \texttt{window\_general/expected\_outputs/gd\_table.out} of \cite{CodeArchive}), this gives, for instance, $g_4\ge1.2473\cdot10^{-11}$,
$g_5\ge5.9232\cdot10^{-13}$ and $g_{10}\ge7.1540\cdot10^{-17}$, gains between $1.68$ and $2.60$
for $4\le d\le12$.
\end{remark}

\subsection{Certificates for Theorem~\ref{thm:windows}}\label{app:certificates}

The programs, the frozen inputs and the certificate data of the computer-assisted parts of
Theorem~\ref{thm:windows} are in the directory \texttt{diluted\_uniqueness/} of the companion
archive \cite{CodeArchive}, whose files are those of the repository \cite{CMRCode} at revision
\texttt{f0a590cb168c} with documentation updated to the present numbering and a license added.
Every decisive comparison there is an assertion on exact integers or rational numbers. The two
default checks below are listed, with the commands that run them, in the archive's README.

\subsubsection{The local-ratio computation in \texorpdfstring{$d=2$}{d=2}}\label{sec:lrm-computation}

For each reference box (the cell $C_0$; $R^{\rm side}$; $R^{\rm side}$ with the interior origin;
$R^{\rm int}$), every non-crossing outside partition $\pi$ and every pair $(X,Y)$ allowed in (C1)
or (C2), the program computes the integers $n_{\rm s}(\mathbf b)$ and $\sum_{f:\,\mathrm{cls}(f)=\kappa}w(f)\,n_f(\mathbf b,a)$
for each class $\kappa$ and $a\in\{0,1\}$, exactly as defined in Section~\ref{sec:local-ratio}, with
$w\equiv1$ for the cell and the weights of Section~\ref{sec:path1} for the Path-1 boxes. It then
checks (C2), (C1-side), (C1-o) and (C1-int) in exact integer arithmetic on every record. The
engine enumerates the $2^E$ inside configurations $z$ of a box once. For each $a$ it computes the
boundary partition induced by $\eta_R(z,a)$, applying Definition~\ref{def:diamond} literally (a
$4$-cycle component is not an isolated diamond), and, for each closed edge $f$, the partition
induced by $\eta_R(z^{f,1},a)$; it aggregates each transition between two inside partitions with
its class weight, together with the transitions from $\eta_R(z,1)$ to $\eta_R(z,0)$ that define
$n_{\rm s}$. It then runs over the outside partitions $\pi$, computes the joins, and adds the
weight of each transition to the pairs $(X,Y)$ that it joins. Every boundary condition is
recorded, including those with zero counts.

\begin{center}
\small
\begin{tabular}{lrrrr}
box & inside configurations & inside partitions & outside partitions & boundary conditions\\
\hline
$C_0$ & $2^{24}$ & $67{,}338$ & $208{,}012$ ($26{,}584$ orbits) & $3{,}879{,}876$ ($496{,}272$)\\
$R^{\rm side}$ & $2^{17}$ & $6{,}242$ & $16{,}796$ & $218{,}790$\\
$R^{\rm side}$, origin & $2^{17}$ & $13{,}324$ & $16{,}796$ & $92{,}378$\\
$R^{\rm int}$ & $2^{12}$ & $673$ & $1{,}430$ & $12{,}012$
\end{tabular}
\end{center}

\emph{Results for Path~2.} (C2) was verified in exact integer arithmetic for all $208{,}012$
non-crossing partitions of $12$ points (the Catalan number) and all $3{,}879{,}876$ pairs of
blocks. No boundary condition has $n_{\rm s}=0$ together with a pivotal P-edge or stub. The
largest value of the left side divided by the right side is $0.9935028\ldots$ at $u=0$ and
$0.9937294\ldots$ at $u=\frac12$, a relative slack of at least $6.2\cdot10^{-3}$; it is attained
at $20$ boundary conditions. For one of them, $X=\{(0,0),(0,1)\}$ and $Y=\{(1,0)\}$, with $(2,0)$
and $(0,2)$ joined outside and all other boundary vertices singletons; the candidate corner
$(1,1)$ is adjacent to both $X$ and $Y$, which makes stubs pivotal often and the candidate
rarely s-pivotal ($n_{\rm s}=552$).

\begin{lemma}[Symmetry reduction]\label{lem:D4}
Let $g$ be one of the eight symmetries of the square $[0,3]^2$. Then
$N^u_\kappa(g\mathbf b)=N^u_\kappa(\mathbf b)$ and $n_{\rm s}(g\mathbf b)=n_{\rm s}(\mathbf b)$, where
$g\mathbf b=(g\pi,gX,gY)$.
\end{lemma}

\begin{proof}
The map $g$ sends $E(C_0)$ to itself, preserving the four classes and $P_0$, and sends
$\partial C_0$ to itself, preserving or reversing the cyclic order, so $g\pi$ is non-crossing.
Definition~\ref{def:diamond}, the map $(z,a)\mapsto\eta_R(z,a)$ and joins of partitions are
equivariant under $g$, so $z\mapsto z\circ g^{-1}$ is a bijection between the configurations
counted for $\mathbf b$ and those counted for $g\mathbf b$.
\end{proof}

Hence one partition per orbit of the symmetry group suffices: there are $26{,}584$ orbits and
$496{,}272$ pairs of blocks, and this reduced list is a complete certificate for (C2), together
with a check that it contains exactly one partition from each orbit and every pair of blocks of
each, and that $\sum_{\rm orbits}|\text{orbit}|\binom k2=3{,}879{,}876$, where $k$ is the number
of blocks. This is the form in which the companion archive stores it.

\emph{Results for Path~1.} (C1-side), (C1-o) and (C1-int) hold, in exact arithmetic, for all
$218{,}790$, $92{,}378$ and $12{,}012$ boundary conditions respectively; these numbers are $\sum_k\binom k2N(10,k)$, $\sum_kkN(10,k)$ and
$\sum_k\binom k2N(8,k)$, with $N(n,k)$ the Narayana numbers, so every non-crossing boundary
condition occurs. The largest ratio of the positive part to the negative part is $0.651213$,
$0.978415$ and $0.993495$ respectively.
(C3) was decided by a direct enumeration of its $25$ data, in exact arithmetic.

\emph{Checks.} The records were computed by two independent programs, one of them written from
the definitions of Section~\ref{sec:lrm} and sharing no code with the other, and they agree record
by record on every Path-1 family and on the $496{,}272$ reduced cell records. The full cell family, on all
$208{,}012$ partitions, was computed from scratch twice, with identical order-independent
digests, and each of its records equals the record of its image in the reduced list, as
Lemma~\ref{lem:D4} requires. Further programs, written from the definitions and sharing no code
with the engines, some of them enumerating the inside configurations of one boundary condition at
a time, recomputed all Path-1 records and several thousand cell records, including the tightest
records of every inequality; there was no mismatch. A test on finite configurations, which
computes $\eta^{\rm sp}$ from Definition~\ref{def:sparse} for every inside configuration of a box
and decides $\Cross^{\rm sp}_L$ by search, reproduced the recorded counts, including $n_{\rm s}$,
at every active boundary condition that occurred in several thousand random and adversarial
configurations; every realized outside partition was non-crossing. The inequalities are decided
in exact integer arithmetic, with no floating point; their largest ratios, $0.99373$ on Path~2 and
$0.99350$ on Path~1, leave margins of about $6\cdot10^{-3}$. All these programs solve the same
finite problem; its reduction to the infinite system is proved by hand in Section~\ref{sec:lrm}
(Lemmas~\ref{lem:noncrossing}--\ref{lem:special} and Proposition~\ref{prop:local-ratio}).

\emph{Files.} The directory \texttt{diluted\_uniqueness/window\_d2/}
contains the frozen constants of Section~\ref{sec:two-path}, the record files of the Path-1
families and of the orbit representatives of the cell family, the record engine, and two entry
points. The default check \texttt{check\_window\_d2.py} uses only the Python standard library,
takes about $40$~s and at most about $200$~MB of memory,
and decides the constants and their displayed enclosures; the geometry of the pattern and the
coverage identity of Lemma~\ref{lem:coverage} on the $1250$ edges whose lexicographically smaller
endpoint lies in $[-12,12]^2$; the special
boxes of Lemma~\ref{lem:special}; the completeness of the stored families ($218{,}790$ side,
$92{,}378$ origin and $12{,}012$ intersection boundary conditions, and one partition from each of
the $26{,}584$ orbits with all $496{,}272$ pairs of blocks); and (C1) and (C2) on every stored
record. It recomputes the intersection family and a deterministic subset of the side and origin
records by an independent implementation, but not the remaining records. The full reproduction
\texttt{reproduce\_window\_d2.py} recomputes every family from scratch with the engine, including
all $208{,}012$ cell partitions and $3{,}879{,}876$ records, checks (C2) on all of them and compares
each with the record of its image in the reduced list, and runs the literal brute-force programs
on sampled records, including the binding ones. It needs a C compiler with POSIX threads; with
$6$ threads it takes about $10$~min ($49$ CPU-minutes) and $1.3$~GB of memory.

\subsubsection{The surgery certificate in \texorpdfstring{$d=3$}{d=3}}\label{app:cert-cube}

\emph{The rule $T_3$.} Types B and N have $168$ configurations each: $(k,x'-z,y'-z)$ with
$k\in\{1,2,3\}$ and $x'\ne y'$ in the cube, and $(z,k,y')$ with $z\in-\Lambda_0$ and
$y'\in\Lambda(e)\setminus\{0\}$. The table $T_3$ lists for each of these $336$ configurations a
finite set of designs with positive rational weights summing to $1$; there are $813$ options in all,
and all $443$ type-N options have $0\in V(P_0)$, as Lemma~\ref{lem:families} requires; the full
reproduction checks this as a sanity check. The admissibility of $K$ does not depend on it: the
verifier also computes the maximal clique value $K_{BN}=2^{15.2143\ldots}$ of the type-N keys together
with the translated type-B keys whose region avoids $0$, and asserts $K=K_B\ge\max(K_N,K_{BN},K_S)$. The hardest configurations are the six in which $\Pi$ meets the
cube only in $e$, that is, $\{x',y'\}=e$: every design for them insulates $5$ vertices, with $|O|=7$ and
$|F^*\setminus O|=19$, and $T_3$ spreads each of them over $8$ designs, with weights at most
$130828/999997$. The maximum $K_B$ is attained by a clique of three keys, one of which is produced
by these configurations. Type S has $3318$, $5106$ and $7278$ configurations at $L=5,6,7$.

\emph{Verification.} The verifier of Section~\ref{sec:certificates} builds the compatibility
graphs and enumerates their maximal cliques: there are $191$ type-B keys in $6$ bulk groups and
$371$ type-N keys on $24$ labelled plaquettes. The full reproduction (Appendix~\ref{app:checks}) also compares this clique
enumeration with that of the networkx library and checks that mutated tables are rejected.

\begin{remark}[The box in $d=2$]\label{rem:box}
The definitions and results of Sections~\ref{sec:regions}--\ref{sec:curve-sparse}
and~\ref{sec:coins} hold verbatim in $d=2$, and apply to the box $\Lambda_0=\{-1,0,1\}^2$ with the
\emph{domino coins}: $\mathrm{coin}(P)$ is the vertical edge of $P$ whose lower endpoint has even
first coordinate. The coin of $\{x,x+e_2\}$, $x_1$ even, consists of the two plaquettes
$x+[0,1]^2$ and $x-e_1+[0,1]^2$, which share this edge; every plaquette has exactly one such
vertical edge. Lemmas~\ref{lem:typeS-L}--\ref{lem:families} hold for the box with the same
proofs, with $8$ in place of $6$ in Lemma~\ref{lem:typeS-mult}, since a plaquette of $\Z^2$ lies
in $4$ box regions, that is, in $\Lambda(e)$ for $8$ edges, and with a table $T_2$ in place of
$T_3$, all of whose $195$ type-N options have $0\in V(P_0)$ (checked in the full reproduction; as in $d=3$,
the verifier also bounds the joint cliques, $K_{BN}=2^{12.8191\ldots}$). Let $p_{\rm lo}=\frac12-10^{-6}$ and
$p_{\rm hi}=\frac12+10^{-6}$; here $p_c(2)=\frac12$ \cite{Kesten1980}. For the rule $T_2\cup R_S$,
with $112$ type-B and $128$ type-N configurations and $339$ options, $q=32$, $N_Q=64$,
$K_B=2^{19.344193\ldots}$ \textup{(}attained at $p_{\rm hi}$\textup{)}, $K_N=2^{12.81906\ldots}$ and
$K_S\le8\cdot2^{9.8074}<2^{12.81}$, so that $K=K_B=665552.744\ldots$ is admissible, and
$W(\frac12)\ge4.552624\cdot10^{-8}$. With domino coins \textup{(}$q_{\mathfrak C}=20$ and
$N_{\mathfrak C}=76$, by enumeration over both parities of $z_1$\textup{)},
$W(\frac12)\ge7.153991\cdot10^{-8}$, that is, $g_2\ge1.430798\cdot10^{-7}$. These are finite
statements about $T_2$ and $R_S$, decided by the verifier of Section~\ref{sec:certificates}, which
also recomputes $q_{\mathfrak C}$ and $N_{\mathfrak C}$ and checks that the members of each coin
share an edge. This window is superseded by the exact local-ratio method of Section~\ref{sec:lrm},
which gives a window about $160$ times wider; we record it because it comes from the surgery alone.
\end{remark}

\emph{Files.} The directory
\texttt{diluted\_uniqueness/window\_general/} contains the rule tables $T_3$ and $T_2$ and the
checkers. The default check \texttt{check\_window\_general.py} uses only the standard library,
takes about $13$~s and at most about $150$~MB of memory,
and verifies the hashes of the tables; decides, for both tables and for $R_S$ at $L=5,6,7$, the
hypotheses (H1)--(H5), the weights and the completeness of the configuration lists, the clique
constants $K_B$ and $K_N$, the bounds on $K_S$, the counts $q$, $N_Q$, $q_{\mathfrak C}$,
$N_{\mathfrak C}$, and the windows of Theorem~\ref{thm:cube} and Remark~\ref{rem:box}; runs the
octahedral check of Appendix~\ref{app:checks} in $d=3$ at $L=5$; and recomputes every entry of
Table~\ref{tab:octahedral} and the values of Remark~\ref{rem:axis-star} from \eqref{eq:E81} and the exact brackets. The full
reproduction \texttt{reproduce\_window\_general.py} adds the octahedral checks in $d=4$ and $d=5$
and in $d=3$ at $L=6$, a comparison of the clique enumeration with that of the networkx library,
and, optionally, the end-to-end sanity runs of Appendix~\ref{app:checks}. It needs the
networkx package; with $6$ processes it takes about $6.5$~min, or about $18$~min with the
end-to-end runs, and up to $3.8$~GB of memory per process for the two checks in $d=4$, which run in
parallel (about $7.6$~GB in total).

\subsection{Computational checks}\label{app:checks}

The following computations are sanity checks of statements proved by hand; no proof depends on
them. The programs are in the companion archive \cite{CodeArchive}, directory
\texttt{diluted\_uniqueness/}; the program
\texttt{gd\_constants.py} there also recomputes the constants $K_F$, $K_Q$, $N_1$ and $g_d$ of
\eqref{eq:constants}.
\begin{itemize}
\item \emph{Decimation.} The identities of Lemma~\ref{lem:decimation} were verified
symbolically as identities of Laurent polynomials in $e^\beta$, hence for all $\beta$ at
once: all $16$ sign patterns with unit magnitudes (exactly the $8$ frustrated ones give a
sum independent of $\sigma_u,\sigma_w$, equal to $4\cosh2\beta$); the single-path formula
$e^{2k}=(1+t_1t_2)/(1-t_1t_2)$, $t_i=\tanh(\beta x_i)$, for magnitudes in $\{1,2,3\}$
($36$ cases); and all $256$ sign and magnitude patterns with magnitudes in $\{1,2\}$, of
which exactly the $48$ predicted by Lemma~\ref{lem:decimation}(ii) cancel.
\item \emph{Gibbs reduction.} In free-boundary boxes of $\Z^2$ with at most $16$ spins, with
random diluted $\pm1$ couplings (half of the samples with a planted frustrated isolated
diamond) and $e^\beta\in\{2,3\}$, exact integer enumeration over $160$ box--temperature
pairs found $\langle\sigma_x\sigma_y\rangle=0$ exactly for all $2794$ pairs predicted by
Lemma~\ref{lem:finitevol} and the input representation of Section~\ref{sec:finitevol},
applied to these boxes (pairs with disjoint input sets); $812$ of these pairs are connected in the
nonzero-coupling graph, so their correlation vanishes only through cancellation.
\item \emph{Surgery.} An implementation of the map $\Sur$ of
Proposition~\ref{prop:surgery} (with the paths of Lemma~\ref{lem:linkage} found by an explicit
cycle routing in $d=2$ and by maximum flow in $d=3$) was applied to every $(+)$-pivotal edge
of random and planted configurations, checking the s-pivotality of the output, properties
(a)--(c), and the intermediate assertions ((D1), $e\in\Pi$, and the arc structure). In $d=2$
($L=10,16$) this covered $6546$ $(+)$-pivotal instances ($739$ resolved in Step~1, and
$2285$, $1892$ and $1630$ of types N, B and S), and in $d=3$ ($L=10,12$) $2197$ instances
($442$ resolved in Step~1, and $793$, $384$ and $578$ of types N, B and S). The type-S surgery
rule in Step~2 of the proof of Proposition~\ref{prop:surgery} was also checked exhaustively over all local
configurations $(z,x',x)$: in $d=2$ for $L=10,11,13$ ($5820$, $6660$ and $8340$
configurations) and in $d=3$ for $L=10$ ($1{,}780{,}110$ configurations). All checks passed.
\item \emph{Sparse surgery.} Step~1 and every option of the rules $T_3\cup R_S$ and $T_2\cup R_S$
(Section~\ref{sec:certificates} and Remark~\ref{rem:box}) were applied to every $(+)$-pivotal edge
of random states of the diminished model with a planted path, and the conclusions of
Lemma~\ref{lem:design} were checked: $4{,}595$ instances in $d=3$ and $4{,}403$ in $d=2$, with no
failure.
\item \emph{Octahedral rule.} Separate programs checked every configuration for $3\le d\le5$ at
$L=5$ (and $d=3$ at $L=6$): all designs satisfy (H1)--(H6) with the costs of
Lemma~\ref{lem:oct-valid}, and pairs of keys on one edge are incompatible
(Definition~\ref{def:compat}) except for the pairs of type N-int allowed by Lemma~\ref{lem:arcs}.
\item \emph{Path-1 boxes.} A census of all boxes and cells for $L=9,12,15,30$ confirms the
classification of Lemma~\ref{lem:special}.
\end{itemize}

\section{The closed endpoints of the windows}\label{app:endpoint}

This appendix treats the critical point $p=p_c$ and, given $\theta(p_c)=0$, extends the windows to
their closed right endpoints.

\begin{remark}[The critical point]\label{rem:pc}
Theorem~\ref{thm:main}(1)--(3) include $p=p_c$, in every $d\ge2$. At $p=p_c$ the proof
uses $\theta(p_0)=0$ only at a subcritical point $p_0\le p_c-g_d/2$ at which the comparison
curve starts ($p_0=p_c-g_d/2$ in the proof of Proposition~\ref{prop:strict}); it does
not use the continuity $\theta(p_c)=0$. That continuity is classical for $d=2$
\cite{Harris1960,Kesten1980} and, through the lace expansion, in high dimensions \cite{HaraSlade1990},
in particular for every $d\ge11$ \cite{FitznerHofstad2017}. For every $d\ge2$, and indeed on
every connected, locally finite, quasi-transitive graph with $p_c<1$, it is claimed in a recent
unrefereed manuscript of OpenAI \cite{OpenAI2026}, which comes with a Lean formalization.
Earlier claims for
$\Z^d$ go through the reduction of Kozma and Nitzan \cite[Thm.~6]{KozmaNitzan2024}: Leder has
announced a Lean formalization \cite{Leder2026}, and a subsequent public manuscript prompted by
Bou-Rabee \cite{BouRabee2026} claims the connection inequality
\cite[Conj.~1]{KozmaNitzan2024}, which implies the weaker hypothesis
\cite[Conj.~3]{KozmaNitzan2024} of that reduction. Item~(1) at $p\le p_c$
is classical \cite[Prop.~4.1]{Newman1997}, and its proof through
\cite[Thms.~3.10--3.11]{Newman1997} also avoids $\theta(p_c)=0$. What
Theorem~\ref{thm:main} adds at $p=p_c$ is the $\beta$-uniform decay of item~(2), with rate
$\psi(p_c-g_d/2)$ in the notation of Proposition~\ref{prop:strict}, which the classical
comparison does not give (Section~\ref{sec:main}).
\end{remark}

The windows of Theorems~\ref{thm:main} and~\ref{thm:windows} are open intervals because the
curve argument starts at a subcritical point. Starting it at $p_c$ itself and using
$\theta(p_c)=0$ closes them, at the price of the rate in item~(2).

\begin{corollary}[Closed windows]\label{cor:endpoint}
Let $d\ge2$ and let $w$ be the width of one of the windows proved in this paper:
\textup{(a)} $w=g_d/2$, with $g_d$ as in \eqref{eq:constants};
\textup{(b)} $w=W(\frac12)$, the width \eqref{eq:W} of the variable-speed curve for a construction to
which Proposition~\textup{\ref{prop:curve}} applies \textup{(}directly or, with coins, through
Proposition~\textup{\ref{prop:coins}(c))}, such as those of Theorems~\textup{\ref{thm:octahedral}}
and~\textup{\ref{thm:cube}};
\textup{(c)} $d=2$ and $w=g^*$.
Assume $\theta(p_c(d))=0$; this holds for $d=2$ \cite{Harris1960,Kesten1980} and for $d\ge11$
\cite{FitznerHofstad2017}, and is claimed, in unrefereed work, for every $d$ \textup{(}Remark~\textup{\ref{rem:pc})}.
Let $J$ be iid with law $\mu_p$, where $p=p_c+w$. Then the conclusions of items \textup{(1)}
and \textup{(3)} of Theorem~\textup{\ref{thm:main}} hold unchanged, and item \textup{(2)} holds
without a rate:
\[
\sup_{\beta\in[0,\infty)}\E\,\langle\sigma_0\sigma_x\rangle_{\beta,J}^2\le(2d+1)\,
P_{p_c}(0\leftrightarrow S_{|x|-6})\xrightarrow[|x|\to\infty]{}0\qquad(|x|\ge12),
\]
and $\sup_\beta\E\langle Q_{\Lambda_n}^2\rangle\to0$ as $n\to\infty$.
\end{corollary}

The proof reruns each curve of Sections~\ref{sec:strict}, \ref{sec:explicit-general}
and~\ref{sec:lrm} from $p_c$ instead of from a subcritical point, and bounds the diminished
model at $p_c+w$ by critical Bernoulli percolation. In each derivative comparison, $p$ enters
only through membership in a closed bracket that contains the closed curve, so only the last step
changes: it now produces the critical one-arm probability, and $\theta(p_c)=0$ replaces
subcritical exponential decay. Accordingly, parts (b) of Propositions~\ref{prop:strict}
and~\ref{prop:curve} and of Theorem~\ref{thm:lrm} include the right endpoints of their windows;
Lemma~\ref{lem:closed-curve} below collects the resulting bounds. For $p<p_c+W(\frac12)$,
Proposition~\ref{prop:curve} and Remark~\ref{rem:interface} give Theorem~\ref{thm:main} in full, as
in Section~\ref{sec:proof-windows-general}. Since the values of $g_d/2$ in
Theorem~\ref{thm:windows}(ii),(iii) are at most $W(\frac12)$, items (1) and (3) therefore hold,
given $\theta(p_c)=0$, for every $p\le p_c+g_d/2$, for every value of $g_d$ in \eqref{eq:constants} and
Theorem~\ref{thm:windows}; in $d=2$ this is unconditional. The exponential rate of item~(2), and
with it $\chi<\infty$, is not obtained at $p=p_c+w$: the comparison now gives only the critical
one-arm probability, and we know no sharpness theorem for the non-monotone map $\eta$ of
Section~\ref{sec:dimmodel}. The same argument applies to Theorem~\ref{thm:general} at the right
endpoint of its window (Remark~\ref{rem:endpoint-general}).

\begin{lemma}[Curves started at $p_c$]\label{lem:closed-curve}
Let $d\ge2$ and $s\in(0,\frac12]$, and let $w(s)$ be one of the following:
\textup{(a)} $w(s)=g_ds$, with $g_d$ as in \eqref{eq:constants};
\textup{(b)} $w(s)=W(s)$, for a construction to which Proposition~\textup{\ref{prop:curve}} applies,
directly or, with coins, through Proposition~\textup{\ref{prop:coins}(c)};
\textup{(c)} $d=2$ and $w(s)=2g^*s$.
Put $p^*=p_c+w(s)$. Then $\theta_L(p^*,s)\le P_{p_c}(0\leftrightarrow S_L)$ for every $L\ge10$ in
cases \textup{(a)} and \textup{(b)}, and $\theta_L(p^*,s)\le P_{1/2}(0\leftrightarrow S_{L-4})$ for every
$L\ge10$ in case \textup{(c)}. Consequently $\theta^\dimi(p^*,s)\le\theta(p_c)$.
\end{lemma}

\begin{proof}
In each case $p^*$ is the right endpoint of the window in part (b) of the result cited.

\emph{Case \textup{(a)}.} Proposition~\ref{prop:strict}(b) at $p=p^*=p_c+g_ds$ gives
$\theta_L(p^*,s)\le P_{p^*-g_ds}(0\leftrightarrow S_L)=P_{p_c}(0\leftrightarrow S_L)$ for every
$L\ge10$.

\emph{Case \textup{(b)}.} Proposition~\ref{prop:curve}(b) at $p=p^*=p_c+W(s)$ gives
$\theta_L(p^*,s)\le P_{p_c}(0\leftrightarrow S_L)$ for every $L\ge5$, in particular for every
$L\ge10$. With coins, Proposition~\ref{prop:coins}(a) leaves $\theta_L$ unchanged and
Proposition~\ref{prop:coins}(c) supplies Proposition~\ref{prop:curve} with
$(q_{\mathfrak C},N_{\mathfrak C})$.

\emph{Case \textup{(c)}.} Here $g_2=2g^*$, so that $p^*=\frac12+g_2s$ and $p^*-g_2s=\frac12$, and
Theorem~\ref{thm:lrm}(b) at $p=p^*$ gives $\theta_L(p^*,s)\le P_{1/2}(0\leftrightarrow S_{L-4})$ for every
$L\ge10$.

Finally, the events $\{0\leftrightarrow S_L\}$ decrease in $L$ with intersection
$\{0\leftrightarrow\infty\}$, so $P_{p_c}(0\leftrightarrow S_L)\downarrow\theta(p_c)$, and
$\theta^\dimi=\lim_L\theta_L$ gives $\theta^\dimi(p^*,s)\le\theta(p_c)$; in case (c), $p_c=\frac12$
\cite{Kesten1980}.
\end{proof}

\begin{proof}[Proof of Corollary~\textup{\ref{cor:endpoint}}]
Take $s=\frac12$ in Lemma~\ref{lem:closed-curve}; then $w(\frac12)$ is $g_d/2$, $W(\frac12)$ or $g^*$,
and $p^*=p$. In all three cases, since one-arm probabilities decrease in the radius,
\begin{equation}\label{eq:closed-arm}
\theta_L(p,\tfrac12)\le P_{p_c}(0\leftrightarrow S_{L-4})\qquad(L\ge10),\qquad
\theta^\dimi(p,\tfrac12)\le\theta(p_c)=0 .
\end{equation}

\emph{Item \textup{(1)}.} The proof of Theorem~\ref{thm:main}(1) in Section~\ref{sec:central} applies
verbatim, with \eqref{eq:closed-arm} in place of Proposition~\ref{prop:strict}(a): by
Lemma~\ref{lem:law}, $0$ lies in an infinite component of $\hat\omega(J)$ with probability
$\theta^\dimi(p,\frac12)=0$, so the event $U$ that every component of $\hat\omega(J)$ is finite has
probability one and does not depend on $\beta$, and Proposition~\ref{prop:uniqueness} applies on $U$.

\emph{Item \textup{(2)}.} Up to its last step, the proof in Section~\ref{sec:decay} uses only $U$,
Corollary~\ref{cor:corr} and Lemma~\ref{lem:law}, and gives
$\sup_\beta\E\langle\sigma_0\sigma_x\rangle^2_{\beta,J}\le(2d+1)\,\theta_{|x|-2}(p,\frac12)$ for $|x|\ge3$.
For $|x|\ge12$, \eqref{eq:closed-arm} with $L=|x|-2$ gives the displayed bound, which tends to
$(2d+1)\theta(p_c)=0$. For $r\ge12$ let $a(r)=(2d+1)P_{p_c}(0\leftrightarrow S_{r-6})$; it is
nonincreasing in $r$ and tends to $0$. By translation covariance, as in Section~\ref{sec:decay},
$\E\langle Q_\Lambda^2\rangle=|\Lambda|^{-2}\sum_{x,y\in\Lambda}\E\langle\sigma_0\sigma_{y-x}\rangle^2$.
Bounding the terms with $|y-x|<r$ by $1$ and the others by $a(r)$,
\[
\sup_\beta\E\langle Q_{\Lambda_n}^2\rangle\le\frac{|B_r|}{|\Lambda_n|}+a(r)\qquad(r\ge12),
\]
and letting $n\to\infty$ and then $r\to\infty$ gives $\sup_\beta\E\langle Q_{\Lambda_n}^2\rangle\to0$.

\emph{Item \textup{(3)}.} The proof in Section~\ref{sec:colouring} uses the percolation input only through
$\delta_M=\Pp(|C(0)|>M)\to0$, not through a rate, and this holds because the components of
$\hat\omega(J)$ are almost surely finite. Proposition~\ref{prop:odd} uses the same input, and
Lemma~\ref{lem:pressure} applies because $\E|J_e|=p<\infty$.
\end{proof}

\begin{remark}[Theorem~\ref{thm:general} at the endpoint]\label{rem:endpoint-general}
Let $\nu$ and $s_\nu$ be as in Theorem~\ref{thm:general}, let $w$ be as in
Lemma~\ref{lem:closed-curve}, in case (b) for one of the constructions used in
Section~\ref{sec:proof-windows-general}, and assume $\theta(p_c)=0$. Then at $p=p_c+w(s_\nu)$,
items (1) and (3) hold in the form stated in Theorem~\ref{thm:general}, and item (2) holds in the
form of Corollary~\ref{cor:endpoint}. Indeed, the proof of Theorem~\ref{thm:general} uses
Lemma~\ref{lem:law} with $s=s_\nu$ and then only the almost sure finiteness of the components of
$\hat\omega(J)$, $\delta_M\to0$ and the decay argument of Section~\ref{sec:decay};
Lemma~\ref{lem:closed-curve} at $s=s_\nu$ supplies $\theta^\dimi(p,s_\nu)=0$ and
$\theta_L(p,s_\nu)\le P_{p_c}(0\leftrightarrow S_{L-4})$ for $L\ge10$.
\end{remark}

\section{Deferred proofs and degenerate cases}\label{app:deferred}

\subsection{Degenerate configurations}\label{sec:degenerate}

The following situations are covered by the construction in the proof of
Proposition~\ref{prop:surgery} (Section~\ref{sec:surgery}); we list them because they are where
local surgeries of this kind typically fail.
\begin{itemize}
\item A $(+)$-pivotal edge need not lie on any open path from $0$ to $S_L$, and it may lie
outside $B_L$, because $\eta$ is not monotone in $\omega$. For such $e$, Step~1 produces the
output: after deactivation, (F2) shows that $\Pi$ uses $e\subset B_L$.
\item $0\in\Lambda$ occurs only in type N, where $0=u$ is a terminal of $P_0$ by design, and
(D3) holds because $0$ is isolated after the removal of $E(P_0)$.
\item $0$ adjacent to $\Lambda$, or $x=0$, is allowed; Lemma~\ref{lem:pendant} covers it (the
path $\gamma$ may start at $q_1^0=0$).
\item $x'=u$ or $y'=w$ cannot occur. Type N defines no $x'$. In type B, $x',y'\in S_\rho(z)$
while $u,w\in B_1(z)$; in type S, $u_{j^*}=c\ne x'_{j^*}$.
\item $x'$ cannot be internal to $P_0$. In type B the internal vertices lie in $B_1(z)$ and
$x'\in S_\rho(z)$; in type S, $x'\ne a$ by the exclusion $c\ne x'_{j^*}-1$, and $x'\ne b$
since $b\in S_L$ and $x'\in B_{L-1}$.
\item Entry points at a corner or ridge of the box, and $x'$ or $y'$ in $\{t_1,t_2\}$, need no
special treatment: the shell graph is used as it is, and trivial shell paths are allowed.
Corner entries, which obstruct the site-percolation version of the combinatorial lemma
\cite[Fig.~2]{BBR2014}, cause no difficulty here.
\item $P_0$ is never a $4$-cycle component of $\omega'$: in every type some terminal has
degree $3$ ($w$ in type N, both terminals in type B, $u$ in type S).
\item $x'=y'$ is impossible, since $i_1<i_2$; and $e$ may be closed in $\omega'$, since
$e\in F$ is redesigned.
\item Re-entries of $\Pi$ into $\Lambda$ are irrelevant, because only its first entry and last
exit are used. Type S does not use $y,y'$, so $\Pi$ may pass through a type-S box without
ending there.
\item If $y\in S_L$ in type B, the path $\gamma$ of Lemma~\ref{lem:pendant} cannot reach $y$
inside $H$, by (F1).
\end{itemize}

\subsection{Proof of Lemma~\ref{lem:pressure}}\label{app:pressure}

Recall the setting: $J$ is iid with $\E|J_e|<\infty$, $\beta\ge0$, $h\in\R$, $A\subset\Z^d$ is
finite and nonempty, and $Z^A_\Lambda(h)$ is given by \eqref{eq:ZA}.

\begin{proof}[Proof of Lemma~\textup{\ref{lem:pressure}}]
Put $a(\Lambda)=\E\log Z^A_\Lambda(h)$ and $D=\max_{v,v'\in A}|v-v'|$.
(i) $a(\Lambda+z)=a(\Lambda)$, since the law of $J$ is translation invariant and
$\{x:x+A\subseteq\Lambda\}$ translates with $\Lambda$.
(ii) $Z^A_\Lambda$ is a sum of $4^{|\Lambda|}$ terms, each in $[e^{-X_\Lambda},e^{X_\Lambda}]$
with $X_\Lambda=2\beta\sum_{e\subseteq\Lambda}|J_e|+|h||\Lambda|$. So $\log Z^A_\Lambda$ is
integrable and $|a(\Lambda)|\le c_0|\Lambda|$ with $c_0=\log4+2d\beta\E|J_e|+|h|$.
(iii) If $\Lambda$ is the disjoint union of $\Lambda_1,\dots,\Lambda_k$, the exponent for $\Lambda$
minus the sum of the exponents for the $\Lambda_i$ consists of the terms of edges of $\Lambda$
joining different parts and of the terms $q_{A,x}$ with $x+A\subseteq\Lambda$ but
$x+A\not\subseteq\Lambda_i$ for every $i$. These terms have absolute value at most
$2\beta|J_e|$, respectively $|h|$. Hence, pointwise and then in expectation,
\[
\Big|a(\Lambda)-\sum_ia(\Lambda_i)\Big|\le2\beta\,\E|J_e|\cdot\#\{\text{cut edges}\}
+|h|\cdot\#\{\text{straddling }x\}.
\]
Let $C_m=\{0,\dots,m-1\}^d$ and $f(m)=a(C_m)/m^d$. Fix $m$, let $N'\ge m$, and write
$N'=km+r$ with $0\le r<m$. Split $C_{N'}$ into the $k^d$ translates of $C_m$ tiling $C_{km}$
and the remainder $R=C_{N'}\setminus C_{km}$, with $|R|\le drN'^{d-1}\le dmN'^{d-1}$.
\begin{itemize}
\item Cut edges: at most $dk^dm^{d-1}\le dN'^d/m$ between tiles, and at most $2d|R|$ at $R$.
\item Straddling $x$: if $x+A$ meets two tiles, some point of $x+A$ lies in a tile within
$\ell^\infty$-distance $D$ of the complement of that tile. A tile has at most $2dDm^{d-1}$
such points, which leaves at most $|A|k^d\,2dDm^{d-1}\le2d|A|DN'^d/m$ choices of $x$. If
$x+A$ meets $R$, then $x\in R-A$, which leaves at most $|A||R|$ choices.
\end{itemize}
With (i)--(iii) and $|a(R)|\le c_0|R|$,
\[
|a(C_{N'})-k^da(C_m)|\le\frac{N'^d}m\big(2d\beta\E|J_e|+2d|A|D|h|\big)
+dmN'^{d-1}\big(c_0+4d\beta\E|J_e|+|A||h|\big).
\]
Since $0\le1-(km/N')^d\le dm/N'$ and $|f(m)|\le c_0$, this gives
$|f(N')-f(m)|\le c_1/m+c_2m/N'$ with $c_1,c_2$ independent of $m$ and $N'$. Hence
$\limsup_{N'}f(N')-\liminf_{N'}f(N')\le2c_1/m$ for every $m$, so $f(N')$ converges. By (i)
the limit is the same for every sequence of cubes of diverging side, and $B_n$ is a
translate of $C_{2n+1}$.
\end{proof}

\section*{Data availability}

All programs, frozen inputs and certificate data needed to verify the computer-assisted parts of
Theorem~\ref{thm:windows}, and the programs of the sanity checks, are in the directory
\texttt{diluted\_uniqueness/} of the companion archive \cite{CodeArchive}
(\href{https://doi.org/10.5281/zenodo.24057995}{doi:10.5281/zenodo.24057995}, MIT license), with
\texttt{SHA256SUMS} for every file. The same programs and data, with documentation that cites an
earlier numbering of this paper, are in the directory \texttt{diluted\_uniqueness/} of the
repository \cite{CMRCode} at revision \texttt{f0a590cb168c4fba2c4bf1314d7a15f57554446e}.

\end{document}